\documentclass[a4paper,11pt]{article}

\usepackage[width=160mm,height=247mm,headheight=15pt,headsep=7mm,centering]{geometry}
\usepackage{amsmath,amsthm,fancyhdr}
\usepackage[T1]{fontenc}
\usepackage{times,amssymb,bm}
\newcommand{\symbf}[1]{\bm{#1}}
\newcommand{\indicator}{\mathbb{I}}
\usepackage[unicode,hidelinks,bookmarksnumbered,hyperfootnotes=false]{hyperref}

\hypersetup{
  pdftitle={Almost regularity of graphs with minimum adjacency spectral radius},
  pdfauthor={Hangxi Cha, Pingchuan Ma, Haiying Shan}
}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\calc}[1]{\hyperref[sec:data-availability]{\textup{#1}}}
\DeclareMathOperator{\dist}{dist}
\newtheoremstyle{paper}{5pt plus 2pt minus 1pt}{5pt plus 2pt minus 1pt}{\itshape}{0pt}{\bfseries}{.}{0.55em}{}
\newtheoremstyle{paperdef}{5pt plus 2pt minus 1pt}{5pt plus 2pt minus 1pt}{\normalfont}{0pt}{\bfseries}{.}{0.55em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{problem}[theorem]{Problem}
\numberwithin{equation}{section}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-14pt \@plus -3pt \@minus -2pt}%
  {8pt \@plus 1pt}%
  {\centering\large\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother

\allowdisplaybreaks[2]
\begin{document}
  \setlength{\abovedisplayskip}{5.5pt plus 2pt minus 2pt}
  \setlength{\belowdisplayskip}{5.5pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{3pt plus 2pt minus 1pt}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Almost regularity of graphs with minimum\\ adjacency spectral radius\par}
\vspace{10pt}
{\normalsize Hangxi Cha\textsuperscript{$\dagger$},\enspace Pingchuan Ma\textsuperscript{$\dagger$},\enspace Haiying Shan\textsuperscript{$\dagger,*$}\par}
\vspace{5pt}
{\small\itshape School of Mathematical Sciences, Key Laboratory of Intelligent Computing and Applications\\
(Ministry of Education), Tongji University, Shanghai, 200092, P.R. China\par}
\end{center}
{\makeatletter
\renewcommand{\thefootnote}{}%
\long\def\@makefntext#1{\parindent 0pt\raggedright\noindent #1\par}%
\footnotetext{This work is partially supported by the National Natural Science Foundation of China (No.~12271182).}%
\footnotetext{\textsuperscript{$\dagger$}These authors contributed equally to this work.\quad \textsuperscript{$*$}Corresponding author.}%
\footnotetext{\textit{Email addresses:} \texttt{2433949@tongji.edu.cn} (Hangxi Cha), \texttt{2211180@tongji.edu.cn} (Pingchuan Ma), \texttt{shan\_haiying@tongji.edu.cn} (Haiying Shan).}%
\makeatother}
\vspace{4pt}
\begin{quotation}\small
\noindent\textbf{Abstract.}\quad
We prove that among connected simple graphs of given order and size, every minimizer of the adjacency spectral radius is almost regular. This answers Hong's question in the formulation of Liu and Ning. Local edge exchanges settle the low-degree cases. For larger average degrees we construct almost regular comparison graphs by rounding the neighbor counts of a quotient matrix. The rounding error bounds both the number of vertices of exceptional degree and the loss incurred in choosing a distant vertex. If an exceptional degree remains, we redistribute neighbors to obtain a connected simple graph of strictly smaller spectral radius. The proof includes finite calculations in exact rational arithmetic.


\end{quotation}

\relpenalty=950 \binoppenalty=1500
\section{Introduction}\label{sec:introduction}
Let $\mathcal G(n,m)$ consist of the connected simple graphs of order $n\ge1$ and size $n-1\le m\le\binom n2$. Write $\delta(G)$ and $\Delta(G)$ for the minimum and maximum degrees, $\rho(G)$ for the spectral radius of the adjacency matrix $A(G)$ and $\bar d=2m/n$. A graph is \emph{almost regular} if $\Delta(G)-\delta(G)\le1$. Hong~\cite[Problem~3, p.~70]{Hong} posed the question for connected nonregular graphs. Following Liu and Ning~\cite[Problem~5]{LN}, we minimize over all of $\mathcal G(n,m)$. When $n\nmid 2m$, every graph in this class is nonregular.
\begin{problem}\label{prob:hong}
Given $n$ and $m$, if $G\in\mathcal G(n,m)$ minimizes $\rho(G)-\bar d$, must $G$ be almost regular?
\end{problem}
For fixed $n$ and $m$, minimizing $\rho(G)-\bar d$ is equivalent to minimizing $\rho(G)$. We call a graph attaining this minimum a \emph{minimizer}.

Ben-Shimon, Eisner, and Hoory~\cite[Section~8, Question~3]{BEH} ask whether almost regularity persists when no simple graph attains their weighted matrix bound. Ivanovi\'c and Stani\'c~\cite{IS} give a sufficient condition based on Hofmeister's inequality and the gap of at least two in the sum of squared degrees. For $m=n+j$ with $0<2j<n$, Shmalo~\cite{Shmalo2,Shmalo} determines the minimizers for certain ratios $n/j$.
Cioab\u{a}, Gupta, and Marques~\cite{CGM} determined the minimizers for several dense families. Eriksson~\cite{Eri} announced an affirmative answer to Hong's question for $n\ge3$ and $m\ge\frac12\binom n2$.

We answer Problem~\ref{prob:hong} for all admissible $n$ and $m$. In fact, $n$ and $m$ determine the degree sequence of every minimizer.
\begin{theorem}\label{thm:main}
Let $G\in\mathcal G(n,m)$ be a minimizer, and write $2m=dn+r$ with integers $d$ and $0\le r<n$. Then $G$ has exactly $n-r$ vertices of degree $d$ and $r$ vertices of degree $d+1$.
\end{theorem}

We argue by contradiction. Local edge exchanges first restrict the degrees of a minimizer. To rule out the remaining exceptions, we compare it with an almost regular graph. The difficulty is that the prescribed average numbers of neighbors in the two degree classes need not be integers. Section~\ref{sec:rounding} bounds the increase in spectral radius caused by rounding these counts. In Section~\ref{sec:slot-principle} we use this bound to find a vertex far enough from a chosen edge to redistribute neighbors without creating multiple edges. In the last case, Section~\ref{sec:opposite} extends the exchange to the neighbors of the distant vertex.

\section{Preliminary reductions and comparison graphs}\label{sec:comparison-budget}
Assume $n\ge3$, the smaller cases being immediate. Fix a minimizer $G$ with Perron vector $\mathbf x$. Write $\lambda=\rho(G)$, $\delta=\delta(G)$ and $\Delta=\Delta(G)$. For $X\subseteq V(G)$ set $d_X(v)=|N(v)\cap X|$, $N(X)=\bigcup_{v\in X}N(v)$ and $e(X)=|E(G[X])|$. Write $e(X,Y)$ for the number of edges between disjoint sets $X,Y$. All terminating decimals denote exact rationals.

On $H=(V,E)$ take $c_{ij}=1/c_{ji}>0$ and $s_i=\sum_{j\sim i}c_{ij}$. For $\mathbf y\in\mathbb R^V$, $\Lambda\in\mathbb R$,
\begin{equation}\label{eq:reciprocal}
 \mathbf y^\top(\Lambda I-A(H))\mathbf y
 =\sum_{i\in V}(\Lambda-s_i)y_i^2+\sum_{ij\in E}
 \left(\sqrt{c_{ij}}\,y_i-y_j/\sqrt{c_{ij}}\right)^2.
\end{equation}
In $G$ take $c_{ij}=x_j/x_i$. Then $s_i=\lambda$ and the square on $ij$ equals $x_ix_j(y_i/x_i-y_j/x_j)^2$. Let $H$ be connected. Substituting its Perron vector $\mathbf y$ gives $\rho(H)\le\max_i s_i$, with equality precisely when all $s_i$ agree and $c_{ij}=y_j/y_i$ on every edge. If the right side dominates a positive definite form on a nonempty set of coordinates, then $\rho(H)<\Lambda$.

A sequence is \emph{balanced} if its entries differ by at most one. A balanced sequence in $\{0,\ldots,N-1\}^N$ of sum $2e$ is graphic, with a connected realization if $e\ge N-1$. Minimize $\sum_v d(v)^2$ among graphs of size $e$ on $N$ vertices, requiring connectivity if possible. If $d(u)\ge d(v)+2$, move one of the two or more edges from $u$ outside $N[v]$ to $v$, avoiding a fixed $u$--$v$ path if necessary. This lowers the sum.

Among trees of given order the path is the unique minimizer up to isomorphism~\cite{CS,CGM,LP}.
For integral $\bar d$, a connected regular comparison graph gives $\lambda\le\bar d$. The Rayleigh quotient of $\mathbf1$ attains this bound, so every minimizer is regular. Henceforth $m>n$, $d=\lfloor\bar d\rfloor<\bar d$, and comparison with an almost regular graph gives $\bar d<\lambda<d+1$.

Write the two degree classes of the comparison graph as $P,Q$, of degrees $a,b$ and sizes $p,q$, where $\{a,b\}=\{d,d+1\}$ and $ap\le bq$. Break ties arbitrarily.
To compare these classes with the degrees in $G$, set $s=a-b$ and put $P'=\{v:s(d(v)-a)\ge0\}$, $Q'=V(G)\setminus P'$ and $m_P=e(P')$. For $r_P=\sum_{v\in P'}s(d(v)-a)$ and $r_Q=\sum_{v\in Q'}s(b-d(v))$, summing degrees gives $|P'|=p+r_Q-r_P$ and $e(P',Q')=ap+ar_Q-br_P-2m_P$. Almost regularity is equivalent to $r_P+r_Q=0$.

We construct a comparison graph $F\in\mathcal G(n,m)$ with $d_Q=h=\min(a,q)$ on $P$ and balanced $d_P$ of mean $c=ph/q$ on $Q$. If $q\le a$, join regular graphs of degrees $a-q,b-p$. Indeed $p\le b$, and $p(a-q),q(b-p)$ have the same parity. If both were odd, $a,b$ would both be even.

For $q>a$ give vertex $i$ of $P$ the neighbors $(ia+j)\bmod q$ in $Q$ for $0\le j<a$, indexing from zero. Realize the balanced residual degrees inside $Q$. Their sum is even and the maximum is below $q$ (else $q=b=a+1,p=1$, against parity). Each component contains a cycle and also an edge of a fixed type,
inside $Q$ if $c<1$ and across $P,Q$ otherwise.
If this type occurs on a cycle, pair such an edge with one of the same type in another component.
Otherwise pair cycle edges of the other type in distinct components.
Swapping their $Q$-ends merges the components while preserving all counts. Repeat until connected.

For any vector $\mathbf z$ on $G$ put $\varepsilon=\mathbf z^\top(\lambda I-A(G))\mathbf z\ge0$. For any $\nu$,
\begin{equation}\label{eq:trial}
 (\lambda-\nu)\|\mathbf z\|^2-\varepsilon
 =\sum_v(d(v)-\nu)z_v^2-\sum_{uv\in E(G)}(z_u-z_v)^2.
\end{equation}
\begin{proposition}\label{prop:exact-contact}
If $c\in\mathbb Z$ or $n\le2b+1$, then $G$ is almost regular.
\end{proposition}
\begin{proof}
Let $\nu$ and $(t,1)^\top$ be the Perron root and vector of $\bigl(\begin{smallmatrix}a-h&h\\c&b-c\end{smallmatrix}\bigr)$. Extend it to $P,Q$ and $P^\prime,Q^\prime$ to get $\mathbf z_0$ and $\mathbf z$, respectively. The Rayleigh quotient of $\mathbf z_0$ on $F$ is $\nu$. In \eqref{eq:trial} the edge sum is $(t-1)^2e(P',Q')$. Substituting $\nu=a-h+h/t=b+c(t-1)$ gives
\[
 \frac{(\lambda-\nu)\|\mathbf z\|^2-\varepsilon}{(t-1)^2}
 =c(1+t)r_P+h(1+1/t)r_Q+ph-e(P',Q')\ge\nu(r_P+r_Q).
\]
When $h=a$ the middle expression equals $(\nu+2c)r_P+\nu r_Q+2m_P$. When $h=q$, $e(P',Q')\le|P'||Q'|$ gives the lower bound $(\nu+n-b)r_P+(\nu+n-a)r_Q+(r_P-r_Q)^2$. If $c\in\mathbb Z$, then $\rho(F)=\nu$, so $r_P+r_Q=0$.

Suppose $c\notin\mathbb Z$, $n\le2b+1$ and $R=r_P+r_Q>0$. Then $h=a$, $t=a/\nu$ and $d<\bar d\le\nu<d+1$. Put $A=A(F)$ and $\ell=\lfloor n/2\rfloor-1$. Since $F$ is connected, an eigenvector for its second largest eigenvalue changes sign. Choose its sign so that at most $\ell+1$ entries are positive. Its equation at a maximum gives $\lambda_2(F)\le\ell$. Thus $(\rho(F)I-A)(\ell I-A)\succeq0$, so
\[
 (\lambda-\nu)(\nu-\ell)\|\mathbf z_0\|^2
 \le\|(A-\nu I)\mathbf z_0\|^2\le(t-1)^2q/4,
\]
since the residual vanishes on $P$ and equals $(t-1)(d_P-c)$ on $Q$. As $\|\mathbf z\|^2-\|\mathbf z_0\|^2=(r_Q-r_P)(t^2-1)$,
\[
 4\nu(\nu-\ell)\le\frac{q\|\mathbf z\|^2}{R\|\mathbf z_0\|^2}\le q+|t^2-1|.
\]
But $4\nu>4d\ge n+1$ and $\ell\le d$.
If $\ell<d$, then $\nu-\ell>1$ and $q+|t^2-1|\le n-1+5/4$.
If $\ell=d$, then $b=d+1$, $a=d$, so
$q=n(\bar d-d)\le n(\nu-\ell)$ and $1-t^2<2(\nu-\ell)/\nu<\nu-\ell$.
Both cases contradict the display.
\end{proof}

For $c\notin\mathbb Z$ let $L_t=(b-t+\sqrt{(b-t)^2+4at})/2$ for $0\le t\le b$, and put $j=\lceil c\rceil$ for $s=1$, $j=\lfloor c\rfloor$ for $s=-1$. On $P,Q$ in $F$ take entries $a/L_j,1$. The row ratios on $P$ are $L_j$ and those on $Q$ are $b+d_P(a/L_j-1)\le L_j$, with strict inequality somewhere. Since $sL_t$ increases strictly and $\nu=L_c$,
\begin{equation}\label{eq:initial-window}
 L_c\le\lambda<L_j,\qquad 0<s(\lambda-b)<s(L_{\lceil c\rceil}-b)\le s(\sqrt{ab}-b).
\end{equation}
For $c<1$ this gives $|\lambda-b|<2/(b+1+\sqrt{(b+1)^2+4s})$. For $s=-1$ and $c>1$ we have $\lambda<L_1=(d+\sqrt{d^2+4d})/2<d+1-1/(d+2)$ since $L_1-d=1-1/(L_1+1)$.

\section{Edge exchanges and degree bounds}\label{sec:exact-exchange}
Consider an edge exchange that preserves simplicity and connectivity and changes the weight sums at $u,v$ ($x_u>x_v$) to $\lambda-u_0,\lambda+v_0$, without increases elsewhere. For any set $E_0$ of edges retaining their weights, put $\kappa=\min_{f_u=1,f_v=0}\sum_{ij\in E_0}x_ix_j(f_i-f_j)^2$ and $\chi=\kappa(x_v^{-2}-x_u^{-2})$. By \eqref{eq:reciprocal}, the exchange contradicts minimality if $u_0y_u^2-v_0y_v^2+\kappa(y_u/x_u-y_v/x_v)^2>0$ for $y_u,y_v>0$. When $u_0=v_0=\theta$ the determinant is $\theta(\chi-\theta)$, so either $u_0\ge v_0$, $0<v_0<\chi$, or $u_0\ge0\ge v_0$, $u_0>v_0$, suffices.

For distinct vertices $u,v$, call $z$ a \emph{private neighbor} of $u$ relative to $v$ if $z\in N(u)\setminus N[v]$. Let $\mathcal W_{uv}$ be the multiset of the corresponding weights $c_{uz}$. For an induced path $P_0=z_0\cdots z_k$ from $u$ to $v$, omit its edges from both $\mathcal W_{uv}$ and $\mathcal W_{vu}$. An inequality between multisets holds for every pair of entries, one from each. Treat a scalar as a singleton. Put $\psi(t)=t-1/t$ and $\rho_i=x_{z_i}/x_{z_{i-1}}$. Cauchy--Schwarz gives $\kappa(P_0)^{-1}=\sum_i(x_{z_{i-1}}x_{z_i})^{-1}$ and $\chi(P_0)=(1-\prod_i \rho_i^2)/\sum_i \rho_i\prod_{j>i}\rho_j^2$, a weighted mean of $\psi(1/\rho_i)$ strictly decreasing in each $\rho_i$. For $\beta=1/\rho_k-\rho_1$, the eigenvalue equations give
\begin{equation}\label{eq:outside-path}
 \sum \mathcal{W}_{uv}-\sum \mathcal{W}_{vu}=\beta+\gamma,\qquad
 \gamma=\sum_{z\in(N(u)\cap N(v))\setminus V(P_0)}(c_{vz}-c_{uz}).
\end{equation}
Take $E_0$ to consist of the edges of $P_0$ and of all paths $uzv$ through common neighbors outside $P_0$. Each such path adds $c_{vz}-c_{uz}$ to $\chi(P_0)$.

Let $S$ be a subsum of $\mathcal W_{uv}$ minus a subsum of $\mathcal W_{vu}$, with either sum possibly empty. Assume $0<\beta<2\chi(P_0)$. If $0<S<\beta+\gamma$, then the smaller of $S$ and $\beta+\gamma-S$ lies in $(0,\chi(P_0)+\gamma)$. Choose the edges giving the smaller difference, taking the complementary selection if necessary. Move each chosen edge from $u$ to $v$ or vice versa, retaining its weight at the other end. Each private neighbor remains attached to $P_0$, and the exchange decreases $\lambda$, a contradiction. For $k=1,2$, $\chi(P_0)=\beta$. In particular, for $P_0=uv$ and $t=x_u/x_v>1$, every positive such difference satisfies
\begin{equation}\label{eq:private}
 S\ge\chi=\psi(t)+(t-1)\sum_{z\in N(u)\cap N(v)}c_{uz}=\sum \mathcal{W}_{uv}-\sum \mathcal{W}_{vu}.
\end{equation}

At a vertex of degree $k_0\ge\sqrt2\lambda$, let $j$ be the number of common neighbors on an edge attaining its least outgoing weight $r\le1/\sqrt2$. Then $\lambda\ge1/r+j$. Thus $k=k_0-1-j>k_0-\lambda>k_0/4$ other private weights are at least $1/r-r$ by \eqref{eq:private}, giving $\lambda\ge k_0r+k(1/r-2r)\ge k_0(r/2+1/(4r))\ge k_0/\sqrt2$. Therefore $\Delta\le\sqrt2\lambda$, with equality only if every outgoing weight at a vertex of degree $\Delta$ equals $1/\sqrt2$.

We next show that $c_{ij}<2$ on every oriented edge. Otherwise take $v_0$ with an outgoing weight at least two, normalize $x_{v_0}=1$ and repeatedly choose a neighbor of largest entry while each step increases the entry by at least one. The resulting induced path $P_0$ ends at $X=x_{v_k}$, with
$\kappa(P_0)^{-1}\le\sum_{i=1}^k(1/x_{v_{i-1}}-1/x_{v_i})=1-1/X$.
Oriented from $v_k$, it has $\beta=x_{v_1}-x_{v_{k-1}}/X>0$, so a terminal private edge exists. Moving it to $v_0$ would decrease $\lambda$ unless its weight is at least $\chi(P_0)\ge1+1/X$, contradicting maximality. Thus $\delta\ge2$, as a leaf has outgoing weight $\lambda>2$.

\begin{lemma}\label{lem:price-stop}
Let $v_0\cdots v_L$ ($L\ge2$) be a path along which the Perron entries strictly decrease (respectively, increase), with $v_0\not\sim v_2$, such that $v_{i+1}$ has the smallest (respectively, largest) entry among the neighbors of $v_i$ for $1\le i<L$. Put $t_i=\max\{c_{v_iv_{i-1}},c_{v_{i-1}v_i}\}$. If $1<t_1\le\cdots\le t_L$ and the path cannot be extended in the same direction with entry ratio at least $t_L$, then setting $u=t_{L-1}$ and $k=d(v_L)$ yields $\lambda\ge ku-1$ in the decreasing case, and $\lambda u\le k+2/u-u<k+1$ in the increasing case.
\end{lemma}
\begin{proof}
Write $(w_1,w_2,w_3)=(v_{L-2},v_{L-1},v_L)$ and $v=t_L$. Since the path cannot extend, comparing $\mathcal{W}_{w_3w_2}$ with $c_{w_2w_1}\in \mathcal{W}_{w_2w_3}$ in \eqref{eq:private} gives $\mathcal{W}_{w_3w_2}\ge u$ in the decreasing case and $\mathcal{W}_{w_3w_2}\le1/u$ in the increasing case. Let $S=N(w_2)\cap N(w_3)$, $j=|S|$, and $\gamma=\sum_{z\in S}c_{w_3z}$.
In the decreasing case, $\gamma\ge j$ and $u\ge\psi(v)+(1-1/v)\gamma$, so $j(u-1)\le1$ and $\lambda\ge v+(k-1-j)u+j\ge ku-1$. In the increasing case, $\gamma\le j$ and $\mathcal{W}_{w_3w_2}\ne\varnothing$, so $1/u\ge\psi(v)+(v-1)\gamma$ and $\lambda u\le k+(u-1)\gamma\le k+2/u-u$.
\end{proof}

Consider steps $ijk$ of ratios $1/r,w>1$, each to a neighbor of largest entry.
Put $\xi=\max_{y\sim k}c_{ky}$.
If $\xi\ge w$ and $w-1/\xi>1-r$, some vertex entered
at ratio at least $\xi$ has degree at least $\lambda\min\{1/r,\xi\}$.
Indeed, extend $jk$ with second ratio $\xi$ as above.
The last vertex $z$ misses $i$ and its largest weight $q=c_{za}$ is at most one.
If $q>\max\{r,1/\xi\}$ then $x_a>x_z/\xi$ dominates both $x_k$
and the preceding entry. Thus $a$ lies off the path and outside $N[j]$.
Replacing $za,ji$ by $ja,zi$ retains the path from $z$ to $j$,
so $q-r\ge\chi\ge w-1/\xi$ by the first two steps
and $\psi(\xi)\ge w-1/\xi$, impossible.

\begin{lemma}\label{lem:private-cross}
Let $a_1\ge\cdots\ge a_M$ and $b_1\le\cdots\le b_N$ be positive reals with $M>N\ge0$, $\chi>0$, and $\sum a_j-\sum b_k\le(M-N-1)\chi$. If no subsum difference $\sum_{j\in I}a_j-\sum_{k\in J}b_k$ (allowing empty sums) lies in $(0,\chi)$, then $N\ge1$ and there exists $1\le i\le N$ such that $\chi\le\alpha:=\sum_{j=1}^i a_j-\sum_{k=1}^{i-1}b_k\le b_i-a_{i+1}$. For any $a_r<a_{i+1}+\chi$, one may choose $|I|=i$ with $r\notin I$ and $|J|=i-1$ so that the difference lies in $[\chi,b_i-a_r]$. If all terms lie in a single interval of length $\chi$, then every term equals one of its endpoints and $a_M/\chi\in\mathbb Z$.
\end{lemma}
\begin{proof}
Each $a_j\ge\chi$, so $N\ge1$ and $a_1+\sum_{k=1}^N(a_{k+1}-b_k)\le0$. The least $i$ with $\alpha+a_{i+1}-b_i\le0$ gives the first chain. If $r\le i$, replacing $a_r$ by $a_{i+1}$ lowers $\alpha$ by less than $\chi$, leaving at least $\chi$.

If all terms lie in an interval of length $\chi$, we must have $b_i-a_{i+1}=\alpha=\chi$; the preceding replacement and the further replacement of $b_k$ ($k<i$) by $b_i$ show that no term lies in the interior of the interval. Integrality follows from $\alpha+a_{i+1}-b_i=0$.
\end{proof}

For the next two results take integers $0\le D_-<\lambda<D_+$ with
$D_+(D_--1)<\lambda^2$.
If some degree lies outside $[D_-,D_+]$, choose an oriented edge $u_1u_2$ and $\sigma=\pm1$ maximizing $t=(x_{u_1}/x_{u_2})^\sigma$ subject to $\sigma d(u_1)>\sigma D_\sigma$, where $D_{\pm1}=D_\pm$. Averaging $c_{u_1i}$ over $i\sim u_1$ gives $t>1$. Fix a maximizing sign and break ties by maximizing $\sigma x_{u_1}$. Write $d_\sigma(v)=\sigma d(v)$. For $z>1$ put $\ell_z=\sigma z^{-\sigma}$ and $\overline\ell_z=\sigma z^\sigma$.

\begin{lemma}\label{lem:correction}
Let $u_1\cdots u_2w$ be an induced path with $\sigma(x_{u_1}-x_{u_2})>0$ and $d_\sigma(w)<d_\sigma(u_1)$. For $k=1,2$ let $z_k$ be the neighbor of $u_k$ on the subpath $u_1\cdots u_2$. Put $\xi=\sigma c_{u_1z_1}$ and $\zeta=\sigma c_{u_2z_2}$. Suppose $0<\tau=\zeta-\xi<2\chi$, where $\chi$ is computed on this subpath from the end with the larger Perron vector entry, and $\sigma c_{wu_2}=\ell_z\le\xi$, $\zeta<\sigma c_{u_2w}=\overline\ell_z$. Choose $A\subseteq N(u_1)\setminus N[u_2]$ and $B\subseteq N(u_2)\setminus N[u_1]$ off the path $u_1\cdots u_2w$. Move the edges to $A$ from $u_1$ to $u_2$ and those to $B$ in reverse. If this decreases $d_\sigma(u_1)$ by one and leaves $\sigma c_{u_1i}\ge\xi$ for all $i\sim u_1$ and $\sigma c_{wj}\le\zeta$ for all $j\sim w$, then $\alpha:=\sigma(\sum_{i\in A}c_{u_1i}-\sum_{j\in B}c_{u_2j})\notin[\tau,\overline\ell_z-\xi]$, using the original weights.
\end{lemma}
\begin{proof}
Suppose $\tau\le\alpha\le\overline\ell_z-\xi$. After the exchange, pair as many edges from $u_1$ and $w$ to vertices off the path as possible, matching the two edges to each common neighbor first. The differences $\sigma(c_{wi}-c_{u_1j})$ for paired edges $wi,u_1j$ are at most $\tau$ and sum to at least $\xi+\alpha-\ell_z\ge\alpha$, since $d_\sigma(u_1)-1\ge d_\sigma(w)$ makes the unpaired contribution nonpositive. Let $\omega$ be the first nonempty partial sum of positive differences reaching $\alpha-\tau$. Thus $0<\omega\le\alpha$, with equality at the upper end possible only if $\alpha=\tau$. In either case $\omega<\overline\ell_z-\ell_z$. Exchange these pairs, interchanging only weights at common neighbors.

Increasing $\sigma c_{wu_2}$ to $\ell_z+\omega$ restores $s_w$ and reduces $\sigma c_{u_2w}$ by $e=\omega/[\ell_z(\ell_z+\omega)]$. Since $\sigma(e-\omega)>0$, the test on $u_1\cdots u_2$ has $u_0=\alpha-\min\{\omega,e\}\ge0$ and $v_0=\alpha-\max\{\omega,e\}<u_0$, with $v_0\le\tau$.
If $2v_0>\tau$, interchange the neighbors of its ends outside the subpath, swapping weights at common neighbors. The two original exterior sums of $\sigma c_{ij}$ differed by $\tau$, so $(u_0,v_0)$ becomes $(\tau-v_0,\tau-u_0)$. In either case $u_0\ge0$, $u_0>v_0$ and $v_0\le\tau/2<\chi$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:priority-edge}
We have $\Delta<\sqrt2\lambda$. If some vertex degree lies outside $[D_-,D_+]$ and $u_1u_2$ is chosen by the rule above, let $\{u,v\}=\{u_1,u_2\}$ with $x_u>x_v$, $h=d(u)$, $l=d(v)$, and $r=1/t$. Then $h=l+1$, $d_\sigma(u_2)\ge\sigma D_\sigma$, $\mathcal{W}_{uv}\le \mathcal{W}_{vu}$, and $r\le c_{ij}\le t$ for $i\in\{u,v\}$ and $j\sim i$. Moreover, $\sigma c_{u_1i}<\overline\ell_t$ for all $i\sim u_1$, and this strict inequality may replace maximization of $\sigma x_{u_1}$ in a tie.
\end{proposition}
\begin{proof}
Suppose first that a degree lies outside the interval. Put $\mu=\sigma D_\sigma$ and $\tau=\overline\ell_t-\ell_t$, so $d_\sigma(u_1)>\mu$. By \eqref{eq:private}, no subsum difference between $\sigma\mathcal W_{u_1u_2}$ and $\sigma\mathcal W_{u_2u_1}$ lies in $(0,\theta)$, where
$\theta=\sum\sigma \mathcal{W}_{u_1u_2}-\sum\sigma \mathcal{W}_{u_2u_1}=\tau+(t-1)\sum_{y\in N(u)\cap N(v)}c_{uy}$.

We first rule out an induced path $ijk$ with $\overline\ell_t<\sigma c_{ij}=\overline\ell_z\le\sigma c_{jk}=\max_{h\sim j}\sigma c_{jh}$. Extend as in Lemma~\ref{lem:price-stop}. By maximality of $t$, each vertex entered has $d_\sigma\le\mu$. This contradicts the lemma since $\lambda t\ge D_++1$ for $\sigma=1$ and $D_-t-1>\lambda$ for $\sigma=-1$. For $i=u_1$ exclude equality by tie-breaking, since each vertex entered has larger $\sigma x$.

If $d_\sigma(v_1)\ge\mu$ and $\min_{j\sim v_1}\sigma c_{v_1j}\ge\ell_t$, then $\max_{j\sim v_1}\sigma c_{v_1j}\le\overline\ell_t$, strictly at $u_1$. Otherwise let $v_1v_2$ attain $\overline\ell_z$; the path exclusion gives $\max_{j\sim v_2}\sigma c_{v_2j}<\overline\ell_z$. By \eqref{eq:private}, no difference of entries of $\sigma\mathcal W_{v_2v_1}$ and $\sigma\mathcal W_{v_1v_2}$ lies in $(0,\overline\ell_z-\ell_z)$, hence $\sigma\mathcal W_{v_2v_1}\le\sigma\mathcal W_{v_1v_2}$. The first multiset has the larger sum, so $d_\sigma(v_2)>d_\sigma(v_1)\ge\mu$, against maximality. At $u_1$ the selection rule supplies the lower bound. In what follows we use only the strict upper bound there.

If $\sigma c_{u_2i}<\ell_t$, the edge is private and $d_\sigma(u_2)\le\mu$. The entries of $\sigma\mathcal W_{u_2u_1}$ at least $\ell_t$ dominate $\sigma\mathcal W_{u_1u_2}$ by \eqref{eq:private}, giving $d_\sigma(u_1)>d_\sigma(u_2)$. If the difference is one and all $\sigma c_{u_2i}\ge\ell_t$, use the bound at $u_2$.
Pair entries at $\sigma\mathcal W_{u_2u_1}$ below $\ell_t$ with distinct entries of $\sigma\mathcal W_{u_1u_2}$, retaining these pairs (each contributes at least $\theta$). There are enough entries for $\sigma=1$; for $\sigma=-1$ and $\mathcal W_{u_1u_2}\ne\varnothing$, exhausting that list already contributes at least $\theta$ while leaving positive weights at $u_2$, impossible.

For $\sigma=-1$ and $\mathcal W_{vu}=\varnothing$, write $\mathcal W_{uv}=\{\upsilon\}$.
If $\upsilon>t$, every other neighbor of $u$ has entry at most $x_u$.
Every vertex entered at ratio above $t$ has degree at most
$D_+<\lambda^2/(D_--1)\le\lambda t$, so the next largest weight $\xi>r$
leads outside $N[u]$. The forbidden interval gives $\xi-r\ge\psi(\upsilon)$,
hence $\xi>\upsilon$, contradicting the consequence of Lemma~\ref{lem:price-stop}
with $i=v$, $j=u$.

Keep the paired edges fixed. In the order $u,v$ the remaining lists of positive weights have lengths $M,N$ with $M-N=h-l\ge1$. Their sum difference is nonpositive if any pair was set aside. Otherwise it is $\theta$ and $h-l\ge2$ since the case of difference one was settled above. Thus the sum difference is at most $(M-N-1)\theta$ and the forbidden interval persists for sublists. Apply Lemma~\ref{lem:private-cross} with $\chi=\theta$. This reduces $d_\sigma(u_1)$ by one, preserves $\sigma c_{u_1i}\ge\ell_t$ and retains the largest unpaired entry of $\sigma\mathcal W_{u_2u_1}$ ($b_N$ or $a_M$ for $\sigma=1,-1$).

If this entry is $\overline\ell_z>\overline\ell_t$ on $u_2w$, then $d_\sigma(w)\le\mu$. Any $\sigma c_{wi}>\overline\ell_t$ has $i\not\sim u_2$ by maximality on private edges at $u_2$ or the bound at $u_1$; comparing with $u_2u_1$ yields $\sigma c_{wi}\ge\overline\ell_t+\psi(z)>\overline\ell_z$, violating the path bound. Thus $\sigma c_{wi}\le\overline\ell_t$ for all $i\sim w$. Now $\ell_z<\ell_t$, $\tau\le\theta\le\alpha\le\overline\ell_z-\ell_t$ contradict Lemma~\ref{lem:correction} on $u_1u_2w$.

Otherwise the unpaired weights lie in $[r,t]$. Lemma~\ref{lem:private-cross} forces $\theta=\tau$, all such weights $r$ or $t$, and $r=j\tau$ for an integer $j\ge1$, excluding common neighbors. Any entry at $u_1$ can be left unpaired and lies below $\overline\ell_t$, so $\sigma c_{u_1i}=\ell_t$ for all $i\sim u_1$. Thus $t^2=(j+1)/j$, $\lambda=hr$ or $lt$ for $\sigma=1,-1$.
In this remaining case neither end has a weight in $(r,t)$, even among paired exceptions.
For $\sigma=1$, all weights at $u_2$ are at most $t$ in either case.

To rule out this case, put $H=\lambda t$ and $L=\lambda/t$. The rational algebraic integer
$\lambda^2$ is nonsquare since $j,j+1$ cannot both be squares.
We have $\Delta\le H$ and all weights at any vertex of degree $H$ equal $r$
by maximality of $t$. Indeed $H=h\ge D_++1$ for $\sigma=1$, whereas for
$\sigma=-1$ we have $L=l\le D_--1$, hence $H>D_+$.
In both cases $H-L\ge2$, using $\lambda^2\le(H-1)^2-1$ in the first.
The same conditions hold if $\Delta=\sqrt2\lambda$, taking $t=\sqrt2$,
$j=1$, $H=\Delta$. Then $\lambda^2=H^2/2$ is an integer, so $H$ is even,
$H\ge4$, and equality in the degree bound gives only weights $r$ at degree $H$.

In either case all minimizers are bipartite since $-\lambda$ is conjugate to $\lambda$.
Call an edge admissible if its forward weight is $r$ and neither end has
a weight in $(r,t)$. In the equality case any edge leaving a vertex of degree $H$ works,
since two other weights sum to $2r=t$ and the forbidden interval excludes $(r,t)$ at its neighbor.

For fixed $n,m,t$, among minimizers with an admissible edge, $\Delta\le H$
and only weights $r$ at degree $H$, minimize the number of vertices of degree $H$.
Extend an admissible edge maximally in both directions with forward weight $r$.
Every new edge is admissible, since a vertex with both weights $r,t$ has
the reciprocal of the step among its other weights, excluding $(r,t)$ at
the next vertex by the forbidden interval. The entries strictly decrease,
so the first vertex has no $t$ and the last no $r$.

If some vertex has weights $a\le r$ and $b>1/a$, maximize $b$.
At the neighbor reached by $b$ some weight $c$ exceeds $r$, since the mean is at least $r$.
Bipartiteness makes the two edges private, so $c\ge a+\psi(b)>b$, contradicting maximality via $1/b,c$.
Thus the first vertex has only weights $r$ and degree $H$, so $H$ is an integer.

Let $uv$ be the first edge. Since $\lambda^2\le H(H-2)<(H-1)^2$, use $[0,H-1]$ with $\sigma=1$. Every eligible vertex has degree $H$ and only weights $r$, so the strict tie condition holds. The bound at the second endpoint proved above, including the exceptional case, gives $c_{vi}\le t$ for all $i\sim v$. Since $v$ has a weight $t$,
$d(v)<H$ and at least $j(H-d(v))$ of its weights are $t$ by the row sum.
Exchange $j$ edges of weight $r$ at $u$ for $j-1$ of weight $t$ at $v$,
off $uv$, and reverse the weights on $uv$.
This is possible since $H=(j+1)(H-L)\ge2(j+1)$.
Bipartiteness and retention of $uv$ ensure simplicity and connectivity.
Keep the weights at the outside ends. All sums stay $\lambda$ since
$jr-(j-1)t=t-r$, so minimality and \eqref{eq:reciprocal} give a minimizer
with these ratios. The reversed edge is admissible. Thus $d(v)=H-1$
before the exchange, or the number of vertices of degree $H$ has decreased.

If $v$ now has a weight below $r$, its mean $r$ forces it to retain a $t$.
Choose its least weight $1/t'<r$ on $vw$. This is a priority edge on
$[0,H-1]$ since all other vertices of degree $H$ still have only weights $r$.
The exception is impossible at $v$. Hence $d(w)=H-1$ and the $H-2$ private
weights at $w$ are at least $t$. This gives $\lambda>(H-2)t\ge\lambda$.
Thus $v$ now has only weights $r$. In particular it had $H-1-j>0$ of them before.
The new minimizer is in the chosen class with the same count.
The next forward edge at $v$, if present, had weight $r$ and was untouched. No later vertex on the path was an exterior end of a moved edge, since before the exchange each such end had entry $x_u$ or $x_v$.
Repeating along the remaining path contradicts the absence of $r$ at its last vertex.
\end{proof}

\begin{lemma}\label{lem:steep}
On a path $v_0v_1v_2$ suppose $t=x_{v_1}/x_{v_0}>1$ and put $h=x_{v_2}/x_{v_1}$.
If $t\ge\sqrt2$ then $h+1/t\le3/\sqrt2$. On induced paths $h<5/3$.
For $t,h>\sqrt2$, all weights at $v_2$ off $v_1$ are at least $\psi(h)+1/t$.
\end{lemma}
\begin{proof}
A failure of either upper bound gives $h>\sqrt2$, $h+1/t>3/\sqrt2$,
$\psi(h)>1/t$ and no chord. Thus \eqref{eq:private} gives a private
$q>1/t$ at $v_2$. Comparing yields $q+1/h\ge h+1/t$, an infinite ascent by iteration.
For $t,h>\sqrt2$ this comparison still holds for each private $q$.
A common neighbor of $v_1,v_2$ adds more than $(h-1)/2$ to the lower bound,
forcing $q+1/h>3h/2>3/\sqrt2$.
\end{proof}

\begin{proposition}\label{prop:no-eight-wide}
If $\Delta=5$, then $\lambda>91/24$. If $\Delta\ge6$, then $\lambda\ge\alpha\Delta$, where $\alpha=(1+\sqrt{13})/6$. If $\delta\ge3$, then $\lambda^2<2\delta^2+\delta/(2(\delta-1))$.
\end{proposition}
\begin{proof}
Suppose a bound fails. Follow a greedy path from $v_0$, choosing smallest entries for the lower bounds and largest for the upper. Greedy monotone paths are finite and induced. Let $t=1/r,\upsilon$ be the first and last ratios (larger to smaller) on any prefix ending in $vw$. Let $\mathcal F_u$ list the weights at $u$ excluding the one to its predecessor. Orient \eqref{eq:outside-path} from the larger end. Here $1/\chi$ for the prefix alone is the mean of $1/\psi(h)$ over step ratios $h$, weighted by $|x_i^{-2}-x_j^{-2}|$ on edges $ij$.

For the lower bounds, follow a decreasing path. Write $\Delta=g+2$, $c=1/\sqrt2<z=\lambda/\Delta<\alpha$ by Proposition~\ref{prop:priority-edge}. Applying it on $[0,g+1]$ starts the path with degrees $g+2,g+1$ and $t\ge\theta:=1/z$. For $j\ge1$ common neighbors, \eqref{eq:private} gives
$\lambda\ge\theta+j+(g-j)[\psi(\theta)+j(1-1/\theta)]$,
or $0\ge(g-j+1)[\theta^2+j(\theta-1)-2]>0$. Thus $j=0$, and $\lambda\ge t+g\psi(t)$ gives $t<3/2$. Write $U=\mathcal W_{v_0v_1}$. Then
$c\le A=\max\{r,\psi(t)\}\le U\le\mathcal F_{v_1}$ and $U\le(\lambda-t)/g<0.85$.

Put $B=9/8$. On any induced decreasing continuation of $v_0v_1$ with nonincreasing
ratios ending at $\upsilon>B$ we have $2\chi\ge2\psi(\upsilon)>\beta=\upsilon-r>0.35$
and $\mathcal F_w\ge A$, since a smaller weight is private and differs from
any entry of $\varnothing\ne\mathcal W_{v_0w}\subseteq U$ by less than $0.85-1/2$.

Since $\lambda\le B+g/B$, a ratio $h>B$ entering degree $g+1$
forces the next greedy ratio $\ge g/(\lambda-h)>B$.
Stop at the first different degree after $v_1$. Write $\bar U$ for the mean of $U$. Inductively the internal
forward lists are nondecreasing. Assuming this through $v\ne v_0$,
ratios are nonincreasing and $1/\upsilon=\min\mathcal F_v\ge\bar U=(\lambda-r)/(g+1)\ge z$.

All weights in $\mathcal F_v$ are at most $M=\lambda-\upsilon-(g-1)/\upsilon\le3z-1/z<1$, with $M-\psi(\upsilon)\le5z-2\upsilon-1/\upsilon<c$. If $d(w)\ge g+1$, fewer than $g-1$ neighbors are common to $v,w$, else $\lambda\ge\upsilon+g-1+c>B+g/B$. Thus the forbidden interval preceding \eqref{eq:private} orders the private entries of $\mathcal F_v$ below those of $\mathcal F_w$. The former exist and common neighbors have weight at least one at $w$, so $\mathcal F_w\ge1/\upsilon$. Hence $d(w)=g+1$ by $\upsilon>z$, and $\mathcal F_w\le M<1$ excludes common neighbors, proving the induction.

At termination Lemma~\ref{lem:private-cross} with gap $\beta+\gamma$ omits a maximum in the reverse list, leaving
$wv_*$ of weight $\pi=\max\mathcal W_{wv_0}\ge A+\beta+\gamma\ge\upsilon+\gamma$.
If $\gamma>0$, each off-path common neighbor contributes at least $A(t\upsilon-1)\ge\beta$
and has weight $<0.85+\gamma<\pi$ at $w$, giving $\pi\ge2\upsilon-r>\max\{t,\sqrt2\}$.
For $\gamma=0$, $(g-1)\pi\ge\lambda-\upsilon\ge g/\upsilon$, so
$\pi+\upsilon\ge2\max\{\upsilon,\sqrt{g/(g-1)}\}\ge4/\sqrt3>3z\ge2\bar U+r$
since for $g\ge4$ the bound $\upsilon+4/\upsilon\le6z<8/\sqrt3$ gives $\upsilon>2/\sqrt3$.
Some pair sum in $U$ is below $\pi+\beta$, so all are at most $\pi$
by the forbidden interval and their spread $<2(0.85-c)<\beta$.
Thus $\pi\ge2\bar U>\max\{t,\sqrt2\}$ since $\bar U>c$ and $\bar U\ge\max\{r,t-r\}$.

Priority gives $d(v_*)\le g+1$, and $\mathcal F_v<1$ excludes $v_*\sim v$.
An earliest internal neighbor $u$ of $v_*$ would give an induced
continuation through $u$ with nonincreasing ratios ending at $\upsilon\le c_{v_*u}\le1/c_{uu^+}$ ($u^+$ is the old successor)
by $\mathcal F_u\le\mathcal F_v$ and greediness at $u$, forcing $1/\pi\ge A$.
Any weight $q>\upsilon$ at $v_*$ is private by maximality of $\pi$,
so $q+1/\pi\ge\upsilon+\pi>3/\sqrt2$ by comparison with $wv$,
contrary to Lemma~\ref{lem:steep}.
The exchange retaining $wv_*$ transfers a net amount in $[\beta,\pi-r]$
and gains only weights $\ge A$ at $v_0$, contradicting
Lemma~\ref{lem:correction} with $(\xi,\zeta)=(r,\upsilon)$.

For the upper bound, follow an increasing path. Put $g=\delta\ge3$, $A=\sqrt{2-2/g}$.
From degree $g$ stop when all weights are at most $A$.
We have $t\ge\lambda/g\ge A+1/(gA)=A/2+1/A>\sqrt2$,
and $d(w)\ge g+2$ at termination since $\upsilon>A$.
On every prefix $\beta=t-1/\upsilon>A/2$ and $2\chi>\beta$.
Indeed $\chi=\beta$ for one step. Otherwise $\upsilon<5/3$ by Lemma~\ref{lem:steep}.
The first step has share at least $1-t^{-2}$ in the mean for $1/\chi$.
Since $\psi(A)\ge1/(2\sqrt3)$, a negative discriminant gives
$2\chi\ge2t^2/(t+2\sqrt3)>t-3/5>\beta$.

Whenever $d(w)\ge g+2$, Lemma~\ref{lem:private-cross} with
gap $\beta+\gamma$ gives an entry of $\mathcal W_{wv_0}$ in
$[\beta+\gamma,1/\upsilon-\gamma]$. Thus $\gamma=0$,
since otherwise $\gamma>(t-1)/2>1/\upsilon-t/2$.
Every entry below $2\beta$ can be retained in that lemma,
so lies in $[\beta,1/\upsilon]$.
At termination this covers all of $\mathcal F_w$. Hence
$\upsilon\le2/t$, excluding length one. Also
$d(w)\ge\lambda\upsilon>2g-1$.

Thus $\lambda\ge2g\alpha$ and $\upsilon\le1/\alpha<4\alpha-2/A$,
less than twice the gap of every prefix. Hence $d(v)\le g+1$, else
retaining $\upsilon$ on the preceding prefix gives $\upsilon<1$.
Put $X=\mathcal W_{wv}$, $Y=\mathcal W_{vw}$ and $D=\sum X-\sum Y\ge\psi(\upsilon)$.
As $|X|-|Y|\ge g-1\ge\max\{2,|Y|-1\}$, match the predecessor weight $y\in Y$
to one $x\in X$ and each remaining term of $Y$ to two, leaving singletons.
Then $x-y>A/2-1/A\ge-\psi(A)>-D$.
The other $|X|-|Y|$ differences are positive since $2\beta>\upsilon$,
hence each at least $D$ by the forbidden interval, a contradiction.
\end{proof}

\begingroup\interlinepenalty=10000
\begin{lemma}\label{lem:second-five}
Suppose $d_1=\delta\ge3$, $\Delta\le d_1+2$, $\lambda>d_1+1$, and
\[
 t=1/r=\max\{x_{v_2}/x_{v_1}:v_1v_2\in E(G),\,d(v_1)=d_1\}.
\]
Some maximizing edge $v_1v_2$ has $d(v_2)=d_1+1$, $\mathcal{W}_{v_2v_1}\le \mathcal{W}_{v_1v_2}$, and all outgoing weights at both endpoints in $[r,t]$. Among maximizing edges with these properties choose one maximizing $x_{v_1}$. Then $c_{v_1i}\ge1$ for all $i\sim v_1$ and $w:=\max_{j\sim v_2}c_{v_2j}\in\mathcal W_{v_2v_1}$ satisfies $1<w<t$. If $d_1\le5$, then $c_{v_1i}\ge w$ for all $i\sim v_1$.
If $w>\sqrt t$, then $v_1,v_2$ have no common neighbor,
$c_{v_2i}\ge r+\psi(w)$ for $i\in N(v_2)\setminus\{v_1\}$ and
\begin{equation}\label{eq:common-peak}
 \lambda\ge d_1(r+w)-(d_1-1)/w.
\end{equation}
\end{lemma}
\endgroup
\begin{proof}
Since $d_1+1<\lambda<\Delta\le d_1+2$, Proposition~\ref{prop:priority-edge} applied to $[d_1+1,d_1+2]$ gives the required maximizing edge. Any common neighbor has weight at least $1$ at $v_1$, while $w\ge(\lambda-r)/d_1>1$ ensures $w\in \mathcal{W}_{v_2v_1}$, so every outgoing weight at $v_1$ is at least $1$.

Put $k=d_1$, $\theta=1-1/w$, $m_0=r+\psi(w)$ and take $c_{v_2v_3}=w$.
It suffices to consider $w>\sqrt t$ or, for $k\le5$, a common
neighbor of $v_1,v_2$ with weight below $rw$ at $v_2$. In the first case
$r>1/w^2$ gives $m_0>1$. In the second,
$k+1<\lambda<r(1+w)+(k-1)w$ gives
$r>(6-4w)/(1+w)>2/w-w$. Thus $m_0>1/w$ in either case.

Put $\xi=\max_{j\sim v_3}c_{v_3j}$.
By the consequence of Lemma~\ref{lem:price-stop},
$\xi\ge w$ and $w-1/\xi>1-r$ force
$\min\{t,\xi\}\le(k+2)/\lambda<1+1/(k+1)<t$.
Thus $\xi<t$, since $\xi\ge t$ would meet both conditions.
Along $v_1v_2v_3$ we have $\chi=t-1/w>t-1$, whence $\mathcal{W}_{v_3v_1}\le \mathcal{W}_{v_1v_3}$ and $d(v_3)\ge d_1+1$.

Put $Q=\mathcal W_{v_3v_2}$. If $x=c_{v_3v_4}\le\min(Q\cup\{r\})$,
all weights at $v_4$ are at least $x$. Otherwise a least weight $y<x$
continues the path without a chord ($xy<r/w$ would belong to $Q$).
Extend as in Lemma~\ref{lem:price-stop}. The last degree exceeds
$k$ since $1/y>t$, giving $\lambda\ge(k+1)t-1>kt\ge\lambda$.
Thus $\xi<t$ and \eqref{eq:private} give
$\mathcal W_{v_3v_4}\le\mathcal W_{v_4v_3}$ and $d(v_4)<d(v_3)$. If $x<r$, then $1/x>t$ forces $d(v_4)>k$.

Now take $v_4$ private to $v_3$ against $v_2$ with $x=\min Q\le r$. All weights at $v_4$ are at least
$1/w\in\mathcal W_{v_3v_4}$, since a smaller common weight $y$
gives $xy<r/w$ in $Q$, below $x$.
If $x<1/w$, then $d(v_4)>k$. Indeed degree $k$ forces $x=r<1/w$,
making $v_4v_3$ eligible by Proposition~\ref{prop:priority-edge}
despite $x_{v_4}=wx_{v_1}>x_{v_1}$.
If $x=1/w$, then $w=t$ and $\xi<t$ gives $Q\le r$ by comparison
with $r$, so $\xi\le1$. Either way $d(v_3)=k+2$.

Along $v_3v_2v_1$ put $\chi'=t-1/w+\gamma$ and
$h=\min\{x,r/w\}$, a lower bound at $v_3$.
Lemma~\ref{lem:private-cross} gives $\chi'\le t-h$, excluding
$v_1v_4$ since then $x\ge r/w$ and $\gamma\ge1-r/w$.
It also allows retaining any private edge at $v_3$ of weight
$a<h+\chi'$ with $\chi'\le\alpha\le t-a$.
If $x=1/w$, then $\xi\ge\lambda/(k+2)>r$ is private since
common neighbors with $v_1$ have weight at most $t/(tw)=r$ at $v_3$. But $\xi\le1<r^2+\chi'$
gives $\xi\le t-\chi'\le r$.
Thus $x<1/w$. Retaining $v_3v_4$ since $x<h+\chi'$
contradicts Lemma~\ref{lem:correction} with
$(\sigma,\xi,\zeta)=(-1,-t,-1/w)$.

Hence $Q>r$.
Put $P=\mathcal W_{v_2v_3}$ and let $\gamma$ sum the weights at $v_2$ to its
$g=k-|P|$ common neighbors with $v_3$. Comparing with $r\in P$ gives
\[
 \beta:=\sum Q-\sum P=\psi(w)+\theta\gamma,\qquad Q\ge m:=r+\beta\ge m_0>1/w.
\]

Pad $P$ with zeros to size $|Q|$ and pair the lists arbitrarily.
Starting with the difference against $r$, add all negative differences.
Each has magnitude below $w-1/w\le\beta$, so no partial sum can drop below $\beta$
by the forbidden interval. As the total is $\beta$, no other pair has positive difference.
Thus $d(v_3)=k+1$ and all entries of $P$ off $v_2v_1$ dominate $Q$.
The least-weight comparison above now gives $c_{v_3i}\ge r$ for all $i$,
so $\gamma\ge gwr$. A common neighbor of $v_1,v_2$ has weight
at least $wr$ at $v_2$ if adjacent to $v_3$, and at least
$m_0>wr$ otherwise. This excludes the low common weight.
We thus have $w>\sqrt t$. If $g\ge1$, then
$m\ge wr+\psi(w)>w$, so $P$ consists of $r$ alone.
Hence $g=k-1\ge2$ and
$\xi+r\ge m+r\ge2wr+\psi(w)>w+1/w>2$.
Thus $\xi>2-r>1+1/(k+1)$, contradicting the path bound
since $\xi>w$ and $w-1/\xi>\psi(w)>1-r$.
Thus $g=0$. All weights at $v_2$ off $v_1$ are at least
$m_0>1$ by the pairing and $w\ge m_0$, excluding common neighbors.
The row at $v_3$ gives $\lambda\ge1/w+km_0$, excluding $w=t$ since $\lambda\le kt$.
\end{proof}

\section{Minimum degree two or average degree at most \texorpdfstring{$15/4$}{15/4}}\label{sec:low}
\begin{proposition}\label{prop:low}
If $\delta=2$ or $\bar d\le15/4$, then $G$ is almost regular.
\end{proposition}
\begin{proof}
Suppose otherwise. Then $\Delta\ge4$ and $\lambda>\sqrt8$ by Proposition~\ref{prop:priority-edge}.
If $\delta\ge3$, then $\Delta\ge5$ and $\lambda>91/24$ by Proposition~\ref{prop:no-eight-wide}.
Yet $3<\bar d\le15/4$ gives $\lambda<\sqrt{12}$ for $a=4$ and
$\lambda<(3+\sqrt{21})/2<91/24$ otherwise by \eqref{eq:initial-window},
since then $c=3p/q\ge1$ with equality excluded by Proposition~\ref{prop:exact-contact}.
Thus $\delta=2$.

Take $v_1$ of minimum entry if $\lambda<3$, any degree-two vertex
otherwise. Normalize $x_{v_1}=1$. Its neighbor entries satisfy
$S\ge T=\lambda-S\ge1$ by minimality of $x_{v_1}$ or $S<2$. Take $v_2$ of entry $\omega=S$.
Then $d(v_2)\ge3$ since $\lambda-1/\omega>2$. Degree at least four
gives by \eqref{eq:private}, with $f(t)=3t-2/t$,
$\lambda\ge f(\omega)\ge f(\lambda/2)>\lambda$ for nonadjacent
neighbors, and $\lambda\ge2\omega+(T-1)/\omega>\omega+T$ otherwise.
Thus $d(v_2)=3$, so Lemma~\ref{lem:steep} gives
$\lambda\le3\sqrt2-1/\omega<15/4$, whence $\Delta=4$ by Proposition~\ref{prop:no-eight-wide}.

Since $d<\lambda<d+1$, we have $\lambda\ne3$. For $\lambda<3$ take $u_1u_2$ by Proposition~\ref{prop:priority-edge}
on $[2,3]$. If $u_1\sim v_1$, then $v_1$ would also qualify as $u_2$, contradicting $d(u_1)-d(v_1)=2$.
For $\lambda>3$ take $u_1$ of maximum entry and $u_2$ of minimum entry
in $N(u_1)$. Varying $v_1$ above excludes every degree-two neighbor
of $u_1$.

Order the weights at $u_1$ as $x=c_{u_1u_2}\le w\le z\le y$.
We claim $2y\le\lambda-1/x$. Otherwise
$\mathcal W_{u_1u_2}\le\mathcal W_{u_2u_1}$ by priority for $\lambda<3$.
For $\lambda>3$, $3x-1/x<y\le1$ gives $x<7/9$, so a reversed pair
would give a weight at $u_2$ at most $y+x-1/x<1/2$.
Thus all private weights there are at least $x$ by the degree order.
A common neighbor forces $\lambda\ge1/x+1+x>3$, hence $y\le1$.
For a private $y$-edge all forward weights at $u_2$ are at least $y$,
and for a common one use $y/x+x\ge2y$, proving the claim.

Pair $(x,y),(w,z)$ and put $\alpha=\min\{x+y,w+z\}$.
By $2y\le\lambda-1/x$ we have
$\alpha\ge x+z\ge\max\{2x,1/x\}$. Also $x>2/\lambda$,
since equality forces $y=\lambda/4=x$, contrary to $\lambda>\sqrt8$.
Hence
\[
 \lambda-2\alpha=|(y-z)-(w-x)|\le y-x
 \le\min\{x+y-2x,w+z-1/x\}\le J:=\alpha-2/\alpha.
\]
Thus $\lambda\le f(\alpha)$ and $\alpha>\sqrt2$.
Also $y\le1$ (for $\lambda<3$ use $x\le\lambda/4$),
so $y-x\le1-1/\alpha$ and $\lambda\le2\alpha+1-1/\alpha$.

If $v_1$ lies in no triangle, match the endpoint of a shortest path
from $u_1$ to $N(v_1)$ to the pair containing its first edge,
and the other neighbor to the other pair. Choose $v_2$ of entry $\omega$
at least its matched sum, preferring $S$. Both totals are $\lambda$,
so this is possible. Using $T$ requires $T>\alpha$,
still forcing degree three by $f(T)>\lambda$.

Order the other weights at $v_2$ as $\beta\le\gamma$. If $\gamma\ge\alpha$,
then $\gamma,\omega>\sqrt2$. At the neighbor reached by $\gamma$ there
are at least two more weights because $\lambda-1/\gamma>2$.
Lemma~\ref{lem:steep} gives $\lambda\ge2\gamma+2/\omega-1/\gamma>2\alpha+1-1/\alpha$,
a contradiction. Hence $\gamma<\alpha$.

If $\dist_G(u_1,v_2)\le2$, take a path $P_0$ of length at most two, starting with $u_1u_2$ if possible and allowing a chord. Denote its endpoint weights by $\xi,g$. Pick $\zeta\in\mathcal W_{u_1v_2}$ (degree difference), using $u_2$ if private. Thus one of $\xi,\zeta$ equals $x$, and $g\in\{\beta,\gamma\}$ since $v_1\not\sim u_1$. Then $\xi+\zeta\le x+y\le\lambda-\alpha<\lambda-\gamma\le g+1/\omega$ and $\zeta\ge x>1/\omega$ (use $x>2/\lambda$ for $S$ and $1/x\le\alpha<T$ if we chose $T$). The path alone gives $\chi(P_0)=g-\xi$ even with a chord. Thus $0<\zeta-1/\omega<\chi(P_0)$, so exchanging the $\zeta$-edge with $v_2v_1$ contradicts minimality.

Replace $G[\{u_1,v_1,v_2\}]$ by $K_1\cup K_2$.
Put $r=1/\omega$, $L=\lambda-\omega$, $D=(\gamma-L)_+$.
Give $K_1$ a pair of sum at most $\omega$ (the pair matched to $v_2$
when specified) and the largest of
$L,\beta,\gamma$, namely $L+D$, preferring $L$ in ties. If $D>0$ then $\beta<\psi(\omega)$, forcing
a triangle with $\beta=T/\omega\le L$. Pair the other two weights
$\beta\le\gamma-D$ with $h'\ge h$ from the unused pair.
Then $A=\lambda-\beta-h'$, $B=\lambda-\gamma+D-h$ satisfy
$A+B\ge\alpha+r+D$, $|A-B|\le\max\{J,\gamma-\beta\}$.
Since $\gamma-\beta=2\gamma+r-\lambda<r$,
\[
 (A+B)^2-4-r(\gamma-\beta)
 \ge(\alpha+r)^2-4-r(2L+r-\lambda)
 =\alpha J-r(\lambda-2\alpha)\ge(\alpha-r)J>J^2 .
\]
Thus $AB>1$ and $A,B>0$.

Without a triangle, if the chosen path ends at $v_2$, it runs from $K_1$ to $K_2$ after the exchange. If the chosen path ends at the other neighbor of $v_1$, it starts at $K_2$ and reaches $K_1$ via the edge of weight $L$, even when the path has length one. For a triangle and $D=0$ the two edges to the other neighbor join the parts.
For $D>0$ either pair fits $K_1$ as $\gamma<\alpha$.
Here $L,\beta$ share an exterior end and go to opposite ends of $K_2$.
Take a shortest path from $u_1$ to either exterior end of $v_2$
and assign the pair containing its first edge opposite its terminal attachment.

The preceding assignments and $\dist_G(u_1,v_2)\ge3$ ensure simplicity. Preserve both weights on each exterior edge.
Every exterior component stays attached.
The sum at $K_1$ is at most $\lambda$, and $AB>1$ permits reciprocal
weights below $A,B$ on $K_2$, contradicting \eqref{eq:reciprocal}.
\end{proof}

\section{Spectral bounds from rounding neighbor counts}\label{sec:rounding}
Suppose $G$ is not almost regular. By $\delta\ge2$ and Propositions~\ref{prop:low} and~\ref{prop:exact-contact}, $\delta\ge3$, $\bar d>15/4$, $n\ge2b+2$ and $c\notin\mathbb Z$. Thus $q\ge na/(a+b)>\max(a,b)$. All comparison graphs below have $P$ independent. Write $c=ap/q=k+\theta_c$ with $k=\lfloor c\rfloor$ and $0<\theta_c<1$.

If $d=3$, fewer than $n/4$ vertices of $F$ have degree three, so $ap\le bq$ forces $(a,b)=(3,4)$ and $c<1$. Thus $b\ge4$ throughout, and $d\ge4$ when $c>1$.
For $c<1$ the $ap$ edges from $P$ may have distinct ends in $Q$. Independence of $N(P)$ then requires
\begin{equation}\label{eq:forward}
 (b-1)ap\le b(q-ap).
\end{equation}

For each quotient matrix below, symmetrization by the square roots of the class sizes gives $\nu\ge\bar d$ for its Perron root. The right side of \eqref{eq:trial} vanishes for the prescribed class and edge counts with the corresponding Perron entries, even if no graph realizes the quotient.

For the three-class quotient split $Q$ into $Q_+,Q_-$ with respective neighbor counts in $P$ of $k_+=k+1$, $k_-=k$ and sizes $q_+=ap-kq$, $q_-=q-q_+$. For $r=b-k$ assign $m_{+-}=\min\{(r-1)q_+,rq_-\}$ edges between them. With $\xi_\pm=m_{+-}/q_\pm$ and $j=(k+1)q_+/p$, the quotient matrix and Perron vector are
\[
 \begin{pmatrix}0&j&a-j\\ k+1&r-1-\xi_+&\xi_+\\ k&\xi_-&r-\xi_-\end{pmatrix},
 \qquad (y_0,y_+,y_-)^\top.
\]
Take $\iota_Q=1$ if the first term gives the minimum and $0$ if the second does, breaking ties arbitrarily. Subtracting the eigenvalue equations gives $\alpha=y_0-y_-\ne0$ and
\[
 \varrho:=\frac{y_+-y_-}{\alpha}=\frac{1}{\nu+\iota_Q\xi_-+(1-\iota_Q)(1+\xi_+)},\qquad
 \frac{sy_-}{\alpha}=\nu+k+(\xi_--j)\varrho.
\]

In the minimizer $G$, split $Q'$ into $Q'_+,Q'_-$ according as $d_{P'}(v)>k$ or not.
Form $\mathbf z$ by repeating $y_0,y_+,y_-$ on $P',Q'_+,Q'_-$, writing $U_i=y_i/\alpha$.
Put $\delta_v=s(b-d(v))$ on $Q'$ and $r_i=\sum_{v\in Q'_i}\delta_v$ for $i=\pm$.
Let $J=+$ if $\iota_Q=1$, $-$ otherwise, and set
$\zeta=\nu\varrho^2$ or $2\varrho-(\nu+1)\varrho^2$, respectively.
For $C=1-\zeta\ge1-1/\nu$, $B_i=\indicator_{i=J}\varrho^2$, put
\[
 g_i=C+B_i-(U_0-U_i)^2,\qquad F_i=(b-\nu)U_i^2-bB_i+k_i g_i.
\]
Then $g_+\ge0\ge g_-$ and $F_+=F_-$ by $(\nu-b)U_-=k+\xi_-\varrho$ and the formula for $\varrho$.

With $H_i=e(P',Q'_i)$, substitute
\[
 e(Q'_+,Q'_-)=b|Q'_J|-s r_J-H_J-2e(Q'_J),\qquad
 \sum H_i=a|P'|+s r_P-2m_P
\]
in \eqref{eq:trial},
using $-(U_0-U_i)^2=g_i-C-B_i$.
After division by $\alpha^2$ the size terms are
\[
 [(a-\nu)U_0^2-aC]|P'|+F_-|Q'|=K(r_Q-r_P),
\]
where $K=(a-\nu)U_0^2-aC-F_-$, since the size terms cancel at $(p,q)$.
Thus with $\gamma_P=s(U_0^2-C)-K$, $\gamma_i=K-s(U_i^2-B_i)$,
\[
\frac{(\lambda-\nu)\|\mathbf z\|^2-\varepsilon}{\alpha^2}
=\gamma_P r_P+2Cm_P+2\varrho^2 e(Q'_J)
 +\sum_{i=\pm}[\gamma_i r_i+g_i(H_i-k_i|Q'_i|)].
\]
Since $\gamma_--\gamma_+=2s\varrho[U_-+(1-\iota_Q)\varrho]>0$ and
$g_i(H_i-k_i|Q'_i|)\ge0$, we obtain
\begin{equation}\label{eq:deviation}
 \varepsilon+\alpha^2[\gamma_P r_P+\gamma_+r_Q+2(1-1/\nu)m_P+2(1-\iota_Q)\varrho^2e(Q'_-)]\le(\lambda-\nu)\|\mathbf z\|^2 .
\end{equation}
Using $(a-\nu)y_-/\alpha=\nu-j\varrho$ and $(\nu-b)y_-/\alpha=k+\xi_-\varrho$ gives
\begin{align*}
 \gamma_P&=\nu+2k+2\xi_-\varrho-(1-\iota_Q)r\varrho^2-(b+k)\zeta,\\
 \gamma_+&=f_\nu(\varrho)+2(a-j)\varrho(1-\varrho)+2(1-\iota_Q)[k+1+(a+k+1)\xi_+]\varrho^2,\\
 f_\nu(\varrho)&=\nu-2(\nu+a+k+1)\varrho+[(a+k+2)\nu+2a]\varrho^2 .
\end{align*}
Suppose $\max\{d,15/4\}\le L\le\nu$. Since $\xi_-=r$ when $\iota_Q=0$, $\gamma_P\ge L+2k-(b+k)/L=:c_P$. Since $f_\nu'(1/\nu)=-2\nu+2+4a/\nu<0$, $\gamma_+\ge f_\nu(1/\nu)\ge L-2-(a+k)/L+2a/L^2=:c_Q$. Here $a+k\le2d$, with $k=0$ and $L\ge15/4$ when $d=3$, and $c_Q>L-4\ge0$ when $d\ge4$. Thus $c_P>c_Q>0$, whence~$\lambda>\nu$.

\begin{lemma}\label{lem:star-bound}
Let $d_i,y_i\in\mathbb R$ ($1\le i\le M$) satisfy $\sum_i d_i=0$ and $|d_i|\le A$. Then for all $\omega>0$ and $h\in\mathbb R$,
$\sum_i d_i y_i^2-\omega\sum_i(y_i-h)^2\le(A^2/\omega)\sum_i y_i^2$.
\end{lemma}
\begin{proof}
Let $u$ be the mean of the $y_i$. Cauchy--Schwarz gives
$\sum_i d_i(y_i-u)(y_i+u)\le2A\|\mathbf y\|\|\mathbf y-h\mathbf1\|$, and completing the square yields the bound.
\end{proof}

Call $s_i-\Lambda$ the \emph{row-sum deviation} in \eqref{eq:reciprocal}, and $z_i^2(s_i-\Lambda)$ its weighted value.
For a star with weight $\omega$ from each leaf to the center and center entry $\omega h$, the edge squares sum to $\omega\sum_i(y_i-h)^2$. For one edge of unit weight take $\omega=2$ and $h$ the mean of its endpoint entries.

To distribute the row-sum deviations, index a cycle of length $N$ modulo $N$. For deviations $\beta(b_{i-1}-b_i)$, assign $-\beta b_i$ and $\beta b_i$ to vertices $i$ and $i+1$, respectively. Joining the two vertices by a unit-weight edge or a two-edge path through a common center leaves a residual coefficient of at most $\beta^2 b_i^2/\omega$ at each end after subtracting the square terms.

A zero-sum list of range at most $1$ can be ordered with partial sums in a unit interval containing $0$. Two terms of opposite signs cannot both take a sum outside it. Subtract the partial sums from its midpoint to obtain $(b_{i-1}-b_i)$ with $|b_i|\le1/2$. For $N\ge4$ separate any two terms, say $\alpha\ge|\beta|$
after sign and order choices. Between them take other nonpositive terms
in nondecreasing order until their total magnitude $\sigma\ge\beta$
(take at least one). The partial sums span at most one since
$\sigma+(-\beta)_+\le1-\alpha+|\beta|$. If all others were taken,
the last would exceed $\alpha$ in magnitude, so the first would have
sufficed. Continue as before. For balanced integers of mean $f$ use floor differences $\lfloor if+\theta\rfloor-\lfloor(i-1)f+\theta\rfloor$.

A balanced list in $[2,N-1]$ of even sum
has a realization containing a prescribed Hamilton cycle $C$ if degrees
of multiplicity two occur at nonadjacent vertices. After removing $C$,
complement in $K_N-C$ if needed for maximum $R\le N/2-1$, then subtract
the largest possible even constant. List vertices in cyclic order with
the remaining multiplicities and pair opposite positions. Without repetitions
only length two needs the hypothesis.

Otherwise all occur once or twice, so the length $2k>N\ge6$. Neighbors
span at most three steps. Write $E_i=x_ix_{i+k}$, indexing the list modulo $2k$ and the
diameters modulo $k$. Process the original doubled pairs $E_i,E_{i+1}$
in any order, skipping those no longer doubled. Replace $E_{i+1},E_{i+2}$
by $x_{i+1}x_{i+k+2},x_{i+2}x_{i+k+1}$.
The operation slots are disjoint, being translates of disjoint pairs.
Both ends of the doubled edge were saturated, so no new double arises.
The new list distance $k-1$ suffices even for $k=4$, when only the
two doubled ends can repeat and neighbors involving a singleton
have list distance at most two.
Restore the constant by Hamilton cycles using Dirac's theorem~\cite[Theorem~3]{Dirac}
since before each the unused minimum degree is at least $N-1-R\ge N/2$. Undo complementation if needed and restore $C$.

Give successive vertices of $Y$ consecutive cyclic intervals in $X$, continuing where the last interval ended. Relabel $X$ to realize any prescribed balanced row counts of the correct sum. This works independently for each class of columns, since column sizes at most $N=|X|$ ensure that no row needs more than the class size. Suppose the $q_0$ vertices of $Y$ each need $h$ neighbors in $X$ and the $N$ vertices of $X$ must attain degree $g$ by adding edges inside $X$. Put $R=\max\{g,h\}$, $T=N+q_0$. Assume $|g-h|=1$, $h\ge1$, $T\ge\max\{2R,5\}$ and $Ng-q_0h$ even and nonnegative.
Then $hT>R^2$ and $N\ge hT/(2R-1)>h$.
The balanced residual degrees in $X$ are realizable since their mean
$\zeta$ satisfies $\zeta+1=2R-hT/N<N$.

\begin{lemma}\label{lem:run-route}
For $N\ge2$ cyclically ordered rows, prescribe balanced nonnegative counts into each class of centers. Within a class write $q$ for its size and $H\le N$ for the prescribed degree of each center, so the counts sum to $qH$. With $|b_i|\le1/2$ and $b_{i-1}-b_i$ of range at most one, there is a simple bipartite realization routing each cycle step through a common center and repeating a center at row $i$ only if $|b_{i-1}-b_i|\le1/2$, under either of the following conditions.
\begin{enumerate}
\item One class has mean at least two and $H\ge2$.
\item $N\ge4$ is even and two classes have means in $(1,2)$ and either both degrees are even or they are consecutive integers at least two with the two counts summing to three in every row.
\end{enumerate}
For even $N\ge4$ and one even-degree class of mean in $(1,2)$,
we may add a degree-two class bringing row totals to three and suppress
its centers into row edges, giving alternate direct steps.
\end{lemma}
\begin{proof}
Fill unused classes cyclically. In (i) use $Q=\lceil2N/H\rceil$ centers
for two incidences per row plus one on the $T=QH-2N<H$ rows of largest count,
leaving balanced counts. Mark these $T$ rows. Let $L,U$ count unmarked
and marked rows cumulatively on the repeated list.
On nondecreasing integer cuts $p_{j+Q}=p_j+N$, the monotone map
$p_j\mapsto H+L(p_{j-2})+U(p_{j-3})$ preserves the sum over one period since $QH=2(N-T)+3T$.
Its iterates are bounded, so the coordinatewise maximum over an eventual
cycle is fixed (its image dominates it with equal sum).

Join block $(p_{j-1},p_j]$ to $j,j+1$ and its marks also to $j+2$ modulo $Q$.
With sizes $s_j$ and mark counts $t_j$ this gives $s_{j-1}+s_j+t_{j-2}=H$.
If a block is empty, say $s_0=0$, alternating sums force $Q$ even, $\sum_{j\text{ odd}}t_j=T/2$
and each odd size at least $H-T/2>1$. Move the first row of every odd block
$j$ back one block, replacing neighbor $j+1$ by $j-1$ (unchanged if $Q=2$). A moved mark keeps its original third neighbor.

Use center $j$ between blocks $j-1$ and $j$. Within block $j$ either $j$ or $j+1$ is available.
Two consecutive rows cannot both forbid a repeat. Otherwise the two differences of modulus greater than $1/2$ would either have opposite signs, contradicting the range bound, or have the same sign, contradicting $|b_{i-1}-b_{i+1}|\le1$.
At a row forbidding a repeat, the two incident steps together have both block centers available, so we can choose distinct centers for them. No step belongs to two such rows. The choices are therefore independent, and each remaining step may use any available center.

In (ii) assign the two alternating perfect matchings of the row cycle to the two classes. For odd $H$ choose its matching with a mixed
pair (unequal counts), hence at least two since $qH$ is even.
Transfer every pair of ones in it to the other class. The remaining pairs
each use rows of combined demand at least three, leaving at least
$qH/3\ge q$ free incidences. Join $q$ of these, including ends on
two mixed pairs, to a dummy vertex.

Pair remaining free ends within classes (at most one per row per class), in the suppressed class across cyclic halves (if only two,
choose its initial matching to miss that pair). Transferred pairs avoid free ends. Off the dummy star each class is thus the union of two matchings, possibly with parallel pairs, and admits a proper two-edge-coloring.

Use the $q$ centers as colors, allowing unused colors initially. With a dummy, color its star first and extend greedily for $q\ge3$
(for $q=2$ the star meets two isolated edges).
When two color sizes differ by at least two, swap them on a path component of their union with one more edge of the larger color. This decreases the sum of
squared sizes. Once the sizes are equal each color meets $H$ distinct rows, with
$H/2$ edges without a dummy and $(H+1)/2$ edges including one dummy
edge~otherwise.
\end{proof}
For deviations $\beta(b_{i-1}-b_i)$, at each center of weight $\omega>0$ the combined coefficients sum to zero with moduli at most $|\beta|/2$. Hence Lemma~\ref{lem:star-bound} costs at most $\beta^2/(4\omega)$ per used center at each row, with at most two per row (use $\omega=2$ for a unit-weight direct step). Thus the cost per row is at most $\beta^2/(2\min\omega)$ over the classes used.

For two consecutive degrees on $X$, use trial entries $\alpha,\eta>0$ on $X,Y$. Give the centers degree $h_0$ and $X$ degrees $r=M+j$ ($M\ge1$, $j=0,1$) of mean $\bar r=M+t$ ($0\le t<1$) in the bipartite graph. Let $X_r$ be the class of degree $r$. Each additional neighbor in $Y$ replaces one of entry $\eta-\vartheta>0$ and outgoing weight $(\eta-\vartheta)/\alpha$ from $X$. For $\gamma_0\in\mathbb R$ put
$w=\alpha/\eta$, $u=\vartheta/\eta$, $z=t+\gamma_0\alpha\vartheta$, and $\zeta=(M+zu)(M+1+(z-1)u)$.
Assign $\omega_r=[r+(z-j)u]/(rw)$ from degree $r$ in $X$ to $Y$, with $\omega_M,\omega_{M+1}>0$. Relative to the mean neighbor count, every vertex in $X$ has row-sum deviation $r\omega_r-\bar r/w-(r-\bar r)(\eta-\vartheta)/\alpha=\gamma_0\vartheta^2$. Weighting the two classes by their edge shares $M(1-t)/\bar r$ and $(M+1)t/\bar r$ gives $1/\omega_{M+1}-1/\omega_M=\gamma\vartheta$ and mean center row-sum deviation $h_0(\overline{1/\omega}-w)=\psi\vartheta^2$,~where
\[
 \gamma=\frac{w(M+z)}{\eta\zeta},\qquad
 \psi=\frac{wh_0}{\eta^2\zeta}
 \left[z(1-z)-\frac{M(M+1)\gamma_0\alpha\eta}{\bar r}\right].
\]

For $M\ge2$, $h_0\ge3$, $\vartheta=\eta-\alpha$,
$1\in\{\alpha,\eta\}$ and $|\vartheta|\le1/16$, take
$\gamma_0=1/8$ if $M=2$, $1/12$~\mbox{otherwise. Then}
\begin{equation}\label{eq:adjacent-cost}
 \psi<0,\qquad\psi+\tfrac12\gamma^2\max_r\omega_r<\gamma_0.
\end{equation}
Indeed $|u|\le1/15$, $|z-t|<0.009$, $w\omega_r<1.034$ and
$\zeta\ge(M-1/15)(M+1)\ge(M+0.4)^2$ since $(z-t)u\ge0$.
Since $M(M+1)\gamma_0/\bar r\ge1/(3+t)$, the subtracted term in brackets is at least
$15/[16(3+t)]\ge15(5-t)/256>0.29-0.06z>z(1-z)$.
Thus after multiplication by $\eta^3\zeta/\alpha$ the second left side is at most
\[
 3[z(1-z)-0.29+0.06z]+\max\{0.517,0.09(2+z)^2\}
 <0.57<\gamma_0\eta^3\zeta/\alpha ,
\]
using $(M+z)/(M+0.4)\le\max\{1,(2+z)/2.4\}$.
For counts into $X_{M+1}$ ordered by floor differences the centered deviations in $Y$ are $\gamma\vartheta(b_{i-1}-b_i)$, so we can use Lemma~\ref{lem:run-route} with rows $Y$, classes $X_r$ of degree $r$ and weights $1/\omega_r$ whenever its count conditions hold.

We first construct the comparison graph for $c<1$. Then $\theta_*=n/p>a+1$. Put $\ell=b-1$. For $s=-1$ we have $n>bp$, so $\bar d=b-p/n>b-1/b$.
Grow the forest from $P$ to depth $d_0$, with $a$ children per root and $\ell$ per other internal vertex. Take $d_0\ge1$ minimal with $0<n''\le\ell n'$, where $n'=ap\ell^{d_0-1}$ is the last-level size and $n''=n-p[1+a(\ell^{d_0}-1)/(\ell-1)]$ the remaining size at level $d_0+1$. Both $n'$ and $bn''$ are even.

Label the two levels $A,B$ so adding $\min\{bn'',\ell n'\}$ interlevel edges leaves residual degrees only in $A$. Denote its required degree before adding edges by $d_A$, its mean neighbor count in $B$ by $\xi$, and mean counts from level $d_0$ to $d_0+1$ and back by $\xi_{\to},\xi_{\leftarrow}$.
In \emph{Type~$\mathrm I$} ($bn''\le\ell n'$), $A$ is level $d_0$ and $(d_A,\xi,\xi_{\to},\xi_{\leftarrow})=(\ell,bn''/n',\xi,b)$. In \emph{Type~$\mathrm{II}$} ($bn''\ge\ell n'$), $A$ is level $d_0+1$ and $(d_A,\xi,\xi_{\to},\xi_{\leftarrow})=(b,\ell n'/n'',\ell,\xi)$. If $bn''=\ell n'$, either labeling works. For $d_0=1$ these are the cases $(\iota_Q,\xi)=(0,\xi_+),(1,\xi_-)$ of the partition for $k=0$.

Write $n_A=|A|$, $n_B=|B|$. Apply the cyclic interval construction with $X=A$, $Y=B$, $R=b$.
The residual sum is even and $T=n'+n''\ge2b$, since $T=n-p$ for $d_0=1,p\le2$
and otherwise $n'\ge3\ell$.

Let $\nu=b+\eta$ and $\mathbf y$ be the Perron root and vector of the level quotient matrix, and $\bar y$ the mean of $\mathbf y$ weighted by level sizes. Put $h_i=y_{i-1}-y_i$ and $\sigma_2=y_{d_0+1}$. The eigenvalue equations read
\begin{equation}\label{eq:sf-radial}
\begin{gathered}
 \eta\bar y=sy_0/\theta_*,\quad ay_1=\nu y_0,\quad
 h_i=\ell h_{i+1}+\eta y_i\quad(1\le i<d_0),\\
 h_{d_0}=\eta y_{d_0}+\xi_{\to} h_{d_0+1},\qquad
 \xi_{\leftarrow} h_{d_0+1}=\eta \sigma_2.
\end{gathered}
\end{equation}
Thus $sh_i>0$ and $|h_i|\ge \ell|h_{i+1}|$, with $h_{d_0}=(\nu+\xi)h_{d_0+1}$ in Type~$\mathrm I$.

Write $\eta=s\omega$, $0<\omega<1$, $\phi(y)=(y-a/y)/\ell$. For $0<x\le b$ define $\omega_x\in(0,1/b)$ as the solution $t$ of
$t[(b+st)^2-a+(b+st+1)x]=x$, equivalently $t/x=s(1/\phi(b+st)-1)$. The latter right side decreases strictly from positive to negative on $[0,1/b]$, so $\omega_x$ increases and $\omega_x/x$ decreases. Substitution gives
$\omega_b=1/(b+\sqrt{b^2+s})<0.13$, $\omega_1<1/b^2$.
Except at depth one in Type~$\mathrm I$, $s(1/\phi(\nu)-1)=|h_2|/y_2$ equals $\omega/\xi$ at depth one and is at least $\omega$ otherwise. Thus $\omega=\omega_\xi$ or $\omega\le\omega_1$, respectively.

Normalize $\sigma_2=1$ and put $h=h_{d_0+1}$,
$(\sigma_0,\sigma_1)=(y_{d_0-1},1+h)$. At minimal depth $|h|<1/b^2$.
Indeed at depth one in Type~$\mathrm I$ we have $s/h=b(\nu+1+\xi)$,
$\sigma_0=a/b$, and otherwise $\omega/\xi_{\leftarrow}\le\omega_1$.
For direct Type~$\mathrm{II}$ at depth one with $b\ge7,\xi<1$,
we have $\nu^2-a\ge b^2-b-1$ (use $\nu\ge b$ for $s=1$
and $\nu\ge b-1/b$ otherwise), so $|h|\le1/(b^2-b-1)$.
In all cases $|h|\le1/16$ and $\sigma_0\ge0.70$, even $\sigma_0\ge3/4$
in Type~$\mathrm I$. For $s=1$ we have $\sigma_0\ge1$. For $s=-1$ at depth one,
$\sigma_0=a(1+h)/\nu\ge45/64$ and $\sigma_0=a/b$ in Type~$\mathrm I$.
At greater depth with $s=-1$, $\sigma_0\ge y_1\ge8/9$ since
$|1-y_1|\le|h_1|/(\ell-1)\le y_1/[b(\ell-1)]$.

\begin{proposition}\label{prop:tree-round}
Assume $c<1$, keep the notation of \eqref{eq:sf-radial}, and normalize $\sigma_2=1$, $h=h_{d_0+1}$.
There exists an almost regular graph $G_0\in\mathcal G(n,m)$ such that
\begin{equation}\label{eq:sf-sharp-ub}
 \lambda-\nu\le\rho(G_0)-\nu\le \gamma_0h^2,\quad
 \gamma_0=\begin{cases}1/8,&\text{Type }\mathrm{I}\text{ or }d_A-2<\xi<3,\\
 1/12,&\text{otherwise}.\end{cases}
\end{equation}
If $\xi\in\mathbb Z$, take $\gamma_0=0$. For $b\ge7$ and
$0<\xi=\ell ap/(n-p-ap)\le\max\{1,b/10\}$ one may take
Type~$\mathrm{II}$ directly at depth one with $\gamma_0=\min\{1/12,1/(b+2)\}$.
\end{proposition}
\begin{proof}
Let $p_0$ be the denominator of $\xi$ in lowest terms. Prescribe $\xi_i=\xi+e_{i-1}-e_i$ neighbors in $B$ for $i\in A$, where $e_i=\{(i+1)\xi\}-(p_0-1)/(2p_0)$. Thus $|e_i|\le1/2$ and $\sum_{i=1}^{n_A}e_i^2=n_A(1-p_0^{-2})/12$.

For integral $\xi$ realize the quotient exactly. If $\xi=1$, use a connected $(d_A-1)$-regular graph on $A$. Otherwise the bipartite minimum degree is at least two, so join components by exchanging same-side ends of cycle edges.
For noninteger $\xi\ge2$ with $\xi>d_A-2$, use \eqref{eq:adjacent-cost} with $h_0=2b-1-d_A$, trial entries $(\sigma_1,1)$ and $\vartheta=-h$ in Type~$\mathrm I$, or $(1,\sigma_1)$ and $\vartheta=h$ in Type~$\mathrm{II}$. Only Type~$\mathrm{II}$, $b=4$, has $h_0=3$; then $n_B=n'\ge6$ is even.

Put $M=\lfloor\xi\rfloor$ and $X_r=\{i\in A:\xi_i=r\}$. Order counts from $B$ into $X_{M+1}$ by floor differences and take complementary counts into $X_M$. Lemma~\ref{lem:run-route} applies since column means below two force $h_0=3$ and both means above one. These paths connect $B$ and every vertex of $A$ meets $B$. Fill the balanced residual degrees in $A$. Now \eqref{eq:reciprocal} and \eqref{eq:adjacent-cost} give \eqref{eq:sf-sharp-ub}, with the stronger $1/12$ in Type~$\mathrm I$ when~$M\ge3$.

At minimal depth for $\xi\le d_A-2$, retain a spanning cycle in $A$ (a degree occurring twice has its vertices at cyclic distance $\lfloor n_A/2\rfloor$ in the floor-difference order) and use cyclic intervals between $A,B$. The remaining case $d_A=3,1<\xi<2$ has even $n_A$ and degree $4$ on $B$, so use the direct-edge variant of Lemma~\ref{lem:run-route}.

To estimate the rounding error in \eqref{eq:reciprocal}, use the quotient entries $z_i$,
weights $z_j/z_i$ and variables $z_iY_i$. Split $z_A(z_B-z_A)(\xi_i-\xi)$
along the steps, measuring costs in units of $h^2$ with allowance $\gamma_0z_i^2$.
Lemma~\ref{lem:star-bound} gives a bound of $e_i^2/2$ per end on a direct step.
On an unused edge $ij$ shift $t$ from $i$ to $j$ by applying the same bound to
$h^2t(Y_i^2-Y_j^2)$, at cost $h^2t^2/(2z_iz_j)<0.1h^2$ per end for $|t|\le0.35$. Reserve $0.1h^2$ per end. Each child passes
its cost including reserves less $\gamma_0\sigma_1^2$ to its parent. As the last two levels
induce a connected graph, each parent's $w$ children ($w=a$ at depth one,
$\ell$ otherwise) may be chosen freely.

In the remaining Type~$\mathrm{II}$ cases at minimal depth pass
$(R_i-\bar R)/\xi_i+0.1h^2$ along each edge from $i\in A$ to $B$, where
$R_i=(e_i^2+e_{i-1}^2)/2$ has mean $\bar R\le1/12$.
Deal blocks of $\xi_i$ equal transfers cyclically to $B$ in increasing
order, then deal $B$ to the parents in order of cost.
In either deal the range of the group sums is at most the original
range, by summing the ranges of successive full rounds.
Thus before parent reserves the costs in $B$ have mean $0.2\ell h^2$
and range at most $1/4$. This validates both transfers and suffices since $0.25+0.2bwh^2\le0.25+w/320<[(15/16)^2w+0.70^2]/12$.

In Type~$\mathrm I$ write locally $c=\sigma_1$. On a two-step path assign
$\tau=h^2/32$ to each incidence at its center of degree four.
Completing the square in $c(X-Y)^2+\tau Y^2$ leaves
$c\tau X^2/(c+\tau)$ and weight $c^2/(c+\tau)$ towards the rescaled center.
Hence each end costs at most $(c+\tau)e_i^2-c\tau/[(c+\tau)h^2]\le ce_i^2-0.031$.
With this last bound, child costs lie in $[-0.031,0.36]$, validating the transfers.

Deal children cyclically by increasing $e_i$, sending the two parities to disjoint
halves of the parents on matchings ($w=3,5$ is odd and $n'$ even). The columns $e_i,e_{i-1}$ are equally repeated grids, cyclically shifted,
of size $q=p_0$ or, on matchings with even $p_0$, $q=p_0/2$ with offsets $\pm1/(4q)$. Thus each group gets, in either column up to permutation,
\[
 x_i=(\lfloor(iq+j)/w\rfloor-(q-1)/2+t)/q,\qquad
 0\le i<w,\quad 0\le j<q,\quad |t|\le1/4 .
\]
With $g$ parents in a batch, group $r=0,\ldots,g-1$ has $j=\lfloor rq/g\rfloor$.
Shifting ranks by $d$ adds $wd$ to $j$ modulo $q$.
Let $V$ be the mean of $x_i^2$. By convexity take $t=\pm1/4$.
The ordered grid moduli are $(2k-1)/(4q)$, $1\le k\le q$.
The smallest $k$ form an interval containing at least $\lfloor wk/q\rfloor$ group entries.
Summing successive square gaps gives
\[
 V\le1/12+\frac1{2wq}\sum_{k=0}^{q-1}(k/q)\{wk/q\}<1/12+1/(6w)
\]
by Cauchy--Schwarz, both factors ranging over equally repeated
left endpoints of uniform partitions of $[0,1]$.

For $w=3$ we have $V<0.11$. If $q\ge6$, reflect $(j,t)$ to $(q-1-j,-t)$
if needed so $j<q-3$. Then $(x_i)$ interpolates the vector for $q-3$
and $(i/3-1/2)_i$ with weights $1-3/q,3/q$. For $q=1,\ldots,5$
the sums of $(4qx_i)^2$ are at most $3,19,35,83,131$, respectively
(for $q=5$ the two extremes force the middle rank by the gap bound two).
Thus the group mean cost plus $0.2h^2$ is below $(c^2+\sigma_0^2/w)/8$.
On matchings use the mean-square bound times $c+1/2$ less $0.031$,
with $\sigma_0^2/w\ge3/16$ for $w=3$ and $\sigma_0=5/4$ for $w=5$.

For direct Type~$\mathrm{II}$ with nonintegral $\xi\le\max\{1,b/10\}$ and
$b\ge7$, put $j=\lceil(b+2)/4\rceil$, so $2j\le b-\lceil\xi\rceil$.
Fill edges to $B$ cyclically and realize the balanced degrees $b-\xi_i-2j$
on $A$. Add $j$ Hamilton cycles in the prescribed cyclic order of counts.
By the floor differences the smaller class (break ties arbitrarily) has no consecutive positions.
The larger has size $>4(b-2)+2$, since for $\xi<1$ there are $\ell ap\ge\ell^2$
ones and otherwise $n_A\ge10\ell^2/b$.

In each new cycle minimize conflicts with previous edges. A conflict
has an end $v$ in the larger class. Swap $v$ with a nonconsecutive vertex
of that class. Avoiding conflicts on the four changed edges rules out at most
$4(b-2)$ choices (including $v$) since the previous maximum degree is at most
$b-2$. This contradicts minimality. Splitting deviations equally among
the cycles costs at most $j(1/(2j))^2=1/(4j)$ per vertex by Lemma~\ref{lem:star-bound}.
\end{proof}

We now return to the three-class quotient for $c>1$. Take $Q_S=Q_+$ if $\iota_Q=1$ and $Q_-$ otherwise. Put $Q_R=Q\setminus Q_S$ and $n_i=|Q_i|$ for $i=S,R$. The numbers of neighbors in $P$ of vertices in $Q_S,Q_R$ are $h'=k+\iota_Q$ and $h=k+1-\iota_Q$, leaving degrees $g'=b-h'$ and $g=b-h$ inside $Q$.
We have $q>d+1\ge5$ and $p>ap/q>k$. Put $f=hn_R/p$, $y=g'n_S/n_R$, and $\zeta_0=g-y\ge0$, and use balanced sequences of means $a-f=h'n_S/p$ on $P$ and $y$ on $Q_R$ as neighbor counts in $Q_S$.

Inside $Q_R$ the degree sum $n_R\zeta_0=bq-ap-2g'n_S$ is even. If $g'=0$, use a perfect matching. Otherwise apply the same construction to $X=Q_R,Y=Q_S$, with $R=b-k$, $T=q$ and center degree $g'$. Indeed $ap<(k+1)q$ gives $q>(2b+2)a/(a+k+1)\ge2R$,
as $(b+1)a-R(a+k+1)=(k+1)(k+s)$. For $g'>0$ this gives $n_R>g'$ and $\zeta_0<n_R-1$.

In the order $(P,Q_R,Q_S)$ write the quotient Perron vector as $(w_P,1,w_S)$. Put $w_0=\min\{w_P,1,w_S\}$. We get $\tau:=1-w_S=(h-h')(w_P-1)/(\nu+y)$ and $s/(w_P-1)=\nu+h+(h'-h)(y-a+f)/(\nu+y)$. Evaluating the Rayleigh quotient on vectors constant on $P$ and $Q$, with $t=k+\mathbb{1}_{s=-1}$, yields
$\nu\ge L:=(b-t+\sqrt{(b-t)^2+4at})/2$. Thus $\nu\ge\sqrt{d(d+1)}$ when $s=-1$, and $\nu(\nu-d+1)\ge d+1$ when $s=1$. Since $\max\{a-f,y\}\le a$, we have $s/(w_P-1)\ge\nu+1-a/\nu\ge d$, improved to $\sqrt{20}+1-4/\sqrt{20}$ for $s=-1$. Hence $w_P>0.78$, $|w_P-1|\le1/d$, and $|\tau|<0.06$.
Write $\xi_0=1/\varrho=\nu+y+\mathbb{1}_{h>h'}$. After division by $w_0$, the entries on $P,Q_-$ differ by $\alpha_*=\xi_0|\tau|/w_0$.
For the bound below set $H_*=L+(b-k-2)_+$ and $B_*=\max\{1/(4L^2),1/(2H_*^2)\}$.

\begin{proposition}\label{prop:ordinary-round}
Assume $c>1$ and keep the three-class partition and notation above. Then
\begin{equation}\label{eq:ordinary-cost}
 0<\lambda-\nu\le B_*w_0^2\alpha_*^2.
\end{equation}
For $s=1$ we have $\lambda,\nu\le\sqrt{d(d+1)}$, and for $d=a=4$ we have $\nu\le\lambda<2+\sqrt8$.
\end{proposition}
\begin{proof}
Let $F$ be the comparison graph constructed in each case below. The spectral bounds follow from \eqref{eq:initial-window} and $\nu<\lambda$ above. Put $\rho=\rho(F)$ and let $\mathbf v$ be its unit Perron vector. Summing $v_i(A(F)\mathbf v)_i$ over $P,Q$ gives $\mu_P=\sum_{i\in P}v_i^2\le1/2$ by independence. Apply \eqref{eq:reciprocal} at $\mathbf v$ with $\Lambda=\nu$, dividing by $\tau^2$. Unless specified, use ratios of the quotient entries as edge weights.

For $g'>0$ we have $f=ahg'/(hg'+h'y)>1$. Indeed $f\ge a/2$ for $h'<h$, while for $h'=h+1$ we have $h(g-1)\ge b-2$, giving $f\ge a(b-2)/(3b-4)$.
We round on $P$ if $g'=0$ or if $g=2$ and either $h=2$ or $f<2$.
Put $x=w_P$, $t=\{y\}$. At each vertex of $Q_R$ with $\lfloor y\rfloor+j$ neighbors in $Q_S$ use weight $\omega_j=x+(j-t)\tau/h$ to $P$, making its sum $\nu$. Round the counts from $P$ into $Q_S$ and the two types of $Q_R$ with means $a-f,f(1-t),ft$, rounding up on disjoint sets if the fractional parts sum to one, down if two. Thus two rows differ by at most one transfer, and the weights $w_S/x,1/\omega_0,1/\omega_1$ have range at most $|\tau|(1+t/(h\omega_0))/x$.

Order the rows by the partial-sum rule after subtracting the mean row-sum deviation. Apply Lemma~\ref{lem:run-route} on a class of mean and center degree at least two ($h'=1$ gives $f=30/(6+y)\ge15/4$). If none qualifies, then $a=5,h=2,3<f<4$ and $p$ is even, with $p\ge4$ since $p=2$ gives $f=n_R\in\mathbb Z$. Use (ii) on the two $Q_R$ classes, both of means in $(1,2)$. All of $Q$ meets $P$. By averaging the reciprocals and applying the lemma,
\[
 \frac{\rho-\nu}{\mu_P\tau^2}\le
 \frac{ft(1-t)}{h^2x\omega_0\omega_1}
 +\frac{8}{15x}(1+t/(h\omega_0))^2 ,
\]
since $\max\{1/w_S,\omega_j/x\}<16/15$.
Here $\xi_0-H_*=\nu-L+y\ge t$, which suffices for $g'=0$ since $t=0$.
Otherwise $g=2$. For $h=2$ we have $f\le a=5$, $H_*\le6$ and
$x,\omega_j>1$ since $|\tau|<x-1$.
For $h\ge3$, $f<2$ gives $h'=h+1$ and $a<6+4/h$, so $H_*=L\le7$.
Here $x>5/6$ (use $\nu+h-a/\nu>6$ if $s=-1$), so $\omega_j>4/5$.
Substituting these bounds gives quadratics below
$(1+t/6)^2$ and $(1+t/7)^2$, respectively. The differences have positive leading coefficients and discriminants $-73/2160$ and $-551/19600$.

Otherwise round on $Q_R$. Apply the formulas before \eqref{eq:adjacent-cost} with $(\alpha,\eta,\vartheta,\gamma_0)=(w_P,1,\tau,1/4)$, center degree $h$, and classes $P_-,P_+$ of degrees $M=\lfloor f\rfloor,M+1$ into $Q_R$. Put $w=w_P,v=|\tau|$.
Since $(z-\{f\})\tau\ge0$, only one factor in $\zeta$ can decrease, so
$\zeta\ge M(M+1)(1-v)$ and $\gamma\le w(1+v/4)/[M(1-v)]$.
Thus $\gamma<1$ if $M\ge2$ or $w<1$ (in the latter case $1-w=(\nu+y)v>4v$).
Also $\psi<0$ since $Mw\ge1$ except for $M=1,w<1$, when
$h'=h+1,\tau>0$ and $2fz(1-z)\le2z(1-z^2)\le4/(3\sqrt3)<w$ for $0\le z\le1$.
Prescribe balanced counts from $Q_R$ to $Q_S,P_+$ with nested upward roundings and complementary counts to $P_-$ (and from $P$ to $Q_S$). Since their coefficients are $-\tau,\gamma\tau$, row deviations have range at most $\max\{1,\gamma\}|\tau|$. Subtract the mean $\psi\tau^2$ and link consecutive vertices in partial-sum order. Fill unused counts cyclically ($h,h'\le p$, $g',f\le n_R$). This gives connectivity since $f>1,g'>0$. Writing
$\mu_R=\sum_{i\in Q_R}v_i^2$, we obtain
\[
 (\rho-\nu)/\tau^2\le\mu_P/4+\mu_R E,\qquad
 E=\psi+\max\{1,\gamma^2\}\beta_0.
\]
For $\zeta_0<2$ the maximum degree within $Q_R$ is at most two,
so $\rho\mu_R\le2\mu_R+\rho(1-\mu_R)$ gives $\mu_R\le2/3$.
Since $\rho>4$ and $\mu_P+\mu_R\le1$, it suffices that $E\le5/8$ here and $E\le1/4$ otherwise, since $\xi_0=\nu+b-k-\zeta_0\ge H_*$ for $\zeta_0<2$.

If $\zeta_0\ge2$, use edges within $Q_R$ with $\beta_0=1/4$, keeping any two vertices of a residual degree of multiplicity two nonadjacent ($n_R>1+\zeta_0\ge3$).
If $\zeta_0<2,g\ge3$, take $\beta_0=1/(2w_S)$. For $y\ge2$ use Lemma~\ref{lem:run-route} through $Q_S$. Otherwise $g=3,1<y<2,g'\in\{2,4\}$ and $n_R\zeta_0$ even gives even $n_R$. Use the direct-edge variant of Lemma~\ref{lem:run-route} with one retained edge and one two-edge path per vertex, costing at most $1/8+1/(4w_S)\le\beta_0$.

For $g\le2$ we have $h\ge3,M\ge2$. Use Lemma~\ref{lem:run-route} through $P$ with $\beta_0=\max_r\omega_r/2$. If both means are below two, then $h=3$, $n_R\ge M+1\ge3$ and $3n_R=ap-h'n_S$ is even.
We have $\beta_0\le5/8$ since through $P$ we have
$M\ge2$, $w>5/6$ (for $s=-1$ use $\nu+h-a/\nu>6$) and
$\omega_r\le(1+0.063/2)/w<5/4$.

If $\gamma>1$ then $M=1,s=1,h'=h+1,g\ge3$.
Thus $y>(b-1)(g-1)/4\ge\max\{3/2,g-2\}$,
so $\zeta_0<2$, $\beta_0=1/(2w_S)$ and $v=-\tau<0.05$.
As $-1<z<1$, $4z(1-z)\le w[4-(1+z)^2]$.
With $\zeta w_S\ge2(1-v^2)$ and $h\ge1$ this gives
\[
 E\le\frac{w^2}\zeta\left(\frac1{1-v^2}-\frac14\right)
 \le 0.76w^2/1.9\le5/8 .\qedhere
\]
\end{proof}

\section{Choosing a distant vertex and reassigning its neighbors}\label{sec:slot-principle}
To reassign the neighbors of a distant vertex $u$, we reduce the spectral comparison to a matrix on $S\cup\{u\}$. For $\varnothing\ne S\subset V(G)$ and $\dist_G(u,S)\ge3$, put $\widehat S=S\cup\{u\}$, $D=d(u)$ and let $J_u$ be the component of $J=G-S$ containing $u$. Delete row and column $u$ from $\diag(\sum_{j\sim_{J_u}i}c_{ij})-A(J_u)$ to obtain $K_u$ on $I_0=V(J_u)\setminus\{u\}$. Set $Z=(K_u^{-1})_{N(u),N(u)}$.
Setting $y_u=0$ in \eqref{eq:reciprocal} gives $K_u\succ0$. Since the off-diagonal entries are nonpositive, $K_u^{-1}\ge0$ entrywise. From $K_u\mathbf x_{I_0}=x_u\mathbf1_{N(u)}$ and the Schur complement formula,
\begin{equation}\label{eq:inverse-block}
 Z\mathbf1=(c_{uv})_{v\sim u},\quad \mathbf1^\top Z\mathbf1=\lambda,\quad
 Z^{-1}\preceq\lambda I-A(J[N(u)]) .
\end{equation}

Replace $G[\widehat S]$ by $F$ with the same edge count. Reassign edges leaving $S$ to $\widehat S$, retaining weights and denoting their outgoing sum at $i$ by $l_i$. Replace each $uv$ ($v\in N(u)$) by $iv$ ($i\in\widehat S$), setting $C_{\cdot v}=\mathbf e_i$.
Omit the squares for $\mathbf l$ and $J-J_u$ in \eqref{eq:reciprocal} and eliminate $K_u$, coupled to $\widehat S$ only by $-C$ on $N(u)$. A simple connected realization then decreases the spectral radius if
\begin{equation}\label{eq:slot}
 S_C:=\diag(\lambda\mathbf1-\mathbf l)-A(F)-CZC^\top\succ0 .
\end{equation}
Let $\mathbf k=C\mathbf1$, $\mu=\lambda/D$ and $\mathbf g=(\lambda-l_i-d_F(i)-\mu k_i)_{i\in\widehat S}$. Put $\Gamma=\sum_i g_i=\mathbf1^\top S_C\mathbf1$.
For $\Gamma>0$ and $F$ with two components, take convex combinations $z_1(\mathbf y)$ and $z_2(\mathbf y)$ of the coordinates on the first and second components, respectively. Define $Q_F$ by
\begin{equation}\label{eq:cut}
 \mathbf y^\top Q_F\mathbf y=\frac{\Gamma}{4}\bigl(z_1(\mathbf y)-z_2(\mathbf y)\bigr)^2 .
\end{equation}
Every component of $G-\widehat S$ remains attached. Disconnection forces $K_u^{-1}$ and $S_C$ to split by the components of $F$, giving $\mathbf y^\top S_C\mathbf y=\mathbf y^\top Q_F\mathbf y=\Gamma$ for $\mathbf y$ equal to $1$ on one component and $-1$ on the other. Thus a single condition, $S_C-Q_F\succ0$, ensures both connectivity and \eqref{eq:slot}.

\begin{lemma}\label{lem:selection}
Let $M,H$ be real symmetric of order $r$ with $M\succ0$, $Y$ real symmetric of order $D$, and $C\in\mathbb R^{r\times D}$. For a uniformly random $D\times D$ permutation matrix $\Pi$, put
\[
 f_\Pi(x)=\det(xM+H-C\Pi Y\Pi^\top C^\top).
\]
Then $\mathbb E f_\Pi$ is real-rooted, and some $f_\Pi$ has largest root at most that of $\mathbb E f_\Pi$.
\end{lemma}
\begin{proof}
Fix some columns of $\Pi$ and induct on the number still to be chosen. When none remain, congruence by $M^{-1/2}$ gives real-rootedness. Group the remaining permutations by the position of the $1$ in the next column. Swapping rows $i,j$ pairs the classes with identical compressions to $\mathbf b^\perp$, $\mathbf b=C(\mathbf e_i-\mathbf e_j)$. Their means coincide if $\mathbf b=0$. Otherwise adding $z\mathbf b\mathbf b^\top$ to $H$ gives means $f_i+zq,f_j+zq$, real-rooted by induction for every real $z$, where $q$ is $\|\mathbf b\|^2$ times the mean compressed determinant of degree $r-1$. Thus $q$ interlaces both polynomials.

All class means have leading coefficient $\det M>0$. For each root index the closed gaps between consecutive roots intersect pairwise, hence have a common point. The class means therefore have a common interlacing. Their mean is real-rooted and some class has largest root at most that of the mean~\cite[Definition~2.14 and Facts~2.15--2.16]{HPS}. Apply the induction hypothesis within that class.
\end{proof}

Let $Y=Y^\top$ and a scalar $\delta_e$ be jointly distributed on a finite space, with
$\tr Y=\mathbf1^\top Y\mathbf1=0$ and $\mathbb E\delta_e=0$. We apply Lemma~\ref{lem:selection} conditionally on $(Y,\delta_e)$ with a common positive definite matrix $M$.
Put $h=D-1\ge2$, $J_0=\mathbf1\mathbf1^\top/D$, $J_\perp=I-J_0$,
$J_k=CJ_0C^\top$, $L_C=CJ_\perp C^\top$.
Relative to $\mathbf1/\sqrt D$ and its orthogonal complement write
$Y=\bigl(\begin{smallmatrix}0&\mathbf r^\top\\\mathbf r&T\end{smallmatrix}\bigr)$,
$V=\|\mathbf r\|^2$, $\varphi=\tr(T^2)/[h(h-1)]$.
Take $\sigma,\tau\ge0$ with $\sigma^2\ge\mathbb E\varphi$ and
$\sigma\tau\ge\mathbb E V/h$.
For fixed $C$ and symmetric $H,B$ put $\Sigma=\sigma L_C+\tau J_k$,
$M=H+\Sigma\succ0$, $X=M^{-1}$ and $R=C\Pi Y\Pi^\top C^\top$.
Some outcome and permutation give $H+\delta_e B-R\succ0$ if
\begin{equation}\label{eq:shift-test}
 (\tr X\Sigma)^2+\mathbb E(\delta_e^2)\tr((XB)^2)<1 .
\end{equation}

To see this, let $q(A)=e_2(XCAC^\top)$, where $e_2$ sums principal
minors of order two. Put $a=q(J_\perp)$, $b=q(I)-a$, both nonnegative since $0\preceq X^{1/2}L_CX^{1/2}\preceq X^{1/2}CC^\top X^{1/2}$.
By Cauchy--Binet $\mathbb E_\Pi q(\Pi Y\Pi^\top)$ is an invariant linear
combination of second minors of $Y$. Disjoint index pairs vanish by
transposition, leaving two orbits up to sign. The invariants
$e_2(J_\perp YJ_\perp)$ and $e_2(Y)-e_2(J_\perp YJ_\perp)$ thus suffice,
as evaluation at $J_\perp,I$ gives independent pairs
$(\binom h2,0),(\binom h2,h)$. For our $Y$ the pair is $(-\tr(T^2)/2,-V)$, giving
$\mathbb E_\Pi q(\Pi Y\Pi^\top)=-a\varphi-bV/h$.

Given $Y,\delta_e$, take $\Pi$ uniform and let $\psi_i$ be the roots of
$\mathbb E_\Pi\det(xM-\Sigma+\delta_e B-R)$.
Put $U=X(\Sigma-\delta_e B)$. Since $\mathbb E_\Pi R=0$, comparing the coefficients of $x^{r-1}$ and, for $r\ge2$, $x^{r-2}$ gives
$\sum_i\psi_i^2=\tr(U^2)+2(a\varphi+bV/h)$. Thus
\[
 \mathbb E\sum_i\psi_i^2=\tr((X\Sigma)^2)+\mathbb E(\delta_e^2)\tr((XB)^2)
 +2\mathbb E(a\varphi+bV/h).
\]
As $\operatorname{rank}J_k\le1$, $e_2(X\Sigma)=\sigma^2a+\sigma\tau b$.
Hence $\mathbb E\sum\psi_i^2$ is at most the left side of \eqref{eq:shift-test}. For some outcome all roots are therefore below one by real-rootedness. Lemma~\ref{lem:selection} gives the required permutation.

In \eqref{eq:slot} take $\mathbf k>0$, $r=|\widehat S|$, and $K=\diag(\mathbf k)$, so $J_k=\mathbf k\mathbf k^\top/D$ and $L_C=K-J_k$. Take $Y=Z-\mu J_0-\mu_\perp J_\perp$, where $\mu_\perp=\tr(J_\perp Z)/h$ and $W=\mu_\perp I+T$ is the compression of $Z$ to $\mathbf1^\perp$. By \eqref{eq:inverse-block}, $DV=\sum_{i\sim u}(c_{ui}-\mu)^2$. Set $Q_F=0$ if the new graph is already known to be connected. With $\beta=\mu-\mu_\perp$ and $L_F$ the Laplacian of $F$, we have $S_{C\Pi}-Q_F=H-R$ with mean $H=L_F+\diag(\mathbf g)-Q_F+\beta L_C$.
For $M\succ0$ take $\delta_e=0$, $\sigma>0$ with $\sigma^2\ge\varphi$,
and $\tau=V/(h\sigma)$, allowing an upper bound on $V$.
With $p(\omega)=\det(H+\omega\Sigma)$, \eqref{eq:shift-test} asks for
$p'(1)/p(1)=\tr(X\Sigma)<1$, a test preserved by increasing $\beta$.
Indeed $X^{1/2}\Sigma X^{1/2}\succeq0$ then has trace below one, so $H\succ0$ follows.

For the random column sums in Section~\ref{sec:opposite} we need the special case $Y=\diag(\mathbf z)$ with
$\mathbf1^\top\mathbf z=0$. Then
$\varphi=V/h=\|\mathbf z\|^2/[D(D-1)]$.
Suppose $\mathbb E\|\mathbf z\|^2\le w^2$, $\mathbb E\delta_e^2\le w^2/n_1$,
$w,n_1>0$. Take $\sigma=\tau=\rho=(w/D+w/(D-1))/2$,
so $M=H+\rho CC^\top$. Write $z=\tr(C^\top XC)$.
For fixed $\mathbf q$ take $B=CC^\top/D-\mathbf q\mathbf q^\top$ and $m_*=\mathbf q^\top X\mathbf q$.
Dropping the nonpositive cross term gives
$\tr((XB)^2)\le\tr((C^\top XC)^2)/D^2+m_*^2\le (z/D)^2+m_*^2$. Thus by \eqref{eq:shift-test} it suffices that $M\succ0$ and
\begin{equation}\label{eq:loading}
 \Phi(H/w):=(\rho z)^2+\frac{w^2}{n_1}\big[(z/D)^2+m_*^2\big]<1.
\end{equation}
The left side is convex in $H/w$ and nonincreasing in the Loewner order since $wz,wm_*$
are nonnegative linear functionals of $(M/w)^{-1}$ and $\rho/w$ is fixed. Indeed $\mathbf u^\top X\mathbf u=\max_{\mathbf y}(2\mathbf u^\top\mathbf y-\mathbf y^\top M\mathbf y)$.

To estimate the trace, orient $J$ and let $B$ have columns $\mathbf w_{ij}=\sqrt{c_{ij}}\,\mathbf e_i-\mathbf e_j/\sqrt{c_{ij}}$. Completing the square identifies $\ell_e=\max_{\mathbf y}(2\mathbf w_e^\top\mathbf y-\|B^\top\mathbf y\|^2)$ as the $e$th diagonal entry of the projection onto $\operatorname{im}B^\top$ (cf.~\cite[Lemma~3]{SS}). Since $\ker B^\top$ consists of componentwise multiples of $\mathbf x$, we may impose $y_u=0$ in the maximization. This gives $\ell_{uv}=Z_{vv}/c_{uv}$. Traces give
\begin{equation}\label{eq:general-leverage}
 \sum_{e\in E(J)}\ell_e=|V(J)|-\operatorname{comp}(J),\qquad
 \tr W=\sum_{v\sim_J u}c_{uv}\ell_{uv}-\mu ,
\end{equation}
where $\operatorname{comp}(J)$ is the number of components.
For $uv\in E(J)$ extend $\mathbf w_{uv}$ by zeros to $\mathbf w$ and put $M=\lambda I-A(G)$, $c_\lambda=1/(\lambda+1)$. By \eqref{eq:reciprocal}, $\ell_{uv}\ge2\mathbf w^\top\mathbf y-\mathbf y^\top M\mathbf y$ for every $\mathbf y$ on $V(G)$. Choose $l\ge0$ private neighbors in $G$ at each end and let $\mathbf f$ be the difference of their indicator vectors, positive on the $u$ side. Then $\mathbf f^\top A(G)\mathbf w=l(\sqrt{c_{uv}}+1/\sqrt{c_{uv}})\ge2l$ and $\mathbf f^\top M\mathbf f\le2l(\lambda+l)$. Taking $\mathbf y=c_\lambda(\mathbf w+\mathbf f/(\lambda+l))$ and using $\mathbf w^\top A(G)\mathbf w=-2$, $\|\mathbf w\|^2\ge2$, gives
\[
 \ell_{uv}\ge2c_\lambda+2c_\lambda^2l/(\lambda+l).
\]

Given a positive vector $\mathbf z$, write $d_{ij}=z_j/z_i$, $f(x,y)=(x-y)^2/x$, and $\varrho_i=\|(c_{ij}-d_{ij})_{j\sim i}\|$. The terms incident to $i$ in \eqref{eq:reciprocal} satisfy
\begin{equation}\label{eq:trial-row}
 r_i:=z_i^2\sum_{j\sim i}f(c_{ij},d_{ij})
 \ge \frac{z_i^2\varrho_i^2}{\max_{j\sim i} d_{ij}+\varrho_i}.
\end{equation}
Each edge contributes equally at both ends, so $\sum_i r_i=2\varepsilon$. Cauchy--Schwarz gives
\begin{equation}\label{eq:credit}
 \left(\lambda z_i-\sum_{j\sim i}z_j\right)^2\le\lambda r_i .
\end{equation}

\begin{equation}\label{eq:joint-variance}
 \text{For }D\ge3,\qquad
 \varphi\le\frac{\beta(\mu_\perp-c_\lambda)}{h-1}+\sqrt{\varphi V/h}.
\end{equation}
Indeed, for $\mathbf d=\mathbf e_i-\mathbf e_j$, \eqref{eq:inverse-block} gives $\mathbf d^\top Z\mathbf d\ge4/(\mathbf d^\top Z^{-1}\mathbf d)\ge2c_\lambda$. Summing with weights $1$ and $Z_{ij}$ gives $\mu_\perp\ge c_\lambda$ and $\tr[(W-c_\lambda I)L_Z|_{\mathbf1^\perp}]\ge0$, where $L_Z=\diag(Z\mathbf1)-Z$. Its compression is $\beta I+D_Z-T$, with $D_Z$ the compression of $\diag(Z\mathbf1)-\mu I$; $\tr D_Z=0$, $\tr D_Z^2=(D-2)V$ and $\beta=\tr L_Z/h\ge0$. Expanding yields $\tr T^2\le h\beta(\mu_\perp-c_\lambda)+\tr(D_ZT)$, proving \eqref{eq:joint-variance} by Cauchy--Schwarz.

To prove $\varphi\le\varphi_*$ for $\varphi_*>0$, it suffices to bound the right side of \eqref{eq:joint-variance} at $\varphi_*$ by $\varphi_*$. Indeed, its ratio to $\varphi$ decreases with $\varphi>0$ unless the right side vanishes identically. If $\beta\ge\vartheta\ge0$, $\mu-c_\lambda\le\omega_*$, then $\beta(\mu_\perp-c_\lambda)\le\vartheta'(\omega_*-\vartheta')$ with $\vartheta'=\max\{\vartheta,\omega_*/2\}$.

For $\varnothing\ne S\subsetneq V(G)$ and an integer $D\ge3$ define
\[
 \mathcal U_D(S)=\{u:d(u)=D,\ \dist_G(u,S)\ge3\},\qquad V_D=(D-1)/D^3.
\]
For each $u\in\mathcal U_D(S)$ define $\beta,\varphi,V$ in $J=G-S$ and put $t_u=\sum_{e\ni u}(\ell_e-2/(\lambda+1))\ge0$. We seek one vertex $u$ for which both $t_u$ and $r_u$ are small. Let $q_S$ count edges meeting $S$. If each edge of $J$ meets $\mathcal U\subseteq\mathcal U_D(S)$ in at most $\chi$ vertices, \eqref{eq:general-leverage} gives for $t_0>0$
\begin{equation}\label{eq:common-excess}
 \sum_{u\in\mathcal U}\frac{t_u}{t_0}
 \le\frac{\chi}{t_0}\left[n\frac{1+\lambda-\bar d}{\lambda+1}
 +\frac{2q_S-(|S|+1)(\lambda+1)}{\lambda+1}\right].
\end{equation}
Since no $u\in\mathcal U$ is adjacent to $v_1\in S$, $\sum_{\mathcal U}r_u\le\chi(\varepsilon-r_{v_1})$. If $\varrho_0>0$ and $|\mathcal U|>\sum_{\mathcal U}(t_u/t_0+r_u/\varrho_0)$, then at least one summand is less than one. For the corresponding vertex $u$ we obtain
\begin{equation}\label{eq:joint-point}
 \zeta_u=\sqrt{r_u/\varrho_0}<1,\qquad t_u<t_0(1-\zeta_u^2).
\end{equation}
For $0<z\le z_u$, $w_0>0$, $c_0\ge\max_{j\sim u}d_{uj}+\sqrt D\,w_0$ take $\varrho_0=Dz^2w_0^2/c_0$. By monotonicity of $x^2/(a+x)$ for $a>0,x\ge0$, \eqref{eq:trial-row} gives $\varrho_u\le\zeta_u\sqrt D\,w_0$. If $\mathbf z|_{N(u)}$ has standard deviation $\le R_N$, projecting onto $\mathbf1^\perp$ gives $\sqrt V\le R_N/z+\zeta_u w_0$.

We now specialize to the edge $S=\{v_1,v_2\}$ in Proposition~\ref{prop:ordinary-supply}. Put $i=d+1-D$ and take $w=0$ in (ii). A triple $(\beta_*,\varphi_*,V_*)$ denotes simultaneous bounds $\beta\ge\beta_*=\vartheta_0+\vartheta_1V$, $\varphi\le\varphi_*$ and $V\le V_*$.
Scale the vector in \eqref{eq:deviation} by $1/|\alpha|$. On $P',Q'_+,Q'_-$ its values are $z_*+s,z_*+s/\xi_0,z_*$, with $\xi_0=1/\varrho$ and $z_*=y_-/|\alpha|$. Write $\pi=p/n$, $\pi_y=\pi+|Q_+|/(n\xi_0)$ and $r_0=r_P+r_Q\ge1$. For $0<z_0\le z_*-\indicator_{s=-1}$, summing the quotient equations gives
$\nu-\bar d=\pi(1-\pi_y)/(z_*+s\pi_y)\le\pi(1-\pi)/z_0$.
Choose $L\le\nu<\lambda\le\bar\lambda$ and $\Theta$ with $(\lambda-\nu)\|\mathbf z\|^2\le n\Theta+\delta_0r_0$ for some $\delta_0\ge0$. Decreasing $c_P,c_Q$ by~$\delta_0$~gives
\begin{equation}\label{eq:ordinary-deviation}
 \varepsilon+c_P r_P+c_Q r_Q+2(1-1/L)m_P+
 \frac{2\indicator_{k=0}e(Q'_-)}{\xi_0^2}\le n\Theta,
\end{equation}
since $k=0$ here implies $\iota_Q=0$.

Omit endpoints of edges in $G[P']$ from $\mathcal U_D(S)$ to form $\mathcal U$. Put $N=2d-3+4i$ and take
\[
 (\chi,c_{\rm s},\pi_0)=
 \begin{cases}
 (1,c_Q,k/(a+k)),&D=a\quad(\text{use }\pi\text{ for }k=0),\\
 (2,c_P,a/(a+k+1)),&D=b .
 \end{cases}
\]
For $D=a$ set $R=b-1$, $l'=d_{P'}(v_1)$ and $l=\min\{l',b-s-1\}$. For $D=b$ take $R=b$, $l=0$. We claim
$|\mathcal U|\ge n\pi_0+1-NR+(R-1)l-2m_P-(R-1)(r_0-1)\indicator_{k>0}$.
Indeed let $\mathcal X=P'$ for $D=a$, $Q'$ otherwise, with deviation sum $r_{\mathcal X}$.
Since $|\mathcal X|\ge n\pi_0+r_0-2r_{\mathcal X}$, omitting exceptional vertices
and ends of $G[P']$ leaves at least $n\pi_0+r_0-3r_{\mathcal X}-2m_P$.
Each of the $N+2(2i-1)w$ edges leaving $S$ excludes at most $R$ candidates
plus its far endpoint's deviation, counted only once per vertex.
For $D=a$ an edge into $P'$ excludes at most one, saving at least $(R-1)l$ in total.
The excess is at most $r_0-1-2w$ since $S$ accounts for $1+2w$ units outside $\mathcal X$.
Now in (i) $R\ge4$ and $r_{\mathcal X}+2w\le r_0-1$, while in (ii) $r_{\mathcal X}=w=0$.

Assume $(\lambda-\nu)z_*\le e_0$. For $D=a$ let
\[
 g_l=z_0+i+k+\indicator_{l>k}-l-(b-s-l)/L-e_0,\qquad
 e(l)=(g_l)_+^2/\bar\lambda\qquad(0\le l\le b-s-1).
\]
Then $r_{v_1}\ge e(l)$. Indeed, $v_1\in Q'_+$ exactly when $l'>k$. By \eqref{eq:credit} and $s(\nu-b)z_*=k+\xi_-/\xi_0$,
\[
 \sqrt{\bar\lambda r_{v_1}}\ge s\Big(\lambda z_{v_1}-\sum_{u\sim v_1}z_u\Big)
 \ge(1+w)z_*+k-e_0-l'
 +\frac{\xi_-+\lambda\indicator_{l'>k}-d_{Q'_+}(v_1)}{\xi_0}\ge g_l .
\]
Here $\xi_0\le\nu+\xi_-$, $d_{Q'_+}(v_1)\le b-s+w-l'$ and $l'-l\le w$ since $v_2\in Q'$. The loss $(1-1/L)(l'-l)+w/L$ is covered by $wz_*$. For $D=b$ use only $l=0$, $e(0)=0$.

For $u\in\mathcal U$, $z_u\ge z=z_0+(1-i)[1-(\chi-1)/L]$, and the range on $N(u)$ is at most $2R_N=\indicator_{k>0}/L^{2-\chi}$ ($N(u)\subseteq Q'_+$ for $k=0$). Thus the standard deviation is at most $R_N$. Take $0<X\le\sqrt{V_*}$, $\tau_N=R_N/z$, $w_0=X-\tau_N>0$, $c_0=1+[i+(1-i)(\chi-1)/L]/z+\sqrt D\,w_0$, and $\varrho_0=D(zX-R_N)^2/c_0$. Then $\max_{j\sim u}d_{uj}\le c_0-\sqrt D\,w_0$, so \eqref{eq:joint-point} implies $\sqrt V\le\tau_N+\zeta_u w_0\le X$.

Choose $\kappa_L$ with $(1+\lambda-\bar d)/(\lambda+1)\le\kappa_L/(L+1)$.
Put $\omega_0=\chi/[(L+1)t_0]$, $\alpha_0=(2N+2-3(L+1))_+$.
With $I=\indicator_{k=0}$ we shall use
\[
 \sum_{\mathcal U}t_u/t_0\le\omega_0[\kappa_L n+\alpha_0+4w]-n\Delta_0/t_0
 +I[r_0+2G_*e(Q'_-)/\xi_0^2].
\]
For $k>0$ take $\Delta_0=0$ by \eqref{eq:common-excess}, since $q_S=N+1+2(2i-1)w$.
For $G_*\Theta\le\pi_0+\Delta_0/t_0-\kappa_L\omega_0$ it suffices that
\begin{equation}\label{eq:star-score}
 G_*>\max\left\{\frac\chi{\varrho_0},\frac L{L-1},\frac{R-1+2\omega_0}{c_Q},
 \max_l\frac{NR-1+I-(R-1)l+\omega_0\alpha_0}{c_{\rm s}+e(l)}\right\}.
\end{equation}
Indeed multiply \eqref{eq:ordinary-deviation} by $G_*$. The first three terms cover
$\varepsilon-r_{v_1}$, $m_P$ and $r_0-1$ since $2w\le r_0-1$. The internal edge term cancels.
The last term uses $r_{v_1}$ and one unit outside $\mathcal X$ at $v_1$.
Thus $|\mathcal U|>\sum_{\mathcal U}(t_u/t_0+r_u/\varrho_0)$, giving \eqref{eq:joint-point}.

Put $h=D-1$. Each trial ratio exceeds its mean by at most $2h\tau_N/D$.
Projecting a coordinate vector onto $\mathbf1^\perp$ gives length $\sqrt{h/D}$,
so $\max c_{uj}\le\lambda/D+2h\tau_N/D+\sqrt h\,\zeta_u w_0$.
Hence \eqref{eq:general-leverage} gives
$h\beta\ge\lambda-2\lambda/(\lambda+1)-t_0[(1-\zeta_u^2)\lambda/D+2h\tau_N/D+\sqrt h\,\zeta_u w_0]$.
Require $1-2/(L+1)^2-t_0/D>0$. Setting $\lambda=L$ and completing the square in $\zeta_u$ reduces $\beta\ge\beta_*$ to $\zeta:=Lt_0/D-h\vartheta_1w_0^2>0$ and
\[
 L(1-2/(L+1)-t_0/D)-h\vartheta_0> 2t_0h\tau_N/D+h\vartheta_1\tau_N^2+
 \frac{w_0^2(t_0\sqrt h+2h\vartheta_1\tau_N)^2}{4\zeta};
\]
when $\vartheta_1=0$, this simplifies to $L-2L/(L+1)-h\vartheta_0>t_0\psi_0$ with $\psi_0=L/D+2h\tau_N/D+Dhw_0^2/(4L)$. For $\varphi$ use \eqref{eq:joint-variance} with $\vartheta=\vartheta_0$ and $\omega_*=\bar\lambda/D-1/(\bar\lambda+1)$ unless specified otherwise.

We need a further estimate when $b\ge4$, $c<1$ and \eqref{eq:forward} fails. Then $k=0$. We have $\xi_+=b(1/\pi-a-1)/a\in[0,b-1]$, $\xi_-=b$, and $j=a$, so $z_*=z_0+\mathbb{1}_{s=-1}=b$, $\nu=b+s/\xi_0$, and $\xi_0=\nu+1+\xi_+$. Taking the depth-$1$ Type~$\mathrm I$ construction in Proposition~\ref{prop:tree-round} gives $\lambda-\nu\le1/[8(b\xi_0)^2]$.

Put $u=\nu-b$, $g=b+1+\xi_+$. Then $u(g+u)=s$ and $|u|<0.21$ since $g\ge5$ and $u>-1$. Hence $s/(g+0.21s)<u$ and $\lambda-b\le u+(u/b)^2/8<u+u^2/g=s/g$. Take
$L=b+\min_g s/(g+0.21s)$ and $\bar\lambda=b+\max_g s/g$, using $g=b+1,2b$. For $b\ge7$ these bounds imply $|\lambda-b|<1/b$ and $\nu>b+0.49/b$ if $s=1$.
From $\pi_y=\pi(1+a/\xi_0)$ we get $\nu-\bar d\le\pi(1-\pi)/b$ (use $\xi_0\le2b\le a(b-1)$ if $s=-1$). Thus $\pi\le1/(a+1)$ gives $\lambda-\bar d<0.025$ for $b\ge7$.

\begin{proposition}\label{prop:ordinary-supply}
\textup{(i)} Suppose $d\ge5$, $c>1$, $i\in\{0,1\}$, and $D=d+1-i$. If an edge $v_1v_2$ satisfies $d(v_j)=D+(2i-1)(3-j+w)$ ($j=1,2$), where $w\ge0$ and $w=0$ when $d\in\{5,6\}$, then for $S=\{v_1,v_2\}$ some $u\in\mathcal U_D(S)$ satisfies the following bounds.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{cc|ccc}
 D&i&d=5&d=6&d\ge7\\\hline
 b&1&(0.668,0.077,0.112^2)&\multicolumn{2}{c}{(1/2+1.4/D,0.06,0.42V_D)}\\
 b&0&(0.59,0.045,0.009)&\multicolumn{2}{c}{(0.675,0.06,0.42V_D)}\\
 a&1&(0.58,0.100,0.00235)&\multicolumn{2}{c}{(0.60,0.07,0.046V_D)}\\
 a&0&(0.39,0.041,0.0022)&(0.46,0.039,0.0012)&(0.55,0.03,0.046V_D)
\end{array}
\]

\textup{(ii)} Assume $r_P=0$, $b\ge4$, $S=\{v_1,v_2\}$, $v_1v_2\in E(G)$, and $(d(v_1),d(v_2))=(b-s,b)$. Suppose either $c<1$ and \eqref{eq:forward} fails, or $c>1$ and $d=4$. Then some $u\in\mathcal U_a(S)$ satisfies the bounds of \textup{(i)} for $(D,i)=(a,d+1-a)$ when $d\ge5$, and the bounds in the table below when $d\le4$.
\[
\begin{array}{c|ccc}
 (b,a)&\beta_*&\varphi_*&V_*\\\hline
 (4,3)&0.34+40V&0.34&0.008\\
 (5,4),\ c<1&0.46+140V&0.16&0.002\\
 (4,5)&0.25+10V&0.06&0.0064\\
 (5,4),\ c>1&0.34+60V&0.16&0.0064
\end{array}
\]
\end{proposition}
\begin{proof}
Suppose first that $k\ge1$. Use $t,L$ defined before Proposition~\ref{prop:ordinary-round},
$\bar\lambda=L_{t+s}$ by \eqref{eq:initial-window}. The quotient equations give
$z_*=1/\alpha_*+\indicator_{s<0}$ and
\begin{equation}\label{eq:ordinary-contrast}
 1/\alpha_*=\nu+2k-t-(j-\xi_-)/\xi_0\ge
 z_0:=L+2k-t-\max\{k+s+\indicator_{k=b-1},a/4\}/L .
\end{equation}
Use $j\le a$ if $k=b-1$ or $\xi_-=b-k$.
Otherwise $J=k(b-k-1)/(k+1)\ge(b-k)/3$ since $b-k\ge2$ (at least three if $k=1$).
With $u=j/a$, $\xi_-=Ju/(1-u)$, so
$j-\xi_-\le a-3\min(J,a/4)$ by $4(1-u)+1/(1-u)\ge4$.

Put $p_+=(k+1)/(a+k+1)$, $C=(2+1/z_0)/z_0$, and
\[
 e_0=\delta_0=C/(2L^2),\quad
 \kappa_L=1+1/(4z_0)+1/(2L^2z_0^2),\quad
 F_*=1+\indicator_{s>0}C[p_++(1-p_+)/L].
\]
Indeed \eqref{eq:ordinary-cost} gives $\lambda-\nu\le B_*/z_R^2$ with
$z_R=1/(\alpha_*\min\{w_P,1,w_S\})\ge z_0$ on $Q_R$, so $(\lambda-\nu)z_*\le e_0$ since $z_*\le z_R+1$.
The squared entries of $\mathbf z/z_R$ span at most $C$.
For $s>0$ they are at most $1+C,1+C/L$ on $P',Q'$.
For $s<0$ only $w_S>1$ needs checking. Then $w_P\ge a/\nu$,
$w_S=1+(1-w_P)/(\nu+y)\le\nu/a$,
so $a(w_S^2-1)\le1-w_P^2$. Thus $\pi\le p_+$, $q\le ap$ and
$\big||P'|-p\big|\le r_0$ give $\|\mathbf z/z_R\|^2\le nF_*+Cr_0$.
Take $\Theta=F_*B_*$ and $G_*=(\pi_0-\kappa_L\omega_0)/\Theta$.

When $k=0$, use $\delta_0=0$ and the bounds preceding the proposition. Put $x=\xi_+$, $H=L+1$, $\rho=1/\pi=a+1+ax/b$. Here $\gamma_P=\nu(1+b/\xi_0^2)$, $\gamma_+=\nu(1-2/\xi_0-a/\xi_0^2)$.

Since $\xi_0\ge H+x$, we can use
\[
 c_Q=L(1-2/H-a/H^2),\quad\Theta=\frac{\eta}{(H+x)^2},\quad
 \eta=(1+\indicator_{s>0}/b)^2/8 .
\]
Take $e_0=1/(8bH^2)$ and $\kappa_L=1+a/[b(a+1)^2]+e_0/b$.

Put $K=(\bar\lambda+b-1)(\bar\lambda+1)^2/2$, $v=0.45b$,
$Q_0=Q'_-$ and $m_-=e(Q_0)$. Count edges $jr$ of $J$ from
$Q'_+$ to $Q_0$ with both degrees $b$ in $G$, writing $h_j$ for their
number at $j$. In counting from $Q_0$ an exceptional vertex of deviation $j'$ costs at most $bj'$ edges,
since on the other side it meets $P'$ and costs at most $b+j'-1$. Discounting $v_2$ too, and using
$|Q_0|\ge n-(a+1)(p+r_0)$, gives
\[
 \sum h_j\ge b|Q_0|-br_0-b-2m_-\ge apx-b(a+3)r_0-2m_- .
\]
In $G$ the ends have equally many private neighbors, at least $(h_j-d_{Q_0}(r))_+$
since $j$ has one in $P'$ and at least $h_j-1-d_{Q_0}(r)$ in $Q_0$. These edges miss $\mathcal U$, and
the bound after \eqref{eq:general-leverage} gives
\[
 K\sum_{jr}(\ell_{jr}-2/(\lambda+1))\ge
 \sum h_j^2-2bm_-\ge2v\sum h_j-av^2(p+r_0)-2bm_- .
\]
Thus \eqref{eq:common-excess} gives the required estimate with
$\Delta_0=av(2x-v)/(K\rho)$ provided that
\[
 Kt_0\ge\max\{2vb(a+3)+av^2,(2v+b)(\bar\lambda+b)^2/G_*\},
\]
since $\xi_0\le\bar\lambda+b$. Take
\[
 G_*=\min_{x=0,b-1}\frac{(H+x)^2}{\eta}
 \left(\frac1\rho+\frac{\Delta_0}{t_0}-\kappa_L\omega_0\right).
\]
This suffices throughout the interval. After multiplication by $\rho$ the required upper bound for $G_*\eta\rho/(H+x)^2$ is affine, and the left side is convex since $3\rho>2(a/b)(H+x)$.

For $d<8$ we cover the $82$ choices ($3\le d<8$, $b\ge4$, $0\le k<b$, only $k=0$ at $d=3$, $D=a$ or also $D=b$ for $d\ge5,k>0$) by $37$ intervals.
Keep $k=0$ separate. For $k>0$ split before $2$ if $D=a$.
For $D=b$ split before $2,4$ at $d=5$, before $4$ at $d=6$, nowhere at $d=7$.
Use the smallest $L$ and largest $\bar\lambda$ throughout each interval.
In $c_P,z_0,g_l$ use its left endpoint and in $c_Q,H_*,p_+$ its right,
taking the smaller endpoint value of $\pi_0$.
Indeed at fixed $L$ the maximum in \eqref{eq:ordinary-contrast} grows by at most two per step, so $z_0$ increases, as does $k+\indicator_{l>k}$ weakly.
Round radicals in $L,X=\sqrt{V_*}$ down to four decimals and those in $\bar\lambda,\sqrt D,\sqrt h$ up.

Write \eqref{eq:star-score} as the comparisons $P-Q/t_0>M+N'/t_0$.
In each, $P>M+0.01$. Put $t_0=\max (Q+N')/(P-M-0.01)>0$,
giving margin $0.01$. The completed-square margin exceeds $0.006$.
The derivative, positivity and variance tests and the bound on $Kt_0$ for $k=0$ also~hold~(\calc{C1}).

It remains to treat $d\ge8$. Take $\bar\lambda=d+1$,
$L=d+0.48\indicator_{s=-1}$, $\kappa_L=1.032$, $z_0=d$.
For $k>0$ decreasing $L$ only enlarges $B_*$. In \eqref{eq:ordinary-contrast} with $\nu$ replacing $L$
the maximum is at most $a$ (at most $d/4$ for $s=-1,k=1$),
and $\nu+1-a/\nu\ge d$. Thus $e_0<0.01$, $\delta_0\le2/d^2$, $c_P\ge d$
when used and $c_Q\ge L-3-(k-1)_+/d$.

Take $t_0=d/(4\chi)$ and $zX-R_N=1/(6+2\chi)$.
Then $z\ge D-(1-i)/8$ gives $z^2 V_D>6/7$.
For $\chi=1,2$ respectively, $zX=R_N+zw_0\le3/16,3/5$,
so $X^2\le V_*$, $c_0<1.17$ and $\varrho_0>D/75,D/117$. Since $2h/D\le\sqrt h$, $\sqrt h/z\le1/3$
and $Dh/z^2\le1$, the trace follows from
\[
 \frac2{L+1}+\frac{h\vartheta_0}L+
 \frac1{4\chi}\left(\frac dD+\frac1{6d^{2-\chi}}+\frac1{256d}\right)<1
\]
by checking $d=8$ (the middle derivatives sum to at most $1/d^2$),
using $0.675$ for $D=b$. In \eqref{eq:joint-variance} the first term
is at most $1.025^2/24$ for $\varphi_*\ge0.06$, and otherwise at most
\[ 0.55[D/(D+1)-0.55]/(D-2)\le0.0275. \]

Put $A=1.25+0.5i$ for $D=a$, $A=3.75$ otherwise. For $k>0$,
$F_*=1$ if $s=-1$, $F_*<1.15$ otherwise ($1.08$ for $k=1$ by $p_+\le2/11$).
As $H_*>\sqrt2d$ at $k=1$,
\[
 G_*/d\ge2(1+\indicator_{k=1})[d\pi_0-1.032d\omega_0]/F_*>A
\]
by checking $d=8$ at $k=1,2$ for $D=a$ and $k=b-1$ for $D=b$.
For $k=0$, $0.72\le ab^2/K\le1$ gives $2vb(a+3)+av^2<Kt_0$,
$(2v+b)(\bar\lambda+b)^2<5Kt_0$. At $x=0,b-1$ respectively
$\rho/H\le10/9,2$ and $(H+x)^2/(d\rho)\ge1,16/9$, so
\[
 G_*\eta/d\ge\min\{1-5.6/d,16(1-6.6/d)/9\}\ge0.3>(A+0.3)\eta.
\]

This proves \eqref{eq:star-score} except the last term for $D=a$
as $\omega_0\alpha_0\le\chi/t_0$ and $\chi/t_0\le1/2$ for $D=a$. Here
$Rg_l+(R-1)l\ge R(d+k-1+0.75i-0.01)$. Completing the square gives
\[
 G_*(c_Q+e(l))+(R-1)l-I\ge
 Ad(d-3+0.48i)+R\left(d+0.75i-0.01-\frac{d+i}{4A}\right)>NR ,
\]
since $R>A$, $R(d+1)\le d(d+i)$ and $0.3d(d-3)>R+1$ covers $k=0$.
The last difference has positive coefficients in $d-8$.
\end{proof}

\begin{proposition}\label{prop:seven-supply}
Assume $c<1$, $b\ge7$, and $G$ is not almost regular. If $2\le|S|\le3$ and $\sum_{v\in S}d(v)\le3b$, then some $u\in\mathcal U_b(S)$ satisfies
$\beta\ge\max\{0.755,0.953-1.19/(b-1)\}$, $\varphi\le0.018$,
$\tr W-(b-1)c_\lambda\le0.662$ and $V\le0.42V_b$.
If \eqref{eq:forward} holds we can require $V\le0.00022(7/b)^4$.
\end{proposition}
\begin{proof}
Call the two cases F and N according as \eqref{eq:forward} holds or fails. Paired constants are given in this order. In N apply the $k=0$ bounds before Proposition~\ref{prop:ordinary-supply}, so $\nu>b-0.14$.
In F take $y=\xi_-/b$, $\xi_0=\nu+\xi_-$, $z_*=\nu+(\xi_--a)/\xi_0$, $\epsilon_b=1/(\xi_0z_*)$. The quotient and Proposition~\ref{prop:tree-round} at depth one (direct Type~$\mathrm{II}$ if $\xi_-<1$) give $\nu=b+s\xi_-\epsilon_b$, $0<\lambda-\nu\le\epsilon_b^2/12$ by \eqref{eq:deviation}. Here $|\nu-b|=\omega_{\xi_-}\le\omega_b<0.072$. Hence $z_*\ge\nu-a/\nu\ge41/7$ and
$\epsilon_b^{-1}=\nu^2-a+(\nu+1)by\ge(b/7)^2\psi$, $\psi=41+55.3y$
(use $\nu\ge b$ for $s=1$ and check both endpoints). Thus $|\lambda-b|<0.073$ and $b|\lambda-b|\le b\omega_b+b\epsilon_b^2/12<0.51$. Since $\pi\le7/85$, $\nu-\bar d\le\pi/z_*$ gives $\lambda-\bar d<0.015$.

Scale by $1/|\alpha|$ to obtain entries $z_*+s,z_*+s/\xi_0,z_*$. In both cases dropping the edge terms in \eqref{eq:deviation} gives
$\varepsilon+(b-3.3)r_0\le nA/\xi_0^2$, $A=(0.09,1/6)$.
Indeed $\gamma_P,\gamma_+>\nu-3>b-3.14$. In F the squared norm divided by $z_*^2$ is at most $n(1+1/41)^2+0.33(p+r_0)<1.08n+0.33r_0$, absorbing the last term on the left. In N use $(1+1/b)^2/8<1/6$.

Take $t_0=(0.645,0.43)$, $z=(z_*,b-0.15)$, $c_0=(1.05,1.25)$,
$h=(0.27+0.74y^2,1/2)$, $w_0=h/(z\xi_0)$.
In F restrict $\mathcal U_b(S)$ to $Q'_-$, in N use all of it. Put $f=1+49y/36$ in F and $\pi_0=(1/f,6/7)$, using $[1-(a+1)\pi]^{-1}=1+b(a+1)y/[a(b-1)]\le f$ in F.

At least $q+r_P-2r_Q$ vertices have degree $b$ and $|Q'_+|\le a(p+r_0)$. The first two distance classes contain at most $3b,3b^2+r_0$ vertices since $d(v)-1\le b$ plus the contribution of $v$ to $r_0$. Thus
\[
 |\mathcal U|\ge n\pi_0-3-3b(b+1)-(a+3)r_0.
\]
By \eqref{eq:common-excess} with $\chi=2$, the count loss and the constant part of the trace bound total at most $(3b^2+4b+7+6/t_0)r_0<4b^2r_0$ since $q_S\le3b$, $r_0\ge1$. As $\xi_0/h\ge1.95b$ by the endpoints, $2/\varrho_0=2c_0\xi_0^2/(bh^2)>4b^2/(b-3.3)$. Since $\sum_{\mathcal U}r_u\le2\varepsilon$, \eqref{eq:joint-point} follows if
\[
 \pi_0-\frac{2(1+\lambda-\bar d)}{(\lambda+1)t_0}>\frac{2Ac_0}{bh^2}.
\]
In N the left side exceeds $0.25$ and the right is below $0.24$. In F set $d_*=2.03/(7.927t_0)$. We use
\[
 h^2(1-d_*f)>0.027f,\qquad
 0.00022\psi^2>h(h+1)+y(1-y)+0.001 .
\]
Indeed in the two differences substitute $y=x/(1+x)$ and multiply by
$(1+x)^5,(1+x)^4$, respectively. All coefficients exceed $0.00006$,
including the leading coefficients for $y=1$.

We next bound $V$. In F the trial ratios lie between $1$ and $1+s\epsilon_b$,
as $u\in Q'_-$ has no neighbor in $P'$. In N, $z_u\ge b-1/\xi_0>z$,
so the ratios are at most $1+1/z$, with range at most $1/z$.
Thus $\max d_{ui}+\sqrt b\,w_0<c_0$ (use the endpoints in F).
Let $m$ be the midpoint and $R$ half the length of the corresponding interval. Taking root mean squares
about $m$ gives $V+(\mu-m)^2\le(R+w_0)^2$ by \eqref{eq:joint-point}.
In F, $|(\mu-1)/(s\epsilon_b)-y|\le\epsilon_b/(12b)$, so
$V/\epsilon_b^2\le h(h+1)+y(1-y)+0.001<0.00022\psi^2$.
In N, $b\sqrt V\le7(1+1/7.86)/13.7<0.576$.

Completing the square in $\zeta_u$ gives
\[
 t_u\max c_{ui}\le t_0(\max\{1,m+R\}+bw_0^2/4)<\theta=(0.662-0.016\indicator_{s=-1},0.493).
\]
For $H=b-1$, $x=\mu_\perp-c_\lambda$, \eqref{eq:general-leverage} gives
\[
\begin{aligned}
 H\beta&\ge\lambda-2\lambda/(\lambda+1)-\theta
 \ge H-1.72+2/(H+2)\ge\max\{0.755H,0.953H-1.19\},\\
 Hx&\le\theta-(\lambda-b)(\lambda-b+1)/[b(\lambda+1)]\le P_0=(0.662,0.496).
\end{aligned}
\]
Use $\lambda\ge b$ for $s=1$ and minimize both final gaps in the first line at $H=6$.
Also $\mu-c_\lambda\le1-K_0/H$ with $K_0=(0.67,0.61)$ by $\lambda-b\le(0.073,1/7)$.
At $\varphi=0.018$ the right side of \eqref{eq:joint-variance} is at most
$P_0[1-(K_0+P_0)/H]/[H(H-1)]+\sqrt{0.018V/H}$.
Using $V\le0.00022(7/b)^4$ in F and $V\le(0.576/b)^2$ in N, this decreases for $H\ge6$ and is below $0.018$ at $H=6$.
\end{proof}

\begin{proposition}\label{prop:priority-ordinary}
\begin{enumerate}
\setlength{\itemsep}{1pt}
\setlength{\parsep}{0pt}
\item If $c>1$ and $d\ge5$, then $G$ is almost regular.
\item If $c<1$ and $b\ge7$, then $b-1\le\delta\le\Delta\le b+1$.
\end{enumerate}
\end{proposition}
\begin{proof}

Suppose the conclusion fails. We will redistribute neighbors of a vertex $u_1$ between $u_1$ and a distant vertex $u_3$. Use Proposition~\ref{prop:priority-edge} to choose $u_1u_2$, with the exception below. Set $\sigma=\operatorname{sgn}(x_{u_1}-x_{u_2})$, $i=(1+\sigma)/2$.

In (i) use $[d-1,d+1]$ unless all degrees lie in it, in which case use the last choice in Lemma~\ref{lem:second-five} with $d_1=d-1$.
For $d=5,6$, \eqref{eq:initial-window} and Proposition~\ref{prop:no-eight-wide} give $\lambda\le d+0.88$, $d-1\le\delta\le\Delta\le d+2$.
Take $D=d+1-i$ and use the table in Proposition~\ref{prop:ordinary-supply}(i).

In (ii) use $[b-1,b+1]$, $D=b$. By \eqref{eq:initial-window}, $|\lambda-b|\le4-\sqrt{15}<0.14$, so $d(u_1)+d(u_2)<2\sqrt2\lambda<3b$.
Proposition~\ref{prop:seven-supply} gives the bounds in the large $D=b$ row for the chosen sign, since $1/2+1.4/b\le0.70$.

Write $d_1=d(u_1)=D+\sigma f$, $d(u_2)=d_1-\sigma$, $f\ge2$ ($f=2$ for $d=5,6$ in (i)), and take $u_3\in\mathcal U_D(\{u_1,u_2\})$ as above. Put
\[
\begin{gathered}
\theta=x_{u_2}/x_{u_1}=1+e,\quad \epsilon=|e|,\quad e=-\sigma\epsilon,\quad \rho_0=1/\theta,
\\
\upsilon=1/D,\quad  W=\upsilon/\epsilon,\quad h_0=\theta W,\quad \zeta=\sigma(\lambda-D),\quad z=\zeta W,\quad \mu=1-ez.
\end{gathered}
\]

Write $c_{u_1i}=1+ew_i$ off $u_1u_2$. At common neighbors the endpoint bounds give $0\le w_i\le1$ and $(c_{u_2i}-1)/e=\rho_0(w_i-1)\le0$. Since the mean $(\lambda/d(u_2)-1)/e$ is positive, $\kappa=\max_{j\sim u_2}(c_{u_2j}-1)/e$ is attained outside $N[u_1]$. Thus $0<\kappa\le1$ and $\kappa\le w_i\le1$ at private neighbors. For $\sigma=1$, $\rho_0-\theta\le1+e\kappa<1$ gives $\epsilon<0.382$, otherwise $\epsilon<1$.
Summing gives $\sum w_i=(f-\zeta)/\epsilon-1\le d_1-1$, hence $fh_0\le1+z$, and $\kappa\ge\kappa_0(f):=[(f-1-\zeta) W+\upsilon\rho_0]/[1+(\sigma(f-1)-1)\upsilon]$, increasing in $f$ since $\upsilon W(\lambda-\rho_0)>0$.

The exchange has two stages. First replace $u_1u_2$ by $u_{1+\iota}u_3$ ($\iota=0,1$). Split the other edges at $u_1$ and, for $\iota=1$, one attaining $\kappa$ at $u_2$, between $u_1,u_3$. The differences in counts and $w_i$-sums (first minus third, including any $\kappa$-edge) are $\iota+\sigma j-j_1$ and $\delta'$. Next assign $N(u_3)$ to $u_1,u_2,u_3$ with counts $\mathbf k=((D-1+j_1)/2,1,(D-1-j_1)/2)^\top$, respectively. Distance and the private neighbor ensure simplicity. When $\iota=1$, another private neighbor of $u_2$ may be used, replacing $\kappa$ by its normalized weight in the split and in $y$. Then
$\Gamma=\theta+\rho_0-2=e^2/\theta$, $g_{u_2}=ey$, and $g_{u_1}-g_{u_3}=e\delta_1$, where $y=z-\rho_0+\iota\kappa$ and $\delta_1=j/\epsilon+zj_1-\delta'$. The contrast vector in \eqref{eq:cut} is $\mathbf e_{u_1}-\mathbf e_{u_3}$ for $\iota=1$ and $\mathbf e_{u_2}-(\mathbf e_{u_1}+\mathbf e_{u_3})/2$ for $\iota=0$.

Fix the first split and average only over the assignments of $N(u_3)$ with these counts. For $d\ge5$ take
$\beta=\beta_*$ and $V=V_*$. Set $\eta=1-\upsilon$, $w=j_1\upsilon$,
$\psi=Wh_0$ and $r_\varphi=10^{-3}\lceil10^3\sqrt{\varphi_*}\rceil$.
For $\Sigma=r_\varphi L_C+VJ_k/[(D-1)r_\varphi]$ and $p(\omega)=\det(H+\omega\Sigma)$
we test
\begin{equation}\label{eq:three-certificate}
 4\psi^3[p(1)-p'(1)]/\upsilon>0.
\end{equation}
Write $\mathcal D=[p(1)-p'(1)]/\Gamma$, $R=\psi V/V_D$, $M=H+\Sigma$.

Let $U$ have columns $\mathbf1,\mathbf e_{u_2}$ and put $A=U^\top H U$, $B=U^\top\Sigma U$. As $k_{u_2}=1$,
\[
 P:=\frac{\det A-\det B}{\Gamma}
 =\eta(\beta-R)+\iota(1+\Gamma/4)-\theta(y-e/(2\theta))^2.
\]
For $P\ge0$ we have $A+B\succ0$ since $A\succeq0$, $A_{11}=\Gamma>0$
and $\ker B\subseteq\mathbb R(1,0)^\top$.
Complete the columns of $U$ to a basis $E$ with $E^\top M E=(A+B)\oplus m$.
Writing $n=(E^\top\Sigma E)_{33}$ gives
$(\det E)^2\Gamma\mathcal D=m\Gamma P-n\det(A+B)$.
Thus $P$ cannot vanish on an interval where $\mathcal D>0$, since $n\ge0$.
If $P$ is positive at one point, it stays positive throughout. The same identity then gives $m>0$, $M\succ0$, $\tr(M^{-1}\Sigma)<1$ and $H\succ0$.
For fixed counts, $W,\beta,V,r_\varphi$, use trace convexity in $(y,\delta_1)$.

For the ordinary exchanges ($d\ge5$), start on each face at the smallest $W$ unless $\sigma=\iota=1$, when we use the largest $W$. For the short exchanges ($d\le4$) in Lemma~\ref{lem:short-drop}, start at the smallest $W$ with $V=0$.
For $\iota=1$ the ranges below give $\beta>R$ and $-1\le\theta y\le\theta$
(at maximum $W$ use $\theta y\le2/3\le\theta$), so $P=\eta(\beta-R)+(1-y)(1+\theta y)>0$.
Otherwise $\beta-R\ge0.34$, $\theta\in[0.675,1]$ and $2/3\le y+\rho_0\le1$ give
$P\ge0.34\eta-(3-\theta)^2/(36\theta)>0$.

Set $\rho=2/3$. Take $\iota=0$ if $\sigma=1$ and $z>\rho$, and $\iota=1$ otherwise.
We call a case \emph{large} if the corresponding entry in the table of Proposition~\ref{prop:ordinary-supply}(i) involves $V_D$, and \emph{small} otherwise.
Bound $|\zeta|$ by $\chi=1$ for $D=a$. For $D=b$ take $\chi=0.53$ if $\sigma=-1$, and $0.50$ if $\sigma=1$ ($0.478$ for $D=5$), by the bounds on $\lambda$ from $\sqrt{d(d+1)}$ in (i).
Since $fh_0\le1+z$, we have $|z|<0.1$ in (ii), and $z\le\zeta(1+\sigma f\upsilon)/(f-\zeta)$ for $\zeta>0$, decreasing in $f$. Thus $\iota=0$ requires $f=2,D=a$, since for $D=a=d,\sigma=1,f\ge3$ in (i), $d\ge7$ and $\zeta<1-1/(d+2)$ by \eqref{eq:initial-window}, so $z<(d+1)(d+3)/(d(2d+5))\le80/133<\rho$.

We first choose the sizes of the two parts. For even $f$ take $j=0$, $j_1=(D-1)\bmod2$. For odd $f$ ($\iota=1,D\ge7$) take $l\equiv D-1\pmod2$ nearest to $D/f$ (ties down), $j=\operatorname{sgn}(D/f-l)$, $j_1=-jl$. Thus
\[
 |j|/f\le t_{\rm bal}:=j_1+jD/f\le1,\qquad -\eta/3\le w\le(1+2\upsilon)/3 .
\]
Indeed $D-fl$ is odd for odd $f$, so rounding down gives $fl\le D-1$. Rounding up gives $3l\le D+2$ since $l<D/f+1$. The count difference has the required parity.
For odd $f$, $|1+j-j_1|\le2+|j_1|\le D+2$ for $\sigma=1$, while
$|1-j-j_1|\le\max(2,|j_1|)\le D/2$ for $\sigma=-1$.
Both are at most $d_1$ since $\lambda<2d_1$.

For $\iota=0$ or in small cases with $\sigma=-1$ we have $j=0$.
Alternate in decreasing order starting at $u_3,u_1$, respectively.
This gives count difference $\iota-j_1$ and $0\le(2\iota-1)\delta'\le1$.
In the latter case $j_1(\chi-1/2)W-1\le\delta_1\le j_1\chi W$.
Indeed $j_1=1$ requires $D=6$. All four terms then are at least $\kappa$
by Lemma~\ref{lem:second-five}, so $\delta'\le1-\kappa$ and
$\delta_1\ge z+\kappa-1\ge W-1$ by $\kappa_0(2)$.

Otherwise $\iota=1$. The $d_1$ terms have mean $\alpha$ with $d_1(\alpha+z)=f\mu/\epsilon-1+\kappa$.
Over splits of the prescribed sizes the mean of $\delta_1$ is
\[
 \bar\delta_1=-(1-t_{\rm bal})\alpha+t_{\rm bal}z+j(1-\kappa)/f .
\]
Here $h_0\le1$ by $2h_0\le1+z$, since $z\le\rho$ for $\sigma=1$ and $z\le W<h_0$ otherwise.
Thus $|z|\le1$. If $j\ne0$ then $\kappa\ge\kappa_0(3)\ge W\ge|z|$ since $\rho_0\ge W$.
Hence $|\bar\delta_1|\le(1-t_{\rm bal})\alpha+t_{\rm bal}|z|+|j|(1-\kappa)/f\le1$.
Pass from a split minimizing $\delta_1$ to one maximizing it by successive swaps. Each swap changes $\delta_1$ by at most two, so some split has $|\delta_1|\le1$.

For $\iota=0$ we have $\zeta\le1-1/[2(D+1)]$ by \eqref{eq:initial-window} in (i), or by $\lambda-b<-1/(2b)$ in the application below. Thus
$\rho\le z\le W\le(1+2\upsilon)/(2-\zeta)\le1+3\upsilon/2$.
Use $(w,\delta_1)=(l\upsilon,1+lz)$ for $-1\le l\le1$ ($l=0$ for $D=5$). Here $l=0$ covers $j_1=0$ by symmetry, and $l=\pm1$ give $z\pm1$ at $w=\upsilon$ after reflection.

For $\iota=1$ put $m=3$ if $\sigma=-1,f\ge3$, and $m=2$ otherwise.
Then $\kappa\ge\kappa_0(m)$ gives
\[
 z+\kappa\ge(m-1)W+\upsilon\rho_0,\qquad
 y\ge((m-1)W+(1-\sigma)\upsilon-1)\rho_0 .
\]
In large cases use $-\eta/3\le w\le(1+2\upsilon)/3$ unless restricted below.
Put $X=\theta y$. On each face write $W$ as an increasing affine function of $t\in[0,1]$.

For $\sigma=1$ use $\upsilon/0.382\le W\le W_*(\upsilon)$, where
$(A,B,W_*(v))=(\rho,0,5/6+v)$ for $D=a$, $(0,\chi,(1+2v)/(2-\chi))$ otherwise.
In small cases lower $W-1$ to $W-\max\{1,\max W\}$ to keep it nonpositive.
As $z\le A+BW$, take
\[
 X\le A+B(W-\upsilon)-(1+A)\upsilon/W
 \le A+B(W_*(\upsilon)-\upsilon)-(1+A)\upsilon/W_*(\max\{\upsilon,1/6\}).
\]

Suppose $\sigma=-1$. When $d\ge5$ and we use Lemma~\ref{lem:second-five}, put $k=D-2\ge4$,
$T=\theta$, $q=1+e\kappa$. Then $y/W=D(q+1/T-1)-\lambda$.
For $q\le\sqrt T$ this is at most $1+D(\sqrt T+1/T-2)\le0.55$
by convexity on $[1+1/k,2]$
and $\sqrt{1+1/k}\le1+1/(2k)$. Otherwise \eqref{eq:common-peak} bounds it by
\[
 2k/(k+1)-1+(q-1)(2-(k-1)/q)\le0.6.
\]
Indeed $1+1/(2k+1)<q\le\lambda/k<3/2$ by the private ordering,
and the convex upper bound takes values $1/2+1/[(k+1)(2k+1)]$
and $2k/(k+1)-(k-1)/3$ at the endpoints.
This covers the small cases, where $\upsilon\le W\le(1-2\upsilon)/(2-\chi)$.

In large cases use $\upsilon\le W\le W_*=(1-2\upsilon)/(2-\chi)$
and $0\le w\le\upsilon$ for $m=2$. For $m=3$ take
$\upsilon\le W\le W_*=(1-3\upsilon)/2$. Here $D\ge9$ by
Proposition~\ref{prop:no-eight-wide}, since $D=7,8$ would give $\delta\le D-3$
but $\lambda>D-0.14$ in (ii) and $\lambda\ge3+\sqrt{17}$ in (i) by \eqref{eq:initial-window}.

For $m=2,D=a$ use $y\le0.6W$ by Lemma~\ref{lem:second-five}.
Otherwise $X\le\zeta h_0+\min\{\upsilon/W,5/12\}$.
Indeed $\theta(\kappa-\rho_0)\le\sqrt2-1<5/12$,
by $\kappa\le1$ for $\theta\le\sqrt2$ and by
$e(\kappa-\rho_0)\le3/\sqrt2-2$ and $\theta/e\le2+\sqrt2$
from Lemma~\ref{lem:steep} otherwise.
For $m=2,D=b\ge7$ use $X\le0.53h_0+(1-t)5/12+2.06\upsilon$,
since the minimum is at most $(1-W/W_*)5/12+\upsilon/W_*$ and $1/W_*<2.06$.
For $m=3$, $\zeta\le1-\upsilon/2$ by \eqref{eq:initial-window}
for $D=a$ and by $\chi$ otherwise. Hence use $X\le(1+5\upsilon)/2$.
By convexity it suffices to check $W=12\upsilon/5,W_*$:
the first leaves $1/12-0.9\upsilon+1.7\upsilon^2>0$ and $1/W_*\le3$ at the second.

For $\iota=1$, take all combinations of the endpoints of the intervals for $w,\delta_1,y$.
For $\iota=0$, take $z\in\{2/3,W\}$ and set $(w,\delta_1)=(l\upsilon,1+lz)$, where $l=\pm1$ in the large cases and $l=0$ for $D=5$.

Once $\mathcal D>0$ on the indicated faces, continuation gives $P>0$. For real nonnegative counts summing to $D$, use $J_k=\mathbf k\mathbf k^\top/D$ and $L_C=\diag(\mathbf k)-J_k\succeq0$. Only integer counts require an assignment. Keep $\delta_1$ fixed
for $\iota=1$ and set $\delta_1=1+wz/\upsilon$ otherwise.
In the basis $\mathbf1,\mathbf e_{u_2},\mathbf e_{u_1}$ only the last row and column of $H+\omega\Sigma$
vary with $w$, affinely except for the last diagonal entry, which is quadratic, so $\mathcal D$ is quadratic at most.
Let $k_{\rm end}$ be the first count for $\iota=1$, the third otherwise.
For these ordinary cases, at $k_{\rm end}=0$ we have respectively
\[
 H_{11}-g_1^2/\Gamma=-(g_1-\Gamma/2)^2/\Gamma\le0,\qquad
 H_{33}-g_3^2/\Gamma=1+3\Gamma/16-\theta(1+Dz-\rho_0)^2/4<0.
\]
Here $D\ge5$ and $W\ge z\ge2/3$ give $0.7\le\theta=1-1/(DW)<1$ in the second case. Thus $H\not\succ0$ while $\Sigma\succeq0$ and $P>0$, so $\mathcal D\le0$ at this endpoint.
Hence $\mathcal D/k_{\rm end}$ is concave (affine plus a nonpositive constant divided by $k_{\rm end}$).
Positivity at the two endpoints therefore gives $\mathcal D>0$ throughout the count interval.
For fixed $w$, trace convexity applies on the rectangle in $(y,\delta_1)$ when $\iota=1$. For $\iota=0$, the pair $(y,\delta_1)=(z-\rho_0,1+wz/\upsilon)$ is affine in $z$, so the same argument applies along this segment. In this case interchanging the first and third coordinates sends $(w,\delta_1)$ to $(-w,-\delta_1)$. Thus the upper endpoint at $-w$ gives the lower endpoint $\delta_1=wz/\upsilon-1$ at $w$. Trace convexity then covers the interval between them for fixed $w,z$.

To evaluate \eqref{eq:three-certificate}, write $K=\diag(\mathbf k)$ and choose an orthonormal basis beginning with $K^{1/2}\mathbf1/\sqrt D$.
The first diagonal entry of $K^{-1/2}HK^{-1/2}$ is $\upsilon\Gamma>0$. Let $U_0$ be its Schur complement and $N_0$ the compression of the normalized matrix to the orthogonal complement of the first basis vector.
In this basis the normalized shift is $\diag(\tau,r_\varphi,r_\varphi)$ with $\tau=V/[(D-1)r_\varphi]$.
In $p(1)-p'(1)$ the linear term cancels, and the quadratic and cubic coefficients occur with multipliers $-1$ and $-2$. Thus
\[
 \frac{p(1)-p'(1)}{\det K}
 =\upsilon\Gamma(\det U_0-r_\varphi^2)-\tau r_\varphi(\tr N_0+2r_\varphi).
\]

In large cases write $\upsilon=\xi_D/n_*$, $0<\xi_D\le1$,
with $n_*=6,8$ for $D=a$ and $6,7$ for $D=b$, in sign order $+,-$.
Use $n_*=9$ instead when $\sigma=-1,f\ge3$. Divide the polynomial in
\eqref{eq:three-certificate} by $W^\iota h_0^{1-\iota}$.
Cancel the largest power of $\xi_D$ that divides the resulting polynomial in large cases.
Expand the result in the unnormalized product Bernstein basis
$\xi_D^i(1-\xi_D)^{n-i}t^j(1-t)^{m-j}$, using the degrees $n,m$ in the two variables
(the first is absent for small cases).
Use the binomial theorem to expand $1=(x+(1-x))^k$ in each coordinate.
All coefficients are nonnegative. Those at $(n,0)$ and $(n,m)$ are positive, and their basis functions cannot both vanish for $0<\xi_D\le1$ and $0\le t\le1$. In the small cases only the two endpoints in $t$ are needed for strictness.
For $\iota=1$ the six large and five small families give $6\cdot8+5\cdot4$ tests. The cases with $\iota=0$ give $4+2$ more, for a total of $74$ ordinary tests~(\calc{C2}).
Thus \eqref{eq:shift-test} gives a permutation with
$S_{C\Pi}-Q_F\succ0$, ensuring connectivity by \eqref{eq:cut} and strict decrease by \eqref{eq:slot}.
\end{proof}

\begin{lemma}\label{lem:short-drop}
Suppose $b\ge4$ and $b-1\le\delta\le\Delta\le b+1$. If either $c<1$ and \eqref{eq:forward} fails, or $c>1$ and $d=4$, then $G$ is almost regular.
\end{lemma}
\begin{proof}
Suppose otherwise. Then $r_P=0$ and $r_Q\ge1$ vertices have degree $b-s$. Choose $u_1u_2$ by the final choice in Lemma~\ref{lem:second-five} with $d_1=b-1$ if $s=1$, and Proposition~\ref{prop:priority-edge} on $[d,d+1]$ otherwise.
Use Proposition~\ref{prop:ordinary-supply}(ii) with $D=a$.
For $d\ge5$ apply the preceding exchange with $\sigma=-s$, $f=2$, using
$\lambda-b<s/g\le-1/(2b)$ when $\sigma=1$, as shown before Proposition~\ref{prop:ordinary-supply}.

Let $d\le4$. Take $\iota=\mathbb{1}_{\{D>3\}}$, $j=0$, $j_1=(D-1)\bmod2$ and $\xi_V=V/V_*\in[0,1]$. Use $r_\varphi=0.584,0.400,0.245$ for $D=3,4,5$, respectively.
Put $r=1-\zeta=|\lambda-b|$. As $T:=\sum w_i=(1+r)/\epsilon-1$,
$\epsilon\ge(1+r)/d_1$. By \eqref{eq:initial-window},
Proposition~\ref{prop:no-eight-wide} and the bounds preceding
Proposition~\ref{prop:ordinary-supply} when \eqref{eq:forward} fails,
we may use the following ranges.
\[
\begin{array}{c|ccc}
 D&3&4&5\\ \hline
 r &[1/8,5/24]&[1-\chi,1]&[1/9,1/3]\\
 \epsilon_{\max}&(4-r)/12&0.382&1
\end{array}
\qquad
\chi=\begin{cases}0.90&c<1,\\0.83&c>1.\end{cases}
\]
Indeed for $D=5$, $\lambda^2<75/4$ and
$r\ge L_1-4$ if $c>1$, while $r>1/(8+0.21)$ if $c<1$.
For $D=3,5$ the three terms at $u_2$ off $u_1$ sum after normalization
to $A=r/\epsilon+\rho_0\le3\kappa$, with
$A\le2\kappa-\rho_0(1-w_i)$ for any common neighbor $i$.

For $D=3$, $A\ge(1+\sqrt{1/8})^2>1.8$, so $w_i\ge A/3$
at private neighbors and $w_i\ge A-1\ge A/3$ at common neighbors.
Thus $T\ge4A/3$ gives $3-r\ge\epsilon(3+4\rho_0)\ge12\epsilon-1$,
proving the stated cap. Pairing the extremes gives
$|\delta_1|\le1-A/3$, so test $1-A/3$ by symmetry at both ends of the $r$ interval.

For $D=4$ alternate with $0\le\delta'\le1$. Since $\kappa_0(2)\le\kappa\le1$,
\[
 W-3\rho_0/4\le y\le\chi W+1-\rho_0,\qquad y+\rho_0-2\le\delta_1\le\chi W .
\]
At the lower $y$ bound use $\chi=0.90$ and the weaker $c>1$ bounds of
Proposition~\ref{prop:ordinary-supply} for both cases. For $c<1$ raise
$\beta$ there to $0.46+140V$ at the same $V$ before interpolating in $y$.

For $D=5$ move a private term $p\in[3/16,1/2]$ from $u_2$ to $u_1$.
Indeed $A/3\in[11/54,1/2]$ since $e\ge(1+r)/3\ge10/27$ and $r/e\le3/4$.
If $\kappa>1/2$, then $q=1+e\kappa>\sqrt\theta$ in Lemma~\ref{lem:second-five},
so all three terms are at least $(\rho_0+q-1/q-1)/e>1/2-1/((1+e)(2+e))>3/16$.
Thus a term in the stated interval exists and is private by positivity.
Keep the smaller term $m$ at $u_1$ and give the larger $M$ to $u_3$.
The same lemma gives $A-p\le2\kappa\le2m$.
Thus $y=z-\rho_0+p$ and
$-1/2\le\delta_1=M-m-p\le\min\{1-(A+p)/2,T-A\}\le1/2$,
using $A\ge8/9$ for $e\le1/2$ and $T-A=1/e-1-\rho_0\le1/3$ otherwise.

For $D=5$ take $(p,r)=(3/16,1/3),(1/2,1/9)$ to bound $y$.
Here $\theta y=(1-r)h_0+p\theta-1$ is negative and positive, respectively,
since $0.4\le h_0\le0.74$ and $37/27\le\theta\le2$. Since $w=0$, we have
\[
 4[\mathcal D(0,l)-\mathcal D(0,0)]
 =2l\theta y-l^2\theta(1+\eta\beta+ey).
\]
The quadratic terms agree at $l=\pm1/2$. Hence it suffices to test $\delta_1=1/2$ for the lower $y$ bound and $\delta_1=-1/2$ for the upper bound.

Use $\beta=\beta_*$ from Proposition~\ref{prop:ordinary-supply}(ii).
Start at $V=0$ and maximum $\epsilon$ on each face and continue as above.
At fixed $\epsilon,V$ use trace convexity, noting that for $D=3$
the tested pair $(y,\delta_1)$ is affine in $r$.
Test the indicated vertices with $\epsilon$ varying independently
from $(1+\min r)/d_1$ to the largest permitted upper bound.
Cancel only the powers of $W$ and $h_0$ that divide the polynomial, substitute $1/W=D\epsilon$, clear denominators
and use the Bernstein test in the unit coordinates of $\xi_V,\epsilon$. Both intervals are closed. All coefficients are nonnegative and all four corner coefficients are positive.
The $2,6,2$ tests for $D=3,4,5$, respectively (\calc{C2}), therefore give an exchange contradicting minimality.
\end{proof}

\section{Excluding vertices of degree \texorpdfstring{$b-s$}{b-s}}\label{sec:opposite}
Assume $c<1$, $b\ge4$ and \eqref{eq:forward}. We use the minimal depth $d_0$ of Proposition~\ref{prop:tree-round}, since the auxiliary quotient in Proposition~\ref{prop:seven-supply} need not give these levels. Recall that $\operatorname{sgn}(\lambda-b)=s$, $a=b+s$ and $\ell=b-1$.

At depth one, minimality of $d_0$ and \eqref{eq:forward} allow us to take Type~$\mathrm{II}$ with $1\le\xi=\ell ap/(q-ap)\le b$. Thus in all cases $\omega\le\omega_b$ and $|h_{d_0+1}|/\sigma_2=\omega/\xi_{\leftarrow}\le\omega_1$. Hence $\lambda-\nu\le\mathcal E:=\gamma_0(h_{d_0+1}/\sigma_2)^2\le1/(8b^4)$.
At $b=4,5,6$, substitution gives $\underline\omega<\omega_1<\underline\omega+10^{-4}$ with $\underline\omega=0.0571,0.0376,0.0265$ for $s=-1$ and $0.0604,0.0393,0.0275$ for $s=1$. Thus $\lambda<4.124,5.10,6.084$ for $s=1$.

To bound the number of vertices of degree $b-s$, suppose all degrees lie in
$\{b-1,b,b+1\}$. Write $\mathcal R,\mathcal Q$ for the classes of
degrees $a,b-s$, of sizes $p+n_-,n_-$. In this count only, set $k=d_0$. Let
$L_i$ be the levels of distance to $\mathcal R$ capped at $k+1$.
Write $m_i=e(L_i)$ and $n_i^-=|L_i\cap\mathcal Q|$ at each level.
For $1\le i\le r=k+1$ set $E_i=e(L_{i-1},L_i)$ and $w_i=E_i-|L_i|$,
so $w_i\ge0$ for $i<r$. With $E_{r+1}=0$, counting degrees gives
\[
 E_1=a(p+n_-)-2m_0,\qquad E_{i+1}=\ell E_i-bw_i-2m_i-s n_i^-\quad(1\le i\le r).
\]

Normalize $y_1=1$. Put $w=y_0=a/\nu$, $y_2=1-sz=\phi(\nu)$,
$\delta_w=|w-1|=\omega+\ell z=(1-\omega)/\nu\le1/b$.
For $h=h_r$, $\iota=\indicator_{\mathrm I}$, $\zeta=\sigma_2+\iota h$
put $\lambda_0=\eta\sigma_2\zeta$, $\beta_i=\eta y_i^2-\lambda_0$ ($0\le i\le r$).
Define
\[
 f_r=-\beta_r/b=\iota h^2,\qquad f_{i-1}=h_i^2+\beta_i+\ell f_i
 \quad(i=r,\ldots,1).
\]
Thus $f_k=(1-\iota)h^2$. Repeat $y_i$ on $L_i$ to form $\mathbf z$.
Write $\kappa_*=sw^2-\beta_0-af_0$. In \eqref{eq:trial},
substitute $\ell f_i-f_{i-1}$ for $-(h_i^2+\beta_i)$. The terms involving $E_i$ telescope to give
\[
\begin{aligned}
 (\lambda-\nu)\|\mathbf z\|^2-\varepsilon
 &=\kappa_*(p+n_-)-n\lambda_0+2f_0m_0\\
 &\quad+\sum_{i=1}^r[(bf_i+\beta_i)w_i+2f_im_i+s(f_i-y_i^2)n_i^-].
\end{aligned}
\]
Here $bf_r+\beta_r=0$. For the level quotient all terms in the sum vanish,
since internal edges occur only at a level with $f_i=0$. The left hand side
is zero there, so $\kappa_*=\theta_*\lambda_0$.

For $1\le i\le k$, $|y_i-\sigma_2|\le1.5|h_{i+1}|$,
$7/8\le y_i,\sigma_2\le9/8$ and $\sigma_2/y_i\le9/8$.
As $\zeta$ lies between $y_i$ and $\sigma_2$,
$0\le\beta_i\le3.2\omega y_i|h_{i+1}|$.
For $2\le i\le k$ we have $h_i^2\le f_{i-1}\le1.6h_i^2$ by backward induction. When $k=1$ we have $f_1=z^2$ directly.
For $k\ge2$ in Type~$\mathrm I$ start with $f_{k-1}=h_k^2+\nu h^2\le1.6h_k^2$,
in Type~$\mathrm{II}$ with $f_k=h^2$.
Each remaining step uses \eqref{eq:sf-radial} to give
\[
 f_{i-1}\le h_i^2+1.6(2\omega y_i|h_{i+1}|+\ell h_{i+1}^2)
 =h_i^2+1.6(h_i^2-\omega^2 y_i^2)/\ell\le1.6h_i^2.
\]
Thus $z^2\le f_1\le1.6z^2$ and $0\le f_i\le f_1$ for $2\le i\le r$ (use $f_r\le h^2\le z^2$ at the last level).
The coefficient of $n_i^-$ there exceeds that of $n_1^-$ by
$s(1-y_i^2+f_i-f_1)\ge2z-2.6z^2>z$.

With $N_-=\sum_{i=2}^r n_i^-$, $f_0\ge\delta_w^2$,
$\Omega=bf_1+\beta_1$ and $\varepsilon_*=\varepsilon+2f_1m_1$, we get
\begin{equation}\label{eq:joint-r6-deviation}
 \varepsilon_*+b_*n_-+2\delta_w^2m_0+\Omega w_1+zN_-\le p\mu_*,
 \qquad \mu_*=\mathcal E(\theta_*y_*^2+\Delta_y),
\end{equation}
where $b_*=\kappa_*-s+sf_1-\mathcal E\Delta_y$.
Indeed, taking $y_*=y_2$ for $s=1$ and $y_*=\sigma_2$ otherwise, we obtain
$\|\mathbf z\|^2\le ny_*^2+(p+n_-)\Delta_y$,
$\Delta_y=(w^2+a-(a+1)y_*^2)_+$ by $|L_1|\le a(p+n_-)$.
Set $X=b\ell z$, $Y=b\omega$. Then $1=b\delta_w+(1+s\delta_w)\omega\le X+4Y/3$.
Expanding $f_0$ and using the bounds on $f_1,\beta_1$ gives
\[
\begin{aligned}
 b(b_*+\mathcal E\Delta_y)&=b[\nu\delta_w^2-(a\ell-s)f_1-(a+1)\beta_1]\\
 &\ge\tfrac38 X^2+0.4XY+\tfrac{15}{16}Y^2\\
 &=0.27(X+4Y/3)^2+0.08(X-2Y)^2+X^2/40+11Y^2/80.
\end{aligned}
\]
Indeed $\nu/b\ge1,15/16$ for $s=1,-1$, respectively, and the subtracted
coefficients $1.6(a\ell-s)/(b\ell^2)$ and $3.2(a+1)/(b\ell)$ are largest at $b=4$.
Since $(a+1)(1-1/(b\ell))^2\ge a$, we have $\Delta_y\le w^2\le25/16$, and hence $b\mathcal E\Delta_y\le25/(128b^3)<0.004$ and $bb_*>0.26$. For $n_->0$ the same estimate before using $\lambda-\nu\le\mathcal E$ gives
\[
 (\lambda-\nu)\|\mathbf z\|^2\ge(b_*+\mathcal E\Delta_y)n_->0.
\]
Thus integral $\xi$ gives $n_-=0$. Henceforth $\xi\notin\mathbb Z$.

At every depth $\omega(\theta_*y_*^2+\Delta_y)\le A:=\max(1,a/b)$.
For $s=-1$ use $\Delta_y=0$, $1+\kappa_*\ge b_*>\omega/b$
and $\zeta=\sigma_2(1-\iota\omega/b)$.
For $s=1$, $\sigma_2\ge1-1.5z\ge y_2^2$ and one root with its $a$ children give
\[
 \omega(\theta_*y_2^2+\Delta_y)\le\omega(\theta_*\bar y+w^2-w)=w(1+\omega\delta_w)\le a/b.
\]
At $d_0\ge2$ put $y_\circ=1-\max(s,0)/[b(\ell-1)]\le\min(y_2,\sigma_2)$.
Then $1/z\le\nu\ell+(\nu+1)/y_2\le b^2+2$ since $\omega\le z/y_2\le1/(b\ell-1)$.
In Type~$\mathrm I$, $\mathcal E/\omega\le\omega/(8b^2)$. In Type~$\mathrm{II}$, $z\ge\omega y_\circ(1+\ell/\xi)$ and $12b\gamma_0\le\xi(\xi+\ell)$. Hence
$\mu_*\le\max(1,a/b)\mathcal E/\omega\le\max(1,a/b)z/(12by_\circ)$.

To separate the roots, for $\alpha=1,2$ form $\mathcal R_\alpha\subseteq\mathcal R$ by removing endpoints of edges in $G[\mathcal R]$. For each $i\notin\mathcal R$ with $d_{\mathcal R}(i)\ge2$, retain one remaining neighbor if possible for $\alpha=1$, none for $\alpha=2$. Then $q_*:=|\mathcal R\setminus\mathcal R_\alpha|\le2m_0+\alpha w_1$, and \eqref{eq:joint-r6-deviation} gives $\varepsilon_*+b_*n_-+q_*\mu_0+zN_-\le p\mu_*$ for $0<\mu_0\le\min\{\delta_w^2,\Omega/\alpha\}$.

\begin{proposition}\label{prop:four-vertex}
Suppose $c<1$, \eqref{eq:forward} holds, $b\ge7$, and $b-1\le\delta\le\Delta\le b+1$. Then $G$ has no vertex of degree $b-s$, i.e., $n_-=0$.
\end{proposition}
\begin{proof}
Suppose $n_-\ge1$. We have $\mu_*<0.1/b^2$ and $\mu_*\le bz^2\le\delta_w^2$, immediately at $d_0\ge2$ by $1/(b^2+2)\le z\le1/(b\ell)$.
At depth one $\omega y_2=\xi z$ and $1/z=b\ell+H\xi$ with
$H=(b+1+s\delta_w)/y_2\ge b$ since $\delta_w+bz<1$.
Thus $z\le1/b^2$, $H\le b+2\le2\ell$, $A/y_2\le b/\ell$.
By Proposition~\ref{prop:tree-round}, using the direct construction if $\xi<b/10$,
$\gamma_0\le\min\{1/12,1/(2+b/\xi)\}$. Hence
\[
 \mu_*\le A\gamma_0 z/(\xi y_2)\le bz/(12\ell),\qquad
 \mu_*/z^2\le b\gamma_0(b/\xi+H/\ell)\le b .
\]

Choose $u_1u_2$ of endpoint degrees $b-s,b$ by
Proposition~\ref{prop:priority-edge} on $[d,d+1]$ for $s=-1$
and the final choice of Lemma~\ref{lem:second-five} for $s=1$. Set $\alpha=1,\mu_0=\mu_*$. At most $2b$ roots in $\mathcal R_1$ are within distance two of the edge, at most one per neighbor outside it. All roots in $\mathcal R_1$ have disjoint incident edge sets. Since $b_*n_-\ge b_*>0.26/b>2b\mu_*$, \eqref{eq:joint-r6-deviation} yields $v_0\in\mathcal R_1$ farther away with $r_{v_0}\le\mu_*$. Projection and \eqref{eq:trial-row} give $\varrho_*:=\|(c_{v_0i}-\lambda/a)_{i\sim v_0}\|\le\varrho_{v_0}$, $w^2\varrho_{v_0}^2\le\mu_*(1/w+\varrho_{v_0})$; $1/w\le7/6$ gives $\varrho_*<0.42/b$.

For $S=\{u_1,u_2,v_0\}$ take $u\in\mathcal U_b(S)$ by Proposition~\ref{prop:seven-supply}. Replace $u_1u_2$ by $u_2u_3$ on $\widehat S=S\cup\{u\}$, $\{u_3,u_4\}=\{u,v_0\}$. Set $\theta=x_{u_2}/x_{u_1}=1+e$, $\rho_0=1/\theta$, $\mu=\lambda/b$, $\delta_0=\mu-1$, $\rho_1=\delta_0/e$. The mean at $u_1$ gives $se\ge(1+|\lambda-b|)/(b-s)$, $0\le s\delta_0<0.073/b$. By the argument in Proposition~\ref{prop:priority-ordinary}, $\kappa=\max_{i\sim u_2}\{(c_{u_2i}-1)/e\}$ is attained at $i_0\in N(u_2)\setminus N[u_1]$.
Redistribute $u_2i_0$ together with the edges at $u_1$, and assign one neighbor of $u$ to $u_2$. Averaging on $N(u_2)\setminus\{u_1\}$ gives $\chi=\kappa-\rho_1\in[\rho_0/(b-1),1]$, $g_{u_2}=e(\chi-\rho_0)$.

For $e<0$, \eqref{eq:private} gives $\rho_0-\theta<1$, so $e>-0.382$.
If $e\ge0.68$, the common-neighbor count $j$ satisfies
$\theta-\rho_0+j(1-\rho_0)\le1+e\kappa\le\theta$, whence $j\le1/e$
and $j\le1$. Thus $\lambda\ge(1+j)\rho_0+(b-1-j)[\theta-\rho_0+j(1-\rho_0)]>b+0.073$, a contradiction.
For $e>0$ put $k=b-1$ and $w=1+e\kappa$.
If $w\le\sqrt\theta$, then $\chi\le\kappa\le1/(1+\sqrt\theta)<1/2$.
Otherwise \eqref{eq:common-peak} gives $D\chi\le k\rho_0+(b-D)\rho_1\le k\rho_0$
with $D=k+(k-1)/w>b$ and $D\ge k+(k-1)\rho_0\ge2k\rho_0$.
Thus $\chi\le1/2$ in either case.

To divide the weights into three groups, write the $b-s$ redistributed weights and the $a$ weights at $v_0$ as $\mu+ew_i$, $\mu-ev_i$. The choice of $u_1u_2$ and $\varrho_*<0.42/b<|\mu-\lambda/a|$ give $-\rho_1\le w_i\le1-\rho_1$, $v_i>0$, $\bar v=(1/|e|+s\rho_1)/a\le(b-s)(1-\rho_1)/a$, $\|\mathbf v-\bar v\mathbf1\|=\varrho_*/|e|<0.48$. Thus both lists have range at most one.
Among the signed entries $w_i,-v_i$, at least two $w_i$ are positive. The transferred entry is $\chi>0$, and the others sum to $1/|e|+(1+s)\rho_1-1>0$. Start with the largest $w$'s and smallest $v$'s in numbers given by the two lengths modulo three. Pad both remainder lists with zeros to length three, sort both in nonincreasing order and subtract the $v$-list from the $w$-list coordinatewise. Assign each remaining triple from either signed list in decreasing order to the groups in increasing order of their sums. Both operations take absolute differences of gaps. Thus the first sums have range at most the larger padded range, and subsequent triples cannot raise the range above one or its initial value, whichever is larger.

The two largest sums initially differ by at most one. This persists
since the former largest receives the least increment, within one of all others.
The initial range is at most one for $s=1$ or $\max(1,\bar v)$ otherwise.
Indeed the second smallest $v_{(2)}\le\bar v+1/a<1$ for $s=1$.
For $s=-1$ only two $v$ remainders need checking.
The sums are $-v_{(1)},0,M-v_{(2)}$ with $M=\max w_i$.
As $a\bar v=\sum w_i+1-\kappa\le(a+2)M+1$,
$v_{(2)}-M\le4/a<1$ and $M-v_{(2)}\le1-v_{(1)}$.

Assign the groups $W_i,V_i$ to $u_1,u_3,u_4$ so that $z_i=\sum_{W_i}w_j-\sum_{V_i}v_j$ is least at $u_3$. Set $p_{u_3}=0$, $p_i=z_i-z_{u_3}+\rho_1$ ($i=u_1,u_4$), $k_{u_2}=1$, $k_i=b-\indicator_{i=u_3}-|W_i|-|V_i|$ otherwise. The neighbor counts sum to $b$ and $k_i\ge\lfloor(b-1)/3\rfloor-\indicator_{i=u_3}\ge1$ off $u_2$. Thus $|p_{u_1}-p_{u_4}|\le1$. Put $(M_s,U)=(1,9/7),(1/2,1.07)$
for $s=-1,1$ and $q=\min\{1,\chi/0.099\}$. Then $0\le p_i\le1+q(U-1)$.
Indeed $\rho_1\le0.073(b-s)/(1.073b)$ and $\rho_1/\chi\le(b-1)|\lambda-b|<0.51$
since $1/|e|+s\le b$. For $s=-1$ also $\bar v+\rho_1\le1+2/(b-1)\le1+2\chi$,
and $b=7$ has no $v$ remainder.

The distance condition and the choice of $i_0$ ensure simplicity. Every component of $G-\widehat S$ stays attached. If $N(u)$ met several components, split those components into two nonempty families. The two resulting diagonal blocks of $Z$ have zero-sum subspace traces totaling at least $(b-2)c_\lambda$ by the pairwise bound in the proof of \eqref{eq:joint-variance}, while the remaining blockwise constant direction in $\mathbf1^\perp$ has a Rayleigh quotient equal to a weighted mean of the two average row sums, since the blocks do not interact. This is at least $\mu-\sqrt{(b-1)V}$. Hence $\tr W-(b-1)c_\lambda\ge\mu-c_\lambda-\sqrt{(b-1)V}>0.825$, against Proposition~\ref{prop:seven-supply}. All $k_i>0$ ensure connectivity and $Q_F=0$.

To apply \eqref{eq:shift-test}, abbreviate the subscript $u_i$ to $i$. From $g_2=e(\chi-\rho_0)$, $g_i-g_3=-ep_i$, and $\sum_i g_i=\theta+\rho_0-2$, we obtain $g_i=e[(1-\chi+p_1+p_4)/3-p_i]$ for $i=1,3,4$.
Put $\mathbf h=\mathbf g/e$ and $\mathbf a=\mathbf h+\mathbf e_2/\theta$. Then
\[
 B=L_F+\diag(\mathbf g)-\theta\mathbf h\mathbf h^\top
 =L_F-(\mathbf a-\mathbf e_2)(\mathbf a-\mathbf e_2)^\top+e(\diag\mathbf a-\mathbf a\mathbf a^\top).
\]
Set $\sigma=0.135$, $\Gamma=e^2/\theta$, $f=(2-|e|)/6$, $\gamma=f^2/\theta$ and
$\tau=\gamma\Gamma/b$. Since $|e|(2-|e|)/\theta$ increases with $|e|$ for each sign,
it is at least $(2-1/(b-s))/b\ge11/(6b)$. Thus Proposition~\ref{prop:seven-supply}
gives $\sigma^2>\varphi$ and $V/[(b-1)\tau]\le 0.00022\cdot7^4\cdot6^4/[11^2b(b-1)]<\sigma$.

Put $\rho=\beta+\sigma$, $A=\rho I+K^{-1/2}BK^{-1/2}$,
$\mathbf q=K^{1/2}\mathbf1/\sqrt b$, $\mathbf d=\sqrt\theta K^{-1/2}\mathbf h$.
For $A\succ0$ let $X=A^{-1}-\mathbf q\mathbf q^\top/\rho$,
$L=\sigma\tr X$, $\widehat k=(2,1,1,2)$ and $N=\theta\sum h_i^2/\widehat k_i$.
As $A\mathbf q=\rho\mathbf q$ and $(\mathbf q^\top\mathbf d)^2=\tau/\gamma$,
rank-one inversion of $K^{-1/2}(H+\Sigma)K^{-1/2}=
(X+\mathbf q\mathbf q^\top/\tau)^{-1}+\mathbf d\mathbf d^\top$
shows that \eqref{eq:shift-test} with $\delta_e=0$~\mbox{follows from}
\begin{equation}\label{eq:moment-four}
 (1+\gamma)L+\gamma\mathbf d^\top X(LI-\sigma X)\mathbf d
 \le P:=(1+\gamma)L+\gamma NL^2/(4\sigma)<1,
\end{equation}
where the first inequality uses $\|\mathbf d\|^2\le N$ and $x(L-\sigma x)\le L^2/(4\sigma)$.

Use hats for the componentwise lower bounds $\widehat{\mathbf k}$.
If $\widehat A\succ0$ then $B+\rho K\succeq B+\rho\widehat K\succ0$.
With $D_i=(\widehat A^{-1})_{ii}$, minimizing with one coordinate fixed gives
\[
 \frac{k_i}{(A^{-1})_{ii}}=\min_{x_i=1}\mathbf x^\top(B+\rho K)\mathbf x
 \ge\frac{\widehat k_i}{D_i}+\rho(k_i-\widehat k_i).
\]
Thus $(A^{-1})_{ii}\le\max\{D_i,1/\rho\}$, and at $i=2$ the bound is $D_2$. Hence
\[
 L/\sigma\le D_2+2/\rho+\sum_{i\ne2}(D_i-1/\rho)_+.
\]

For fixed $K$ with $A\succ0$, $P<1$ means
\[
 2/L>1+\gamma+\left\|\big(1+\gamma,(fh_i/\sqrt{\sigma\widehat k_i})_i\big)\right\| .
\]
The left side is separately concave in $(\chi,\beta,p_1,p_4)$ and $e$ by
$(\tr M^{-1})^{-1}=\min_{\tr Z=1}\tr(Z^\top MZ)$ on $\mathbf q^\perp$.
The right side is separately convex since $\gamma$ and
$|fh_2|=f/\theta-f\chi$ are convex on each sign interval and the remaining components are affine.

Assume $p_1\le p_4$ by symmetry. As $1/[\theta(b-1)]\le\chi\le M_s$
and $1.19\theta<2$, Proposition~\ref{prop:seven-supply} allows $\beta=\max\{0.755,0.953-2\chi\}$.
Use $s=-1$ at $e=-0.382,0$ and $s=1$ at $e=0.68$.
At $\beta=0.755$ test $(U,U)$ at $\chi=0,M_s$ and $(0,U)$ at $M_s$.
Test $(0,1)$ at $\chi=0,0.099$ and $(U-1,U)$ at $0.099$ with the indicated $\beta$.
For $(0,0)$ use only $e=-0.382,\chi=0,\beta=0.755$.
Indeed $B$ is smallest there by monotonicity in $e$ and concavity in $\chi$
($\mathbf a\ge0$, $B|_{\chi=1}=L_F\succeq B|_{\chi=0}$ at $e=-0.382$), while $\gamma,N$ are largest
by $N\le2\theta/9+1/\theta$.

For the $19$ tests (\calc{C3}), put $E\mathbf x=(x_1-x_2,x_3-x_2,x_4-x_2)^\top$, $G_0=E\widehat K^{-1}E^\top$ and $B_0=B[\{1,3,4\}]$. Since $B\mathbf1=0$, we have $B=E^\top B_0E$. The rows of $G_0^{-1/2}E\widehat K^{-1/2}$ form an orthonormal basis of $(\widehat K^{1/2}\mathbf1)^\perp$. Thus $\widehat A\succ0$ exactly when $B_0+\rho G_0^{-1}\succ0$. With $J=G_0^{-1}(B_0+\rho G_0^{-1})^{-1}$, inversion on this subspace gives
\[
 \tr\widehat A^{-1}-1/\rho=\tr J,\qquad
 1/\rho-D_i=(JB_0)_{ii}/(\rho\widehat k_i)\quad(i=1,3,4),
\]
retaining the indices $1,3,4$ in the reduced matrices. All $19$ matrices pass the positivity test and give $P<0.996$.
Interpolate on the diagonal and at $\chi=M_s$. The remaining vertices
$(0,1),(q(U-1),1+q(U-1))$ are affine with $\beta$ on either side of $0.099$.
Interpolate there, then in $(p_1,p_4)$ and finally in $e$.
Only \eqref{eq:moment-four} extends to zero, where the negative domain covers both signs.
This contradicts minimality.
\end{proof}

Continue to assume $b-1\le\delta\le\Delta\le b+1$. For $4\le b\le6$ we need a root far from a prescribed edge. Fix $v_1v_2\in E(G)$ with $v_1\in\mathcal Q,d(v_2)=b$. Take $\ell_*=b+1,\lceil b^2/2\rceil$ for $s=-1,1$ respectively, except $\ell_*=\infty$ at $b=5,d_0\ge2$ ($1/\infty=0$). Put $J=b-3$.
Let $\mathcal R_*=\{v\in\mathcal R_2:\dist_G(v,\mathcal Q\cup\{v_2\})\ge4\}$. For $v\in\mathcal R_*$ the first two distance classes have degree $b$. For each such $v$ put $S=S_v=N[v]\cup\{v_1,v_2\}$ and let $\mathcal B=\mathcal B_v$ consist of edges that alone join a component of $G-S$ to $S$. Set $q_i=x_v/x_i$, $a_0=\phi(\lambda)$ and let $\mathcal W_v$ be the multiset of $c_{ij}$ with $i\sim v$, $v\ne j\sim i$.

Since $\sum1/q_i=\lambda$, $\tau_v:=\sum f(q_i,a/\lambda)=\sum q_i-a^2/\lambda$ and $\sum_{\mathcal W_v}u=a\ell a_0-\tau_v$. Put $m_v=e(N(v))$ and $(1+y_2^2)\varepsilon_v=\sum f(q_i,w)+\sum_{\mathcal W_v}f(u,y_2)+2y_2^2z^2m_v$. Disjoint neighborhoods of $\mathcal R_*$ ensure interlevel edges are counted once, covered by $\varepsilon$. Within $L_1$, $f(u,y_2)+f(1/u,y_2)=(1+y_2^2)(u+1/u-2)+2z^2$ bounds each edge contribution by $u+1/u-2+2z^2$ (equality inside $N(v)$); $f_1\ge z^2$ gives $\sum_v\varepsilon_v\le\varepsilon_*$. Put $\mu_*'=\mu_*/(1-1/\ell_*)$ and $\sigma_v^2=\sum_{\mathcal W_v}(u-a_0)^2$.

\begin{lemma}\label{lem:root-small}
Assume $4\le b\le6$ and $n_-\ge1$. Put
\[
 w_-(x)=\frac{8}{15b}+\frac{\ell(x-b)}9,\qquad
 w_+(x)=\frac{13-b}{100}+\frac{x-b}{2},\qquad
 W=\begin{cases}
 w_s(b+s\underline\omega),&d_0=1,\ s=1,\\
 w_s(\lambda),&d_0=1,\ s=-1,\\
 5/(4b^2),&d_0\ge2.
 \end{cases}
\]
For each such $v_1v_2$ more than $J$ vertices $v\in\mathcal R_*$
satisfy $|\mathcal B\cap E(N(v),V(G)\setminus S)|<\ell_*$,
$\varepsilon_v\le\mu_*'$, $m_v\le1$ and
$\sigma_v\le W\le w_s(\lambda)$.
For $s=1$ also $4\sigma_v^2\le1-a_0$.
For $s=-1,\ell_*=\infty$ require $(1+y_2^2)\varepsilon_v\le\mu_*$.
\end{lemma}
\begin{proof}
Put $D=\ell(2b-s-2)-3/2\ge\ell(b-s)$. We show $b_*>D\mu_*'$ and $\mu_*'<\min\{4z^2,\Omega/2\}$.
Put $P=1-1/\ell_*$. At depth one let $L=\underline\omega$ as above, $Y=y_2(L)$, $Z_0=z(L)$ and $H=\Delta_y(L)/Y^2$, viewing all quantities as functions of $\omega$. Then
\[
 \mu_*'/z^2=\gamma_0(\theta_*+\Delta_y/y_2^2)/P\le
 C:=(ab+1+H)/(12P).
\]
Indeed $\theta_*=a+1+a\ell/\xi$ and $\Delta_y/y_2^2$ decrease weakly, and the larger $\gamma_0$ requires $\xi>2$, with $(a+1+a\ell/2+H)/8<PC$.
At depth one $f_1=z^2$ and $\omega y_2=\xi z$ give $\omega/z=\xi+\nu-b$,
$\Omega/z^2=\nu+2\xi$~and
\[
 b_*/z^2\ge \nu(\nu+\xi-1)^2-(a\ell-s)-(a+1)(2\xi+\nu-b)-H/8 .
\]
The right side increases in $\nu,\xi$ and exceeds $DC$ already at $\xi=1$ and
$\nu=V$, where $V=b+L$ for $s=1$ and $b-0.13$ otherwise.
Also $C<\min\{4,(V+2)/2\}$.
At greater depth
\[
 \mu_*'\le M:=\max(1,a/b)/(12b^2\ell y_\circ P)<\min\{(b^2+2)^{-2},0.26/(bD)\},
\]
so use $z\ge1/(b^2+2)$, $bb_*>0.26$.

Now $\delta_w^2\ge\ell^2 z^2>\mu_*'$. For $\varepsilon_v\le\mu_*'$,
each edge inside $N(v)$ contributes at least $2z^2$ to $\varepsilon_v$ by the two directed terms and the $m_v$ term, so $m_v\le1$.
Write $y=y_2$, $\delta_0=a_0-y$. As $\lambda>\nu$, $\phi'(\nu)<0.45$ and
$\mathcal E\le(8z/7)^2/8$, we have $0\le\delta_0\le0.45\mathcal E<0.01z$.
Put $T^2=y\tau_v+\sum_{\mathcal W_v}(u-y)^2$. Then
$T^2-\sigma_v^2=(y-2\delta_0)\tau_v+a\ell\delta_0^2\ge0$.
Since $\sum f(q_i,w)\ge\tau_v$ and $u\le y+T$,
\[
 (1+y^2)\mu_*'\ge T^2/(y+T)\ge\sigma_v^2/(y+\sigma_v).
\]
At depth one put $W_L=w_s(b+sL)$. Check
\[
 (1+Y^2)C Z_0^2(Y+W_L)
 <\begin{cases}
 \min\{W_L^2,0.99Z_0/4\},&s=1,\\
 W_L^2,&s=-1.
 \end{cases}
\]
For $s=1$ the left side with $(y_2,z)$ in place of $(Y,Z_0)$
increases in $z\le Z_0<b^{-2}$ even after division by $z$,
and $1-a_0\ge0.99z$. For $s=-1$ first use $w_-(\nu)\le W$.
Here $z=\phi(b-\omega)-1$ is concave in $\omega$ and
$z/w_-(\nu)$ decreases since its derivative is negative at zero
by $8(1+a/b^2)/15>\ell/9$ and the numerator of that derivative decreases.
The other factors $1+y_2^2$, $y_2+w_-(\nu)$ decrease as well.

For $d_0>1$ take $Y'=1+1/(b\ell)$ or $1-1/(b^2+2)$ for $s=-1,1$.
Direct substitution gives $(1+Y'^2)M(Y'+W)<W^2$.
Here $4W^2<0.99/(b^2+2)$ and $W\le w_s(\lambda)$
since $\lambda>b$ for $s=1$ and $\lambda\ge\nu\ge b-\omega_1>b-b^{-2}$ otherwise.
For $s=-1$ at depth one,
$\lambda\in[\lambda_-,b-L+1/(8b^4)]$ with
$\lambda_-=3.8729,4.8989,5.916$ respectively.
All endpoint comparisons are rational (\calc{C4}).

To count the roots excluded by the bridge condition, fix a root with $\varepsilon_v\le\mu_*'$ and $\ell_*<\infty$. For a bridge $ij\in\mathcal B$ leaving $N(v)$, let $C$ be the component of $G-ij$ missing $v_1v_2$. Then $C$ meets $\mathcal R\cup\mathcal Q$. Otherwise $b|V(C)|=2|E(C)|+1$ forces $b=5,d_0=1$. With $x_i=1,x_j=u$, summing Perron equations on $C$ and using the equation at $j$ gives $1-u=(\lambda-5)\sum_{k\in C}x_k$, $\sum_{k\in C}x_k\ge(1+\lambda)u-1$. For $s=1$ use $\lambda\ge5+\omega_1>5.0393$. The estimate $|u-a_0|\le W$ and the endpoint bounds on $\lambda$ give $0.86<u<1.13$, contradicting $|1-u|\ge0.0369[(1+4.8989)0.86-1]>0.14$.

Delete all such bridges simultaneously for the fixed edge $v_1v_2$, rooting the component tree at the part containing that edge. Each bridge $ij$ has both ends of degree $b$, with $i$ on the parent side and $N(i)\cap\mathcal R=\{v\}$, so is counted once and $iv$ survives. Thus each nonleaf contains a root, and each nonroot leaf meets $\mathcal R\cup\mathcal Q$ by the preceding argument. Counting nonroot components bounds the number of bridges by $p+2n_-$, excluding at most $(p+2n_-)/\ell_*$ roots.

Take $\alpha=2,\mu_0=\mu_*'$ in the root separation bound. At most $T_0=\ell[(b-s)n_-+b-2]$ roots in $\mathcal R_2$ fail the distance to $\mathcal Q\cup\{v_2\}$. Each edge leaving $\mathcal Q\cup\{v_2\}$ contributes at most $\ell$ roots (one per further edge at a degree-$b$ vertex), and at most one if it meets $\mathcal R$.
Thus if $v_1$ meets $\mathcal R$ we save $\ell-1$ roots. Otherwise
$N_-\ge1$ and $zN_-$ in \eqref{eq:joint-r6-deviation} saves as many,
since $(\ell-1)\mu_*'<4(\ell-1)z^2<z$ by $z\le1/(b\ell)$.

For $s=-1,\ell_*=\infty$ discard roots whose neighborhoods meet edges within $L_1$.
Each such edge excludes at most two roots, covered by $2f_1m_1$ since $f_1\ge z^2>\mu_*$.
For the remaining roots $m_v=0$ and the full costs $(1+y_2^2)\varepsilon_v$ use disjoint interlevel edges and sum to at most $\varepsilon$.

Each remaining root that fails the error bound contributes more than $\mu_*'$, using $(1+y_2^2)\varepsilon_v$ when $s=-1$ and $\ell_*=\infty$. Since $q_*\mu_*'$ accounts for the roots excluded in the separation argument, in either case the number of qualifying roots is at least
\[
 p+n_--T_0+\ell-1-(p+2n_-)/\ell_*-(p\mu_*-b_*n_-)/\mu_*'>J,
\]
by $\sum_v\varepsilon_v\le\varepsilon_*$, \eqref{eq:joint-r6-deviation}, $1-2/\ell_*\ge1/2$ and $b_*/\mu_*'>D\ge\ell(b-s)$.
\end{proof}

\begin{proposition}\label{prop:double-star}
Suppose $c<1$, \eqref{eq:forward} holds, $4\le b\le6$, and $b-1\le\delta\le\Delta\le b+1$. Then $G$ has no vertex of degree $b-s$, i.e., $n_-=0$.
\end{proposition}
\begin{proof}

Suppose $n_->0$. Choose $u_1u_2$ by Proposition~\ref{prop:priority-edge} on $[d,d+1]$ ($s=-1$), or by the final choice in Lemma~\ref{lem:second-five} ($s=1$). In either case label the lower-degree endpoint $u_1$. Then $d_1=d(u_1)=b-(1+s)/2$, $d(u_2)=d_1+1$. For $t=x_{u_2}/x_{u_1}>1$, $r=1/t$, the bounds $(b+1)r\le\lambda<b$ or $(b-1)t\ge\lambda>b$ give $t_-:=(d_1+1)/d_1<t$.

Write $\zeta_i=c_{u_2i}\in[r,1]$ at each common neighbor $i$.
For $s=-1$ set aside one common neighbor $z_0$ with largest $\zeta_i=\zeta$
if any, and put $j=1$ in this case. Otherwise put $j=\zeta=0$.
List the remaining weights off $u_1u_2$ at $u_1,u_2$ in nonincreasing
order as $\symbf\alpha,\symbf\beta$, of lengths $p-1,p$ with $p=d_1-j$.
Thus
\[
 \lambda=t+\sum\symbf\alpha+jt\zeta=r+\sum\symbf\beta+j\zeta.
\]
Each private weight at $u_1$ dominates all private weights at $u_2$.

For $s=-1$ let $l$ count all common neighbors.
Since $t+l\le\lambda<b$, we have $l\le b-2$.
The smallest private weight $A$ at $u_1$ is at most
$(\lambda-t-l)/(b-1-l)<1$, so $A=\alpha_{p-1}$.
For $j=1$, \eqref{eq:private} gives $t-r+1-r\le A$, hence $t<\sqrt2$.
Put $e=\sum_i(\beta_i-A)_+$. Only common neighbors contribute,
and $t\zeta_i-A\ge2(\zeta_i-A)$ since $(2-t)\zeta_i\le 2-t\le r\le A$.
Thus $\sum\symbf\alpha\ge(p-1)A+2e$.
For $s=1$, Lemma~\ref{lem:second-five} gives
$\alpha_{p-1}\ge\beta_1>1$, including the weights at common neighbors.

Order $\{u_1,u_2\}$ as $(v_1,v_2)$ with $d(v_1)=b-s$. For $s=1$ any root given by Lemma~\ref{lem:root-small} will do. For $s=-1$ we impose one further restriction. Reverse $\symbf\beta,\symbf\alpha$ into $\mathbf f,\mathbf h$. For $j=0$ take $z_0$ at $f_b=f_{\max}$, except at $\ell_*=\infty$ where we take $f_4$. 

For fixed $y\sim v_1$ and each qualifying $v$, count edges $ix$ leaving $N(v)$ for $G-S$ with $x\sim y$. Summed over qualifying roots this is at most $\ell^2$. Indeed $y\in\mathcal Q$ gives zero, otherwise there are at most $\ell$ choices of $x\ne v_1$, each of degree $b$ with at most $\ell$ eligible edges since the neighborhoods are disjoint. Require at most $b$ such edges for $y=z_0$, losing at most $\lfloor\ell^2/(b+1)\rfloor=b-3$ roots.
Choose $v$ among the remaining roots of Lemma~\ref{lem:root-small} and set $S=N[v]\cup\{u_1,u_2\}$, $n_0=|\mathcal W_v|=(b+s)(b-1)$, $h=b+1+s$.

Call two edges leaving $S$ compatible if their exterior ends $x,y$ are distinct and nonadjacent and the union of their components in $G-S$ has a third edge to $S$. Thus replacing the pair by $xy$ preserves attachment to $S$.

Suppose first that $s=-1$. Put $g_1=1+1/(n_0+0.3)$. We have $0<a_0-1\le1/[b(b-1)]<1-1/g_1$.
Delete $u_2z_0$. We may use any weight up to $g_1$ at $z_0$. For $j=0$, the inequality $f_{\max}g_1\le1$ follows from $f_{\max}\le\min\{b-br,(b-t)/(b-1)\}$ and
\[
 (b-1/g_1)(b-(b-1)/g_1)-b=(1-1/g_1)[(b-1)/(n_0+1.3)-0.3]<0.
\]
If $j=1$, put $x=t\zeta+\zeta-1$ and assign $g_*=x/[1-(g_1-1)x]$
on the retained edge from $S$. Since $\zeta\le1\le t\zeta$,
$t\zeta^2\le x$ and $g_1+1/g_*=1+1/x\le1/\zeta+1/(t\zeta)$.
As $0<x\le t<\sqrt2<3/2$, we have $2x^2\le2t^2\le5t-3$. Hence
$g_*-t\zeta=\zeta-1+x^2/(n_0+0.3-x)\le\zeta-1+(5t-3)/(2n_0-3)$.

If $m_v=1$, replace $u,1/u$ inside $N(v)$ by a single unit weight to $z_0$. This reduces the sum by at least one and cannot increase the squared deviations, since
\[
 (u-a_0)^2+(1/u-a_0)^2-2(1-a_0)^2=(u+1/u-2)(u+1/u+2-2a_0)\ge0.
\]
For $m_v=0$, increase weights below $a_0$, never past $a_0$, until the mean is $a_0$ (external sums and squared deviations do not increase). Seek $ix$ leaving $N(v)$ of weight $g\in[1,g_1]$ compatible with $u_2z_0$. Replace both by $xz_0$ with weights $1/g,g$ at $x,z_0$. Distance ensures $x\ne z_0$. If $u_2z_0\in\mathcal B$, then $j=0$ and no $x$ meets $z_0$, so we need only avoid $\mathcal B$. For finite $\ell_*=b+1$ this excludes at most $b$ edges. If $u_2z_0\notin\mathcal B$, at most $b$ edges fail by adjacency to $z_0$. When any such edge exists, it supplies a third attachment for every other pair. When none exists, at most one edge fails by connectivity.

If at most $b$ forbidden edges ruled out every choice, summing $(u-1)(u-g_1)$ would give $\sigma_v^2\ge n_0(a_0-1)(g_1-a_0)-b(g_1-1)^2/4$. Subtract the squared bound of Lemma~\ref{lem:root-small} at the respective depths. At depth one the difference is concave in $a_0$ since
$\phi^{-1}$ is increasing and convex.
At greater depth it decreases in $a_0$ since
$a_0-1\ge z\ge1/(b^2+2)>(g_1-1)/2$.
It exceeds $0.00038$ at both shallow endpoints and at
$\lambda=b$ for greater depth (\calc{C4}).

It remains that $\ell_*=\infty$ and $u_2z_0\in\mathcal B$, so $j=0$.
Use the first edge $ix$ of a shortest path from $N(v)$ to $\{u_1,u_2\}$,
compatible since the path reenters $S$ and $u_2z_0\in\mathcal B$.
Write $P=1.0738$. From $4r+2f_4,t+4f_4\le\lambda$ and $tr=1$ we have
$f_4<1/P$, as $(5-2/P)(5-4/P)<4$.
Here $\mathcal E\le\omega^2/12$ and $\mu_*\le\min\{\omega/12,z/60\}\le1/1200$.
Before raising, $f(g,y_2)\le\mu_*<z^2$ gives $g>1$.
At $i$ the other four weights sum to $\lambda-g$, with targets $w,y_2,y_2,y_2$ summing to $\nu-y_2$.
As $y_2+\lambda-\nu\le1.05-0.29\omega+\omega^2/12\le1.05-3.4\mu_*$,
if $g\ge P$, Cauchy--Schwarz gives
\[
 \mu_*\ge f(g,y_2)+\frac{(g-y_2-\lambda+\nu)^2}{\lambda-g}
 \ge(0.0238+3.4\mu_*)^2(1/P+1/4)>\mu_*,
\]
where the last comparison follows by dividing by $\mu_*$ and checking $1/1200$.
Thus $gf_4\le1$ even after raising low weights to at most $a_0\le1.05$,
so the replacement works also for $g>g_1$.

Now suppose that $s=1$. Put $d_*=1/(2n_0)$, increased to $1/20$ at $b=5$.
We delete weights $g,g'$ with $gg'\le1$, leaving a sum of at most $(n_0-2)a_0+d_*$. For $m_v=1$ delete the edge inside $N(v)$.
Otherwise form a graph on the $n_0$ edges from $N(v)$ to $G-S$, joining compatible pairs $ix,jy$. Seek an adjacent pair with $-d_*\le\theta_g:=g+g'-2\bar u\le2(1-a_0)$, where $\bar u\le a_0$ is the mean weight. Then $gg'\le1$ and we can replace the pair by $xy$ with weights $g'\le1/g$ and $1/g'$.

Let $N_1,N_2$ count edges in and outside $\mathcal B$. All cross pairs are adjacent. In this paragraph $N(I)$ denotes the open neighborhood in the compatibility graph, whereas $N[x]$ and $d_{N(v)}(x)$ refer to $G$. Suppose $N_1\le N_2$. For Hall's condition~\cite[Theorem~1]{Hall} on the bipartite double cover, a violating set $J$ would give an independent violating set $I=J\setminus N(J)$ since $N(I)\subseteq N(J)\setminus J$. Any nonempty $I\subseteq\mathcal B$ has at least $N_2$ neighbors. We need only consider independent $I$ disjoint from $\mathcal B$. Choose an exterior end $x$ of $I$ maximizing $M=d_{N(v)}(x)$. If two distinct exterior ends are nonadjacent, their edges must be the only two attachments of one component to $S$. Every other candidate edge pairs with both, so $|I|=2$. Otherwise the distinct ends form a clique of order at most $1+b-M$. Either way $|I|\le M(b+1-M)$. At most one edge ending outside $S\cup N[x]$ fails to pair with a fixed edge at $x$, so
\[
 |N(I)|\ge n_0-M-(b-M)(b-1)-1=(b-2)(M+1)\ge M(b+1-M)\ge|I|,
\]
the middle difference being $(M-1)(M-2)+b-4$.

Choose a uniform left vertex and its mate in a perfect matching of the cover. Both marginals are uniform, so $\mathbb E\theta_g=0$ and
\[
 \mathbb E\theta_g^2\le4\sigma_v^2/n_0\le2d_*(1-a_0)
\]
by Lemma~\ref{lem:root-small}. Thus $\mathbb E[(\theta_g+d_*)(\theta_g-2(1-a_0))]\le0$, as desired.

If $N_1>N_2$, then $b=5,d_0\ge2$ by the bridge bound and $N_2\ge1$ by connectivity. Pair the two class maxima. At least one reaches $\bar u$, so $-\sigma_v\le\theta_g\le\sqrt2\sigma_v$ by Cauchy--Schwarz. Here $\sigma_v\le0.05=d_*$ and $\sqrt2\sigma_v<1.98/27\le2(1-a_0)$.

We can now construct the tree for either sign. Put $n_1=h(b-2)+1$. For $s=1$ average the remaining weights of $\mathcal W_v$ at each common exterior endpoint. By convexity of $1/x$ its outgoing sum cannot increase. Raise them uniformly to mean $\mu=a_0+d_*/n_1$. Reserve a uniformly chosen entry $\mu+\delta_e$ for a center, so $\mathbb E\delta_e=0$, $n_1\mathbb E\delta_e^2\le\sigma_v^2$. For $s=-1$ set $\delta_e=0$. Put $w=w_s(\lambda)$ except for the special $f_4$ deletion, where $w=0.05$.

Start with adjacent centers $a_1,a_2$ and leaves $b_1,\ldots,b_b$. Let $\mathbf p_1,\mathbf p_2,\mathbf p_3$ list weights at the centers and ordered leaves, writing $\mathbf h_{\ge i}=(h_i,h_{i+1},\ldots)$. For $s=-1$ attach $b_1$ to $a_1$ and the other leaves to $a_2$.
With $\mathbf w$ the retained entries of $\mathbf f$, take
$(\mathbf p_1;\mathbf p_2;\mathbf p_3)=(\mathbf h_{\ge2},g_*\,;\,\varnothing\,;\,A,\mathbf w)$,
omitting $g_*$ for $j=0$. Each repeated end receives one edge from
$a_1$ and one from a leaf since $t\zeta_i\ge1>A$.
For $s=1$ attach $b_1,b_2$ to $a_1$ and the rest to $a_2$. Subdivide the edges $a_1b_1,a_2b_3$ once each. Put $\symbf{\chi}=(\symbf{\alpha},\symbf{\beta},\mu+\delta_e)$ and take
\[
 (\mathbf p_1;\mathbf p_2;\mathbf p_3)=
 (\chi_1,\symbf{\chi}_{\ge b+3}\,;\,\chi_{b+2}\,;\,
 \chi_3,\chi_{b+1},\chi_2,\chi_4,\ldots,\chi_b).
\]
The reserve goes to $u_*=a_2$ for $b=4$ and $a_1$ otherwise.
Only for $b=6$ can two entries at one vertex have the same exterior end,
namely $A'=\chi_1$ and $q=\chi_9$ at $a_1$.
Then move the edge of weight $B'=\chi_8$ from $a_2$ to $a_1$ and
attach the two edges with shared end to $a_1,a_2$ with weights
$A'+q-B',B'$. As $q\le B'\le A'$, the reciprocal sum does
not increase and both center sums are unchanged.
Replace $G[S]$ by this tree $T_0$.

For $s=-1$ average column weights at each exterior vertex, keeping $\mathbf p_1,\mathbf p_2,\mathbf p_3$ fixed. For both signs, sort the $h(b-2)$ column entries in nondecreasing order, keeping each vertex's entries consecutive. Subtract the overall mean and form rows of length $h$. Let $\mathbf a_i$ be the rows and $\mathbf z=\sum_i\mathbf a_i$. Since $\sum_j z_j=0$ and row $i$ precedes row $i+1$,
$\sum_{z_j>0}z_j a_{ij}+\sum_{z_j<0}z_j a_{i+1,j}\le0.$
Summing leaves only the last row at positive $z_j$ and the first at negative $z_j$ in an upper bound for $\|\mathbf z\|^2$. Cauchy--Schwarz gives $\|\mathbf z\|^2\le\sum_i\|\mathbf a_i\|^2$. This is at most $w^2$ for either sign, since deleting an entry and recentering can only decrease the sum of squared deviations.

Any bijection of the columns onto the noncentral vertices gives a simple connected graph. Groups of size at most $b-1$ ($s=-1$) or $b$ meet each column at most once, and distance separates the exterior neighbors of $N(v)$ and $\{u_1,u_2\}$. For $s=-1,m_v=1$ any second edge at $z_0$ goes to a center. Each exterior component still attaches to the tree, possibly through its partner across the new exterior edge, so the graph is connected. External degrees and the degree sum $a(b+1)+2b-s=b|S|$ are preserved, with degree $b$ throughout $S$.

It remains to choose a bijection that decreases the spectral radius. In \eqref{eq:loading} take $D=h=b+1+s$ and let $C$ select the noncentral vertices. Here $B=CC^\top/h-\mathbf q\mathbf q^\top$, $R=C\Pi\diag(\mathbf z)\Pi^\top C^\top$. Set $H=\lambda I-A(T_0)-\diag(\mathbf l)$. To form $\mathbf l$, add a mean column sum bound at each noncentral vertex to the sums assigned at $\delta_e=0$. For $s=-1$ take $\mathbf q=0$ and use $(b-2)a_0+(a_0-1)/h$.
For $s=1$ use $(b-2)\mu$. Removing $\mu+\delta_e$ shifts the column mean by $-\delta_e/h$, so take $\mathbf q=\mathbf e_{u_*}$.

In forming $H$ alone, bound $a_0$ above by its tangent $[\lambda-(b+s)(2b-\lambda)/b^2]/(b-1)$. This can only decrease $H$ and leaves $w$ and the centering of $\delta_e,\mathbf z$ unchanged. With the further bounds below, $H$ and $w$ are affine in the indicated coordinates. By convexity it suffices to check $w>0$, $M=H+\rho CC^\top\succ0$ and $\Phi(H/w)<1$ at the vertices below, since a convex combination with coefficients $a_i$ gives $H/w$ as a convex combination of $H_i/w_i$ with coefficients $a_iw_i/w$. Thus \eqref{eq:loading} gives $H+\delta_e B-R\succ0$ for some choice. For the resulting graph $G'$ with Perron vector $\mathbf y>0$, \eqref{eq:reciprocal} on $G'-E(T_0)$ and the exterior sum bounds give
\[
 (\lambda-\rho(G'))\|\mathbf y\|^2\ge\mathbf y_S^\top(H+\delta_e B-R)\mathbf y_S>0,
\]
contrary to minimality.

To determine the vertices at which to test these inequalities, put $m=t_-$, $T=2m-m^2r\le t$.
For $s=1$ put $k=b-1,q=\beta_1$ and take successive gaps of $(t,\symbf\alpha,\symbf\beta)$.
Add $\beta_k-r$ if $b=6$. For $b<6$ add $t-T$ and
$F=\lambda/b+C_0(1-r)-q$, where $C_0=H_0^2/(1+H_0)$ and $H_0=1+1/b$.
If $q\le\sqrt t$ and $q\le H_0$, then $(q-1)/(1-r)\le q^2/(1+q)\le C_0$.
If $H_0<q\le\sqrt t$, then $\lambda\ge q^2+(b-2)q$ gives
$q-\lambda/b\le q(2-q)/b\le1/b=C_0(1-H_0^{-2})\le C_0(1-r)$.
For $q>\sqrt t$, \eqref{eq:common-peak} gives $(q-1)D_0\le\lambda-b+k(1-r)$
with $D_0=k+(k-1)/q$. Since $q\le\lambda/k$, $D_0>b$ and
$k/D_0\le\lambda/(\lambda+k-1)<C_0$. Thus $F\ge0$ in~every~case.

For $s=1,b=6$ subtract $0.097(t+1.28^2r-2.56)$ from the diagonal of $H$
at both centers and $b_2,b_4,b_5,b_6$ throughout the affine test.
The subtracted term is nonnegative at the actual point since $tr=1$, so the resulting
bound suffices by monotonicity of \eqref{eq:loading}.

For $s=-1$ put $B_i=\min\{\beta_i,A\}$ and $Z=j(\zeta-r)$.
Use the gaps of $(A,B_1,\ldots,B_p,r)$, the slack $F$ in
\[
 \lambda=T+(p-1)A+2e+j+mZ+F=(1+j)r+\sum B_i+e+Z,
\]
and, if $j=1$, also $Z,e$ (both zero otherwise).
Indeed $jt\zeta=j+tZ\ge j+mZ$ gives $F\ge0$, and the two
expressions determine $r$ with divisor $2+j+m^2$.
Bound the first center sum by
$\lambda-T-A+j[\zeta-1+(5T-3)/(2n_0-3)]$,
since $-t+(5t-3)/(2n_0-3)$ decreases in $t$.
Before deletion replace $\symbf\beta$ by $(B_1+e,B_2,\ldots,B_p)$.
If $e>0$, then $j=1$ and all these leaves remain at $a_2$.
Swapping the first entry with the $i$th with probability
$(\beta_i-A)_+/e$ recovers $\symbf\beta$ in expectation.
The bound follows by convexity and permutation invariance.

For $b=4,5,6$, Lemma~\ref{lem:root-small} and the initial bounds
place $\lambda$ between $b$ and $3.8729,4.8989,5.916$ for $s=-1$
or $4.124,5.10,6.084$ for $s=1$.
For $s=-1$ or $b=6$, $\lambda$ is affine in the coordinates.
At either endpoint each coordinate axis has a unique positive intercept (\calc{C4}).
Thus each section at fixed $\lambda$ is a simplex with vertices affine in $\lambda$.
For the special $f_4$ deletion on $[4.95,5]$, only the $f_5-f_4$ axis needs two new tests. On every other axis $f_4=f_5$. First interpolate the tests for the deletion of $f_5$. Since $\rho\tr(C^\top M^{-1}C)<1$, we have $H\succ0$ throughout. Now $w_-(\lambda)\ge w_-(4.95)>0.05$, so $H/0.05\succeq H/w_-(\lambda)$ and monotonicity applies.

For $s=1,b<6$ write $X,D$ for the sums of the gaps in $(t,\symbf\alpha,q)$
and $\symbf\beta$ weighted by $i$ and $k-i$, respectively, starting at $i=1$.
The rows give $r=X+D$, $kq=\lambda-X$, hence
\[
 (C_0-1/k)X+C_0D+F=C_0-\lambda/(bk).
\]
At both endpoints, hence throughout by affinity, $t-T$ is positive at the $k$ simplex vertices
supported on $X$ and negative at the others.
Cutting by $t\ge T$ adds $k^2$ crossings, affine in $\lambda$ by the \mbox{two active equations.}

Testing both ends gives $92$ points for $s=-1$ and $84$ for $s=1$.
At fixed $s,b,\lambda,w$ the off-diagonals agree. By convexity and monotonicity we omit
$26$ diagonals dominating a retained one and four dominating a convex combination of two.
This leaves $72$ matrix tests for $s=-1$ and $74$ for $s=1$.
For each retained matrix $M=H+\rho CC^\top$, eliminate the noncentral branches, each a single vertex or a two-vertex path.
The branch blocks and the resulting $2\times2$ Schur complement are positive definite. In every case $w>0$, and block inversion gives $\Phi(H/w)<0.98$ (\calc{C4}).
\end{proof}

\section{Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1.2}}\label{sec:routes}
\begin{proof}
Suppose that $G$ is not almost regular. Section~\ref{sec:rounding} gives $c\notin\mathbb Z$ and $b\ge4$. If $c>1$, then $d\ge4$, so Proposition~\ref{prop:priority-ordinary}(i) forces $d=4$, hence $b\le5$.
Thus for $b\ge7$ we have $c<1$, and Proposition~\ref{prop:priority-ordinary}(ii) puts all degrees in $[b-1,b+1]$.
For $4\le b\le6$, Proposition~\ref{prop:no-eight-wide} reduces the same conclusion to
$\lambda^2>2(b-2)^2+1$ and $\lambda<\alpha(b+2)$, where $\alpha=(1+\sqrt{13})/6$.
For $c>1$, $b\in\{4,5\}$ and \eqref{eq:initial-window} gives $\lambda^2>b(b-1)$ and $\lambda<3(b+2)/4$.
For $c<1$, the bound following \eqref{eq:initial-window} gives $\lambda>b-1/b$. Also $T:=\lambda^2-(b-1)\lambda-(b+1)<0$
by $\lambda<L_1$ for $s=1$ and $\lambda<b$ otherwise. Thus~$\lambda^2>b^2-2>2(b-2)^2+1$~and
\[
 3\lambda^2-(b+2)(\lambda+b+2)=4T-(\lambda-b)^2+(b-6)\lambda<0.
\]

Thus $P'$ is the degree-$a$ class, $r_P=0$ and $r_Q\ge1$ counts vertices of degree $b-s$.
Lemma~\ref{lem:short-drop} leaves only $c<1$ with \eqref{eq:forward}, contradicting
Propositions~\ref{prop:four-vertex} and~\ref{prop:double-star}. Thus $G$ is almost regular. Summing its degrees gives the asserted counts.
\end{proof}

\clearpage
\pdfbookmark[1]{Data Availability Statement}{computations}
\section*{\raggedright Data Availability Statement}\label{sec:data-availability}
\hspace*{\parindent}The computations in Sections~\ref{sec:rounding}--\ref{sec:opposite}, including the checks marked C1--C4, were carried out in exact rational arithmetic using Python~3.11 and SymPy~1.13.1. A self-contained \href{https://github.com/shanhaiying/hong-almost-regularity/blob/d387bbcc27bf31e0cc88692a29b2bf83d8058d86/verification.ipynb}{Jupyter notebook} explains each check and includes the code and saved output. The notebook is available at \mbox{\url{https://github.com/shanhaiying/hong-almost-regularity}} (commit \texttt{d387bbc}).

\pdfbookmark[1]{Declaration of generative AI and AI-assisted technologies}{aideclaration}
\section*{Declaration of generative AI and AI-assisted technologies\\in the manuscript preparation process}
During the preparation of this manuscript, the authors used OpenAI Codex to explore proof strategies, check mathematical arguments, write and run the verification code, and revise the English and mathematical exposition. The authors take full responsibility for the content of the manuscript.

\pdfbookmark[1]{References}{references}

\end{document}